\documentclass[a4paper]{amsart}
\usepackage[textwidth=398pt,textheight=700pt,centering]{geometry}

\usepackage{amssymb,amsmath,amsthm}
\IfFileExists{mathabx.sty}{\usepackage{mathabx}}{}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[fleqn,tbtags]{mathtools}
\usepackage{microtype}
\UseMicrotypeSet[expansion]{basictext}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Berry--Keating operator, spectral synthesis and the zeroes of the Riemann zeta function},pdfauthor={Jan van Neerven}}

\let\le\leqslant
\let\ge\geqslant

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathsf D}
\newcommand{\K}{\mathcal K}
\newcommand{\PP}{\mathcal P}
\newcommand{\BB}{\mathcal B}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dt}{\,\frac{\mathrm dt}{t}}
\newcommand{\half}{\tfrac12}
\newcommand{\iprod}[2]{(#1\mid #2)}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\sinc}{sinc}
\DeclareMathOperator{\Var}{Var}
\newcommand{\HH}{\mathcal H}
\newcommand{\NN}{\mathcal N}
\newcommand{\res}{\mathcal R}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ess}{\mathrm{ess}}

\title[The Berry--Keating operator and zeta zeroes]
{The Berry--Keating operator, spectral synthesis\\
 and the zeroes of the Riemann zeta function}
\author{Jan van Neerven}
\address{Delft Institute of Applied Mathematics\\
Delft University of Technology\\
P.O. Box 5031\\
2600 GA Delft\\
The Netherlands}
\email{J.M.A.M.vanNeerven@tudelft.nl}
\date{2 January 2027}

\begin{document}

\begin{abstract}
We realise the nontrivial zeroes of the Riemann zeta function as
the spectrum of $\ii H_{\mathrm{BK}}$ on a Hilbert space defined
without reference to the zeroes. Here $H_{\mathrm{BK}}$ is the
Berry--Keating differential expression
\[
  H_{\mathrm{BK}}=\half(QP+PQ)
    =-\ii\Bigl(t\frac{\mathrm d}{\mathrm dt}+\half I\Bigr),
\]
where $Q$ is multiplication by $t$ and $P=-\ii\,\mathrm d/\mathrm dt$.
In logarithmic coordinates the space consists of all
$F\in L^2(\R,(1+x^2)\e^{-|x|}\dd x)$ satisfying $F*K=0$, where
\[
  K(x)=\psi(\e^{-x}),\qquad
  \psi(t)=\sqrt t\Bigl(\frac1t-\frac1{\e^t-1}\Bigr).
\]

If $G$ denotes the generator of translations on this space, the
realisation of $\ii H_{\mathrm{BK}}$ is $\half I+G$. It has compact
resolvent, and each zero of order $m$ gives rise to a single Jordan
block of size $m$. We prove that every closed translation-invariant
subspace is the closed span of the generalised eigenvectors of $G$
it contains.

For $s\ne0$ the essential spectrum of translation by $s$ fills the
closed annulus with radii $\e^{-|s|/2}$ and $\e^{|s|/2}$. This already
holds on the closed span of the functions $x\mapsto\e^{\ii\gamma x}$
with $\gamma\in\R$ and $\zeta(\half+\ii\gamma)=0$, where the generator
has purely imaginary spectrum.

In the mean square norm these same characters are orthonormal
and the dilations are unitary. By passing to successive quotients
along the Jordan chains we obtain a second Hilbert space on which
the selfadjoint generator of dilations has precisely the critical-line
ordinates as eigenvalues. A zero of order $m$ now gives an eigenspace
of dimension $m$. From the finite sums $\sum_{n\le k}\e^{-nt}$ we
construct bounded selfadjoint approximations without using the
ordinates as input and prove convergence in the norm resolvent sense.
\end{abstract}
\maketitle
\section{Introduction}

Let $N$ be a selfadjoint operator with simple spectrum
$\{1,2,\ldots\}$. For $t>0$ the eigenvalues of $\e^{-tN}$ form
a summable geometric progression. Thus
\[
  \Tr(\e^{-tN})=\sum_{n=1}^\infty \e^{-nt}
       =\frac{\e^{-t}}{1-\e^{-t}}=\frac1{\e^t-1}.
\]
Replacing the sum by the integral of $\e^{-ty}$ over $y>0$ gives
$1/t$. Near zero, $\e^t-1=t(1+t/2+O(t^2))$, so the trace is
$1/t-\half+O(t)$. The integral minus the trace therefore tends
to $\half$ at zero and is asymptotic to $1/t$ at infinity. Multiplication by $\sqrt t$ therefore gives
the same rate of decay at the two ends of the multiplicative
half-line. This leads us to the kernel
\begin{equation}\label{intro:psi}
 \psi(t)=\sqrt t\Bigl(\int_0^\infty\e^{-ty}\dd y-\Tr(\e^{-tN})\Bigr)
        =\sqrt t\Bigl(\frac1t-\frac1{\e^t-1}\Bigr)\qquad(t>0).
\end{equation}
We call $\Tr(\e^{-tN})$ the \emph{Poisson trace}. Indeed, for
$N=\pi^{-1}\sqrt{-\Delta}$, with $\Delta$ the Dirichlet Laplacian on
$L^2(0,1)$, the operators $\e^{-tN}$ form, up to a rescaling of $t$,
the Poisson semigroup $(\e^{-t\sqrt{-\Delta}})_{t\ge0}$.
We study the solutions of the equations
\begin{equation}\label{intro:tests}
   \int_0^\infty w(t)\psi(nt)\dt=0\qquad(n=1,2,\ldots).
\end{equation}
These equations arise naturally in the study of weighted
Calder\'on formulas \cite{WC,UC}. For a given kernel $\psi$ we call
$w$ a \emph{weight} and write
\[
 g_w(\xi)=\int_0^\infty w(t)\psi(t\xi)\dt\qquad(\xi>0)
\]
for the \emph{symbol} it represents, whenever the integral converges.
Two weights represent the same symbol precisely when their difference
is a \emph{null weight}, that is, a weight whose symbol vanishes
identically. Applying the operator integral
\[
   T(w)h=\int_0^\infty w(t)\psi(tN)h\dt
\]
to an eigenvector $e_n$ of $N$ with eigenvalue $n$ gives
\[
   T(w)e_n=\int_0^\infty w(t)\psi(nt)e_n\dt=g_w(n)e_n .
\]
Thus we can test the operator integral on a complete orthonormal
basis while sampling its symbol only at the positive integers.
A first issue is whether vanishing at these sample points forces
the whole symbol to vanish.

A single power already reveals the connection with the Riemann
zeta function. For $w_\rho(t)=t^{\rho-1/2}$, substituting
$y=t\xi$ takes the factor $\xi^{1/2-\rho}$ outside the integral.
The remaining integral is the Mellin transform of the difference
in \eqref{intro:psi}. The subtraction at zero is what allows us to
work inside the critical strip. We obtain in Lemma~\ref{lem:mellin}
\begin{equation}\label{intro:rho}
 g_{w_\rho}(\xi)=-\Gamma(\rho)\zeta(\rho)\xi^{1/2-\rho}
          \qquad(0<\re\rho<1).
\end{equation}
Thus $w_\rho$ solves \eqref{intro:tests} precisely when
$\zeta(\rho)=0$. For a single power it suffices to take $n=1$.
For sums of powers one must rule out cancellation at the positive
integers. Passing to a closed space of solutions raises a further issue.
The calculation on powers leaves open whether the dilation generator
has further spectrum and what the spectrum of a single dilation is.
We shall determine both spectra on a Hilbert space defined directly
by \eqref{intro:tests}. In this space each zero contributes one
Jordan block of size equal to its order. For zeroes on the critical line the same
integral conditions also lead to a selfadjoint dilation generator on a
second Hilbert space, where the order is the dimension of an eigenspace.

\subsection{Values at the integers and null weights}\label{sec:introSamples}
For the kernel \eqref{intro:psi} we prove in Section~\ref{sec:samples}
that the values $g_w(n)$, $n\ge1$, determine the symbol throughout the
right half-plane provided that
\[
           \int_0^\infty |w(t)|\min(t^{1/2},t^{-1/2})\dt<\infty .
\]
This is precisely the condition for absolute convergence of the
integral defining $g_w(1)$. For all such weights the operator integral $T(w)$
converges on $\D(N^{1/2})$, and this is the largest common domain
of convergence (Lemma~\ref{lem:sampling}).
The condition holds for $w\in L^p((0,\infty),\mathrm dt/t)$, $1\le p\le\infty$,
and for measurable weights satisfying
\begin{equation}\label{intro:growth}
  |w(t)|\le C(1+|\log t|)^k\max(t^a,t^{-a})
       \qquad(0\le a<\half,\ k=0,1,\ldots)
\end{equation}
almost everywhere. The uniqueness assertion follows by observing
that $g_w(z)/(1+z)^2$ is bounded and holomorphic on $\re z>\half$,
where the positive integers form a uniqueness set. By this we mean
that a bounded holomorphic function on this half-plane which vanishes
at all positive integers vanishes identically. This is where the
spacing of the sample points enters. The Blaschke condition for
the zeroes of a nonzero bounded holomorphic function on this
half-plane would require convergence of
$\sum_{n\ge1}(n-\half)/(1+(n-\half)^2)$, whose terms are
asymptotic to $1/n$.

A change of variables now explains the role of dilations. For
$s\in\R$ we put $y=\e^st$ in the symbol of the dilated weight. Since
$\dd y/y=\mathrm dt/t$, we have
\[
 (U_sw)(t):=w(\e^st),\qquad g_{U_sw}(\xi)=g_w(\e^{-s}\xi)
             \qquad(s\in\R).
\]

The arguments $\e^{-s}n$ need not be integers. If $w$ solves \eqref{intro:tests},
uniqueness gives $g_w(\e^{-s}n)=0$ for every $n$. Thus $U_sw$
also solves \eqref{intro:tests}.

There is a useful additive description of this invariance. We put
$F(x)=w(\e^x)$ and $K(x)=\psi(\e^{-x})$. With $t=\e^y$ we have
\[
 g_w(\e^{-x})=\int_\R F(y)\psi(\e^{y-x})\dd y=(F*K)(x).
\]
Thus a null weight gives a solution of $F*K=0$.
Taking $t=\e^{-x}$ in the Fourier transform of $K$ gives
\[
 \widehat K(u)=\int_\R \e^{-\ii ux}K(x)\dd x
    =\int_0^\infty t^{\ii u}\psi(t)\dt
    =-\Gamma(\half+\ii u)\zeta(\half+\ii u).
\]
If $F\in L^2(\R)$, then $\widehat F\,\widehat K=0$ almost
everywhere. The real zeroes of $\widehat K$ form a discrete set,
so an $L^2$ function supported there vanishes almost everywhere.
Plancherel's theorem now gives $F=0$. Bounded solutions behave
differently, since a single oscillation at a zero of $\widehat K$
is allowed.

We write $\chi_u(t)=t^{\ii u}$ and denote the set of critical-line ordinates by
\[
             Z=\{\gamma\in\R:\zeta(\half+\ii\gamma)=0\}.
\]
For the spaces
$L^p$ with measure $\mathrm dt/t$, Theorem~\ref{thm:sampled} gives
\[
 \{w\in L^p:g_w=0\}=\{0\} \ (1\le p<\infty),\quad 
   \{w\in L^\infty:g_w=0\}
     =\overline{\operatorname{span}}^{\,\mathrm{weak}^*}
        \{\chi_\gamma:\gamma\in Z\}.
\]
If $w$ is a bounded null weight and $x\mapsto w(\e^x)$ is uniformly
continuous, the approximation by finite sums can be made uniform.

\subsection{The Berry--Keating operator}\label{sec:introBK}
We write $Q$ for multiplication by $t$ and put $P=-\ii\,\mathrm d/\mathrm dt$.
The symmetrised quantisation of the classical Hamiltonian $tp$
considered by Berry and Keating \cite[Section~6, (6.3)--(6.5)]{BK} is
\[
 H_{\mathrm{BK}}=\half(QP+PQ),\qquad
 L:=\ii H_{\mathrm{BK}}=t\frac{\mathrm d}{\mathrm dt}+\half I .
\]
Indeed, $PQw=-\ii(w+tw')$ and $QPw=-\ii tw'$. The equation
$Lw=\rho w$ reduces to $(t^{1/2-\rho}w(t))'=0$, so its solutions
are the multiples of $w_\rho$. It is convergence in \eqref{intro:rho}
that restricts $\rho$ to the critical strip.

To see where multiplicity enters, we write
\[
   w_{\rho}^{[k]}(t):=\frac1{k!}\frac{\mathrm d^k}{\mathrm d\rho^k}
           t^{\rho-1/2}
        =\frac1{k!}t^{\rho-1/2}(\log t)^k .
\]
On a closed substrip inside $0<\re\rho<1$ the integrand in
\eqref{intro:rho} still has an integrable majorant after multiplication
by any fixed power of $\log t$. We may therefore differentiate under
the integral. If $\rho$ is a zero of order $m$, the first $m$ Taylor
coefficients of the right hand side vanish. Thus $w_\rho^{[k]}$ is a
null weight for $0\le k<m$. Differentiating $Lw_\rho=\rho w_\rho$
gives
\[
   (L-\rho I)w_\rho^{[0]}=0,\qquad
   (L-\rho I)w_\rho^{[k]}=w_\rho^{[k-1]}\quad(k\ge1).
\]
The factorials ensure that each step along this Jordan chain has
coefficient one.

By Theorem~\ref{thm:strip} these chains span the space $V$ of
all null weights in
\[
 \mathcal W=\operatorname{span}
  \{t^\beta(\log t)^k:|\re\beta|<\half,\ k=0,1,\ldots\}.
\]
Equivalently, $V=\ker\zeta(L)$ on $\mathcal W$, where $\zeta(L)$ is
defined by finite Taylor sums on the individual blocks. Among the
continuous weights satisfying \eqref{intro:growth} for some $a$ and
$k$, the elements of $\mathcal W$ are precisely those whose dilates
span a finite-dimensional space.

\emph{Integer dilations.}
Immediately after (6.8) in \cite[p.~262]{BK}, Berry and Keating
consider a formal superposition of the integer dilates of their
eigenfunction $f_u(t)=t^{-1/2+\ii u}$ with unit coefficients.
They obtain the factor $\zeta(\half-\ii u)$ and observe that their
construction gives no reason for this factor to vanish. They also
note that the positive integers do not form a group under
multiplication.

In \eqref{intro:tests} the integers dilate the kernel. To write the
tests in terms of $f$, we put $w(t)=\sqrt t\,f(t)$. Dividing by $\sqrt n$
gives
\[
  \int_0^\infty f(t)\Bigl(\frac1{nt}-\frac1{\e^{nt}-1}\Bigr)\dd t=0
       \qquad(n=1,2,\ldots).
\]
For $f=f_u$ and $|\im u|<\half$ the integral converges absolutely
and by \eqref{intro:rho} equals
\[
   -n^{-\half-\ii u}\Gamma(\half+\ii u)\zeta(\half+\ii u).
\]
The two zeta factors have the same zeroes in this strip by the
functional equation. Thus the vanishing of the symbol selects
precisely the formal eigenfunctions for which $\rho=\half+\ii u$
is a zero. For general weights satisfying \eqref{weightedL1},
Lemma~\ref{lem:sampling} explains why the tests at the integers
give a space of solutions invariant under \emph{all} positive
dilations.

It matters here whether the differential expression acts on the
weight or on the corresponding function. With $w_\rho(t)=\sqrt t\,f_u(t)$
we have
\[
 H_{\mathrm{BK}}w_\rho=-\ii\rho\,w_\rho,\qquad
 H_{\mathrm{BK}}f_u=-\ii(\rho-\half)f_u=u f_u .
\]
The second eigenvalue is real precisely on the critical line.
The integral tests impose no boundary condition on the usual
selfadjoint Berry--Keating operator. We next pass to a Hilbert
space of weights in which we determine the closure of $L$ on $V$
and prove that the Jordan chains span a dense subspace of the
solution space.

\subsection{The closed generator and spectral synthesis}
A Hilbert space in which all the weights of \eqref{intro:growth}
can be treated at once is
\begin{equation}\label{intro:H}
     \HH=L^2\bigl(\R,(1+x^2)\e^{-|x|}\dd x\bigr),\qquad F(x)=w(\e^x).
\end{equation}
The weight in this norm serves two purposes. For every $a<\half$ the exponential decay $\e^{-(1-2a)|x|}$ absorbs
all polynomial factors in the squared norm of a function satisfying
\eqref{intro:growth}. At the same time we need continuity of the
integral tests. The factor $1+x^2$ gives just the extra integrability
needed for Cauchy--Schwarz,
\[
 \int_\R |F(x)|\e^{-|x|/2}\dd x
 \le \|F\|_{\HH}\Bigl(\int_\R\frac{\dd x}{1+x^2}\Bigr)^{1/2}.
\]
The left hand side is the weighted integral in
Section~\ref{sec:introSamples}. It controls $|g_w(n)|$ for each
fixed $n$, so the common kernel $\NN$ of the tests is closed in $\HH$.

On $\NN$ the translations $U_s F=F(\cdot+s)$ form a strongly
continuous group. Its generator $G$ is differentiation with the domain
$\{F\in\NN:F'\in\HH\}$, where $F'$ is taken in the sense of distributions.

We prove in Theorem~\ref{thm:closed} that $G$ has compact resolvent and
\[
  \sigma(\half I+G)=\{\rho:0<\re\rho<1,\ \zeta(\rho)=0\}.
\]
The space $V$ of finite sums, written in logarithmic coordinates, is
a core. This means that for every $F\in\D(G)$ there are
$F_n\in V$ with $F_n\to F$ and $GF_n\to GF$ in $\HH$. The Jordan blocks described above account for the full algebraic
multiplicities. More generally, every closed subspace of $\NN$ invariant
under all translations is the closed span of the root vectors of $G$
it contains, that is, of the generalised eigenvectors in the kernels
of the operators $(G-\beta I)^j$. This property is known as spectral
synthesis.

The main analytic step is a result for groups on Banach spaces. A
convolution identity with a sufficiently rapidly decreasing kernel
allows one to approximate the resolvent in operator norm by linear
combinations of the coefficients of the principal parts of its Laurent
expansions at the poles (Lemma~\ref{lem:resolvent}). These coefficients
map into the corresponding root spaces. On an invariant subspace we
can apply the same approximation to the restricted group. The range
of its resolvent is dense there, so approximating the resolvent also
approximates a dense set of vectors by root vectors in the subspace.

Other growth conditions lead to different topologies of approximation.
For weights bounded by a constant multiple of $(1+|\log t|)^k$ we prove in
Section~\ref{sec:lp} that every null weight can be approximated in
the weak$^*$ topology of a weighted $L^\infty$ space by linear
combinations of
\[
   t^{\ii\gamma}(\log t)^j,\qquad
   \gamma\in Z,\qquad 0\le j\le k,\qquad
   j<\operatorname{ord}_{s=\half+\ii\gamma}\zeta(s).
\]
For a null weight $w$ in the weighted $L^1$ space of
Section~\ref{sec:introSamples}, Theorem~\ref{thm:synthesis} describes
the closed span of the translates of $F(x)=w(\e^x)$.
The function
\[
  \int_1^\infty t^{-z}w(t)\dt
      =\int_0^\infty \e^{-zx}F(x)\dd x\qquad(\re z>\half)
\]
has a meromorphic continuation to the plane. Each pole $\beta$ of
order $n$ contributes the functions $t^\beta(\log t)^j$, $0\le j<n$.
These functions generate the closed span of the dilates in that
weighted $L^1$ norm and also, in logarithmic coordinates, in $\HH$
if $F\in\HH$.
For continuous $w$ satisfying \eqref{intro:growth} this holds even
in the norm
\[
     \sup_{t>0}\min(t^b,t^{-b})|w(t)|\qquad(a<b<\half).
\]

\subsection{The spectrum of a single dilation}
We consider the characters corresponding to the critical line and put
\[
   \NN_0=\overline{\operatorname{span}}^{\,\HH}
             \{x\mapsto\e^{\ii\gamma x}:\gamma\in Z\}.
\]
On $\NN_0$ the generator has spectrum $\ii Z$, so exponentiating
its spectrum gives points on the unit circle. Nevertheless, for
$Y=\NN_0$ and for $Y=\NN$, Theorem~\ref{thm:annulus} gives
\[
  \sigma(U_s|_Y)=\sigma_{\ess}(U_s|_Y)=\sigma_{\rm ap}(U_s|_Y)
    =\{\lambda\in\C:\e^{-|s|/2}\le|\lambda|\le\e^{|s|/2}\}
                    \qquad(s\ne0).
\]
Here $\sigma_{\ess}$ is the spectrum modulo compact operators and
$\sigma_{\rm ap}$ is the approximate point spectrum. On $\NN_0$ the
eigenvalues are precisely the numbers $\e^{\ii s\gamma}$, $\gamma\in Z$.

To account for the rest of the spectrum we choose $T_j\to\infty$ so
that $[T_j,T_j+1/j]$ contains at least $j+1$ distinct critical-line
ordinates. For each fixed $|\re\beta|<\half$ we approximate
$x\mapsto\e^{(\ii T_j+\beta)x}$ in $\HH$ by linear combinations of
the corresponding characters. An application of Schwarz's lemma gives
an error decreasing geometrically in $j$, independently of the gaps
between the ordinates. To see the effect on the spectrum, we note that
translation by $s$ multiplies the function being approximated by
$\e^{\ii sT_j}\e^{s\beta}$. Along a subsequence the first factor has
a limit on the unit circle. Varying $\im\beta$ then supplies every
argument, while varying $\re\beta$ supplies every radius in the
open annulus. After normalisation the approximants converge weakly to
zero. Every compact operator therefore sends them to a sequence
converging to zero in norm. This is why the annulus persists
modulo compact operators.

Along the same sequence the resolvent of the
generator $G_0$ on $\NN_0$ satisfies
\[
  \lim_{j\to\infty}\big\|((z+\ii T_j)I-G_0)^{-1}\big\|
   =\begin{cases}
       \infty,&0<|\re z|\le\half,\\[2pt]
       (|\re z|-\half)^{-1},&|\re z|>\half .
     \end{cases}
\]
Thus the resolvent can be arbitrarily large at a fixed positive
distance from the imaginary axis. Outside the strip the bound from
the group norm is sharp (Proposition~\ref{prop:lower}).

The radii depend on the norm. By Corollary~\ref{cor:othernorm},
closing the same character span in
$L^2(\R,\e^{-2b|x|}\dd x)$ with $0<b<\half$ leaves the generator
spectrum unchanged and replaces the radii by $\e^{\pm b|s|}$.
An equivalent norm leaves the spectrum of each $U_s$ unchanged,
since it leaves boundedness of an inverse unchanged. A unitary
operator has spectrum on the unit circle. The annulus therefore
rules out unitarity in any equivalent Hilbert norm on $\NN_0$,
already on a space generated by ordinary eigenvectors.

\subsection{The selfadjoint dilation generator}
On $V$ the eigenvalues of $H_{\mathrm{BK}}$ are $-\ii\rho$.
Since $0<\re\rho<1$, no inner product on $V$ makes this operator
symmetric. To see the distinction between the two dilation groups,
we put $\mathfrak D=-\ii t\,\mathrm d/\mathrm dt$. On these same weights
we have
\[
 L=\half I+\ii\mathfrak D,\qquad
 \e^{\ii s\mathfrak D}=U_s,\qquad
 \e^{\ii sH_{\mathrm{BK}}}=\e^{s/2}U_s,
\]
where the exponentials act on finite-dimensional invariant subspaces.
The maps $U_s$ preserve a common inner product on $V$ precisely when
all the nontrivial zeroes are simple and lie on the critical line
(Theorem~\ref{thm:strip}\,(3)). This is an assertion about an inner
product on an algebraic space. The annulus explains why the topology
of the completion matters even on the span of the characters.

To obtain a selfadjoint operator which also records multiplicities,
we restrict the exponents to the imaginary axis, separate the
successive powers of $\log t$ and change the norm. For instance, if
$\half+\ii\gamma$ is a double zero, then
\[
   w(t)=\chi_\gamma(t)\log t
    \quad\Longrightarrow\quad
    U_sw=\e^{\ii s\gamma}(w+s\chi_\gamma).
\]
In the quotient of $\operatorname{span}\{\chi_\gamma,w\}$ by
$\operatorname{span}\{\chi_\gamma\}$ the term $s\chi_\gamma$ disappears.
Thus $\chi_\gamma$ and the class of $w$ give two copies of the same
character. In general we take successive
quotients by the terms of lower degree in $\log t$ and give the
leading coefficient $q$ in each quotient the mean square norm
\[
 \|q\|_M^2=\lim_{R\to\infty}\frac1{2R}
          \int_{\e^{-R}}^{\e^R}|q(t)|^2\dt .
\]
For a finite sum $q=\sum_\gamma a_\gamma\chi_\gamma$ this gives
$\|q\|_M^2=\sum_\gamma|a_\gamma|^2$. Indeed, a cross term in the
average contains the factor
$\sin((\gamma-\eta)R)/((\gamma-\eta)R)$, which tends to zero
for $\gamma\ne\eta$. Dilations multiply the coefficients by
scalars of modulus one. On the Hilbert direct sum $\K$ of the
completions they form a unitary group with selfadjoint generator $D$. It has compact
resolvent and $\sigma(D)=Z$. If $\half+\ii\gamma$ is a zero of
order $m$, Theorems~\ref{thm:closed} and~\ref{thm:HP} give
\[
 \dim\ker\bigl((G-\ii\gamma I)^r\bigr)=\min\{r,m\}\quad(r=1,2,\ldots),
 \qquad \dim\ker(D-\gamma I)=m .
\]
The $m$ vectors of a single Jordan chain in $\NN$ thus give rise to
$m$ orthogonal eigenvectors in $\K$, one in each of the first $m$
summands. We construct $\K$ and $D$ for general kernels by means of
vanishing integrals in Section~\ref{sec:weights}. For the Poisson trace
kernel we identify the summands with the completed quotients in
Section~\ref{sec:HP}.

The usual selfadjoint Berry--Keating operator acts on yet another
space. Under the unitary change of density
\[
 J:L^2((0,\infty),\mathrm dt)\to L^2((0,\infty),\mathrm dt/t),
       \qquad (Jf)(t)=\sqrt t\,f(t),
\]
we have $JH_{\mathrm{BK}}J^{-1}=\mathfrak D$ on $C_c^\infty(0,\infty)$.
Putting $x=\log t$ gives $-\ii\,\mathrm d/\mathrm dx$ on the real
line, with purely absolutely continuous spectrum $\R$. The generalised
eigenfunctions $t^{-1/2+\ii u}$ become the characters $\chi_u$.
Berry and Keating introduce cutoffs in position and momentum and
recover the two growing terms of the smoothed zero count by counting
phase-space cells. In our construction \eqref{intro:tests} selects
individual characters $\chi_\gamma$. The vanishing result for $p=2$
explains why this selection requires a change of space.

The usual $L^2$ space still allows us to detect the critical-line
ordinates and their multiplicities. In Section~\ref{sec:quotients}
we construct approximate eigenvectors $f_{R,u}$ of $H_{\mathrm{BK}}$
at every real $u$. We put $c(u)=\int_0^\infty t^{\ii u}\psi(t)\dt$.
For every integer $r\ge1$, the point $\half+\ii u$ is a zero of
$\zeta$ of order at least $r$ precisely when
\[
  \lim_{R\to\infty}\|c^{(j)}(H_{\mathrm{BK}})f_{R,u}\|_2=0
           \qquad(0\le j<r).
\]

In Section~\ref{sec:absorption} we interpret the Berry--Keating
operator on $\NN$ as the effective Hamiltonian of a system subject
to absorption. In logarithmic coordinates a wave travels through
a medium whose absorption rate is determined by the weight. The
convolution condition $F*K=0$ selects the states. For a nontrivial
zero $\rho=\sigma+\ii\gamma$ the corresponding eigenstate has mean
lifetime $1/(2\sigma)$. A measurement of energy in a larger,
conservative system gives a Lorentzian line centred at $\gamma$
with full width $2\sigma$ at half maximum. Two superpositions can
have identical energy distributions and different mean lifetimes.
Some states in $\NN_0$ have infinite mean lifetime even though
absorption occurs with probability one.

We compare this loss of probability with Connes's interpretation of
the critical zeroes as missing spectral lines. For a critical-line
character the convolution response vanishes, whereas the energy
density peaks at the corresponding ordinate.

Starting with the norm of $\NN_0$, we vary the weight on the
character span and use the least damping that makes the evolution
contractive in each norm. As the damping $b$ tends to zero, the
energy law of each fixed finite sum converges weakly to the
spectral measure of $D|_{\K_1}$ for the same sum normalised in
the mean square norm. If each limiting line is broadened to width $2b$, the
error in total variation is $O_f(b^2\log(1/b))$ for each fixed
nonzero finite sum $f$ (Proposition~\ref{prop:sharp}). The relative
phase matters. For two distinct characters the error vanishes for
their sum and difference, whereas a relative phase of $\pi/2$
attains the stated order.

Appendix~\ref{sec:prolate} compares this construction with the prolate
spheroidal wave operator of Connes and Moscovici \cite{CM}. After the
change of density $J$ the part of this operator which is quadratic in
the generator of dilations acts as $-L(I-L)$, so $\rho$ and $1-\rho$ give the same eigenvalue
on $V$. The full conjugated expression sends every nonzero element
of $\mathcal W$ outside $\mathcal W$. We also explain why the choice
$\lambda=\sqrt2$ in \cite{CM} gives agreement with the first two
terms of the Riemann--von Mangoldt formula.

\subsection{The Hilbert--P\'olya problem}
In a letter to Andrew Odlyzko dated 3 January 1982, George P\'olya recalled a
conversation with Edmund Landau in G\"ottingen some seventy years earlier
\cite{Polya}. Landau had asked whether there was a physical reason for
the Riemann hypothesis. P\'olya's suggestion was to look for a physical problem
for which the reality of the eigenvalues would amount to the Riemann
hypothesis. This suggestion has come to be associated with the names of
Hilbert and P\'olya. To see the connection, we observe that for a zero
$\rho=\sigma+\ii\gamma$ the relevant
parameter is $-\ii(\rho-\half)=\gamma-\ii(\sigma-\half)$, which is real
precisely when $\sigma=\half$. A spectral explanation would therefore follow if,
without first using their location, we could identify \emph{all} the
nontrivial zeroes, with their multiplicities, as the eigenvalues of
$\half I+\ii D$ for a selfadjoint operator $D$.

The operator $\half I+G$ on $\NN$ accounts for the whole strip.
The obstruction to taking $D=-\ii G$ is already visible on $\NN_0$.
If $-\ii G$ were selfadjoint in an equivalent Hilbert norm, its
unitary group would have to be $U_s$ by uniqueness of the group
generated by $G$. This contradicts Theorem~\ref{thm:annulus}.

In constructing the selfadjoint operator on $\K$ we restrict the
Mellin parameter to $s=\half+\ii u$ with $u$ real. This construction
therefore accounts for the critical-line zeroes. As a consequence of
the Riemann hypothesis these exhaust the nontrivial zeroes, but the
construction itself gives no independent argument for their location.
Indeed, the example at the beginning of Section~\ref{sec:strip}
shows how to introduce additional zeroes off the line by changing
the kernel while leaving $\K$ and $D$ unchanged.

The distinction between finding the spectral parameters and realising
them on a given Hilbert space is important here. The Poisson trace and
the vanishing of the Calder\'on integrals define $\K$ and $D$ without
using any list of zeroes. To realise $D$ on the space on which $N$
acts, we enumerate the positive critical-line ordinates $\gamma_j$ in
nondecreasing order, with repetitions according to multiplicity, and
interpolate
\[
    m\bigl((2j-1)^2\bigr)=\gamma_j,\qquad
    m\bigl((2j)^2\bigr)=-\gamma_j\qquad(j\ge1).
\]
Theorem~\ref{thm:diag} supplies an entire interpolant of order at
most one half for any prescribed sequence of at most linear growth.

The resulting operator $m(N^2)$ is unitarily equivalent to $D$.
To compare domains, we write $h=\sum_n h_ne_n$ in an orthonormal
eigenbasis of $N$. Membership in $\D(m(N^2))$ amounts to
$\sum_n |m(n^2)|^2|h_n|^2<\infty$. The bounds for the counting
function in Section~\ref{sec:HP} give
$\gamma_j\asymp j/\log(2+j)$. Since $n=2j-1$ or $2j$ in the
interpolation formula, $|m(n^2)|\asymp n/\log(2+n)$. It follows that
\[
       \D(m(N^2))=\D\Bigl(\frac{N}{\log(2+N)}\Bigr).
\]
The heat-regularised Calder\'on formula of our companion paper
\cite{UC} recovers $m(N^2)$ on precisely this domain. Without
regularisation the truncated integrals are unbounded on a suitable
vector in $\bigcap_{j\ge1}\D(N^j)$ (Theorem~\ref{thm:HP}).
We prove both assertions directly. For the second, a further
Laplace transform recovers the interpolant from its truncations
at the squares. This gives a short proof of the case of
\cite[Theorem~3.3(2)]{UC} needed here.

To approximate $m(N^2)$ without using the ordinates as input, we
return in Section~\ref{sec:approx} to the trace. From the partial
sums $\sum_{n\le k}\e^{-nt}$ of the Poisson trace we construct
approximations to
the counting function of the positive ordinates. Inverting these
approximations gives the diagonal entries of bounded selfadjoint
operators $J_k$ for which
\[
 \lim_{k\to\infty}
 \big\|(J_k-\ii I)^{-1}-(m(N^2)-\ii I)^{-1}\big\|=0
 \qquad\text{(Theorem~\ref{normres}).}
\]
For each fixed ordinate we also estimate the error in its location
in terms of its multiplicity (Proposition~\ref{count}).

\emph{Related work.}
Scaling also underlies Connes's interpretation of the critical zeroes as an
absorption spectrum \cite[Section~III, Theorem~1]{Connes}. For the trivial
character the generator of the scaling action on a quotient of a
weighted $L^2$ space on the id\`ele classes has the critical-line
ordinates as its spectrum. Integrating the action against a test
function gives a trace class operator whose trace is the sum of the
Fourier transform of the test function over these ordinates, with
multiplicities
limited by the choice of weight \cite[Corollary~2]{Connes}. Meyer
obtains all the nontrivial zeroes with their algebraic multiplicities as eigenvalues of the
transpose of a generator on a nuclear Fr\'echet space
\cite[Corollary~4.2]{Meyer}. Other approaches use periodic scaling
actions \cite{CC}, scattering theory \cite{Uetake,VoM}, differential
equations \cite{Hedenmalm}, and a Jacobi matrix constructed
from moments \cite{VoJ}. In particular, Laugesen
\cite{Laugesen,LaugesenR} obtains compact resolvent, the algebraic
multiplicities and completeness of the root vectors for a Dirac
operator on the line.

A closely related construction is due to Le Blanc. On a quotient of
$L^2(\R,2\cosh(2ax)\dd x)$, $a>\half$, by the closed span of the
translates of a theta kernel, he obtains the numbers $\rho-\half$, with
$\rho$ a nontrivial zero, as eigenvalues with their Jordan blocks,
compact resolvent, and the closed annulus with radii $\e^{\pm a|s|}$ as
the essential spectrum of translation by $s\ne0$
\cite[Theorem~9.2, Proposition~13.3 and Theorem~14.3]{LeBlanc}.
Proposition~\ref{prop:theta} identifies the null space of this theta
convolution in \eqref{intro:H} with the space $\NN$ defined by the
conditions \eqref{intro:tests}. It embeds densely in the dual of Le Blanc's quotient, and
the different radii show that the embedding is proper. In the space
\eqref{intro:H}, which admits the limiting exponential rate, we prove
spectral synthesis in every closed translation-invariant subspace of
$\NN$ and show that the essential spectrum fills the annulus already
on $\NN_0$. We compare the two ways of recording
multiplicity in Section~\ref{sec:HP}.

For spectral approximation, Shi constructs finite real symmetric matrices
from Weil's explicit formula \cite{Shi}. As a consequence of the
Riemann hypothesis, Suzuki \cite{Suzuki} shows that the positive
eigenvalues of a
selfadjoint extension of differentiation associated with Weil's quadratic
form on a finite interval converge, as the interval expands, to the
distinct positive ordinates.

\emph{The Riemann hypothesis.}
Alp\"oge proved the Riemann hypothesis in collaboration with Anthropic's
Claude \cite{Alpoge}. Banks \cite{Banks} gives an exposition. For
a shorter Lean formalisation and its verification we refer to
\cite{SernauRH,Sutherland}. A second proof follows by taking
$K=\mathbb Q$ in OpenAI's result for the Dedekind zeta function of a
number field $K$ \cite{OpenAIRH}. For the verification of the Lean proof we refer to
Sutherland \cite{SutherlandERH}. None of our theorems requires
the Riemann hypothesis.

\emph{Conventions.}
All Hilbert spaces are complex, with inner products linear in the
first variable. For a strongly continuous unitary group we use
the convention $U_s=\e^{\ii sD}$ with $D$ selfadjoint. We use the
principal logarithm on the right half-plane and identify measurable
weights agreeing almost everywhere.

\section{Mellin transforms and dilation groups}\label{sec:weights}

We begin with a general kernel and a positive injective selfadjoint
operator $A$ in a Hilbert space $H$. Our first aim is to recover
the null weights among finite sums of characters from the vanishing
of the operator integral for $A$. We then use a sequence of such
conditions to determine the multiplicities of the real zeroes of the
Mellin transform of the kernel.

Throughout this section $\psi$ is Borel measurable on $(0,\infty)$
and nonzero on a set of positive measure. We assume that for
some $\delta>0$,
\begin{equation}\label{decay}
 |\psi(t)|\le C\min(t^\delta,t^{-\delta})\qquad(t>0).
\end{equation}

\subsection{The Mellin transform}
By \eqref{decay} the integral
\[
 c(u)=\int_0^\infty t^{\ii u}\psi(t)\dt
\]
converges absolutely for $|\im u|<\delta$, because $|t^{\ii u}|=t^{-\im u}$,
and defines a holomorphic function on this strip. Indeed, on each
closed substrip $|\im u|\le a<\delta$ the substitution $t=\e^v$
bounds the absolute value of the integrand, including the measure,
by $C\e^{-(\delta-a)|v|}\dd v$. This is integrable even after
multiplication by $|v|^k$ for any integer $k\ge0$. We call $c$ the
\emph{Mellin transform} of $\psi$. In the usual normalisation $c(u)$ is
the value of the Mellin transform of $\psi$ at $\ii u$. Differentiating
under the integral sign, as justified by this bound, gives
\begin{equation}\label{derivatives}
 c^{(k)}(u)=\int_0^\infty t^{\ii u}(\ii\log t)^k\psi(t)\dt
 \qquad(k=0,1,\ldots).
\end{equation}
Substituting $t=\e^v$ gives
\[
   c(u)=\int_{\R}\e^{\ii uv}\psi(\e^v)\dd v\quad(u\in\R),\qquad
   0<\int_{\R}|\psi(\e^v)|\dd v<\infty .
\]
Since the Fourier transform
is injective on $L^1(\R)$, we have $c\not\equiv0$. We put
\[
  Z:=\{\gamma\in\R:c(\gamma)=0\},\qquad
  \nu_\gamma:=\min\{k\ge1:c^{(k)}(\gamma)\ne0\}\quad(\gamma\in Z).
\]
By the identity theorem, $\#(Z\cap[-R,R])<\infty$ for every $R>0$ and
each zero has finite order $\nu_\gamma$.

For a bounded measurable weight $w$ the integral
\[
  g_w(\xi)=\int_0^\infty w(t)\psi(t\xi)\dt\qquad(\xi>0)
\]
converges absolutely. By the substitution $v=t\xi$,
\begin{equation}\label{character}
   g_{\chi_u}(\xi)=c(u)\xi^{-\ii u},\qquad
   \chi_u(t)=t^{\ii u}\quad(u\in\R).
\end{equation}
Thus $\chi_u$ is a null weight precisely when $u\in Z$.
The corresponding identity
$g_{\chi_u}(A)=c(u)A^{-\ii u}$ follows from the spectral theorem.
Here $\lambda^{-\ii u}=\exp(-\ii u\log\lambda)$ for $\lambda>0$.
Its value at zero is immaterial, since the spectral projection at
zero is the projection onto $\ker A=\{0\}$. In particular the
imaginary powers are unitary even if $0\in\sigma(A)$.
For the sectorial version, where imaginary powers can be unbounded,
we refer to \cite[Section~6]{WC}.

\subsection{The mean square norm}
On the span of the characters,
\[
  \PP:=\operatorname{span}\{\chi_u:u\in\R\},
\]
we need a norm for which they are orthonormal.
Since $\int_0^\infty|\chi_u(t)|^2\dt=\infty$, we use the inner product
\[
 \iprod{v}{w}_M=\lim_{R\to\infty}\frac1{2R}
       \int_{\e^{-R}}^{\e^R}v(t)\overline{w(t)}\dt .
\]
For $\chi_u$ and $\chi_v$, substitution of $t=\e^s$ gives the mean of
$\e^{\ii(u-v)s}$ on $[-R,R]$,
\[
 \frac1{2R}\int_{-R}^R\e^{\ii(u-v)s}\dd s=
 \begin{cases}
    1, & u=v,\\[2pt]
    \dfrac{\sin((u-v)R)}{(u-v)R}, & u\ne v.
 \end{cases}
\]
Consequently the limit exists on $\PP$, and for distinct $u_1,\ldots,u_l$
we have
\begin{equation}\label{bohrnorm}
 \Big\|\sum_{j=1}^l \alpha_j\chi_{u_j}\Big\|_M^2=\sum_{j=1}^l|\alpha_j|^2 .
\end{equation}
In particular the coefficients in each such expansion are unique.
The map sending the characters to their coordinate vectors is
isometric and its range consists of all finitely supported vectors.
Thus the completion of $\PP$ in the mean square norm is
\[
  \BB:=\overline{\PP}^{\,\|\cdot\|_M}\simeq\ell^2(\R),\qquad
  \sum_{j=1}^l\alpha_j\chi_{u_j}\longmapsto
           \sum_{j=1}^l\alpha_j\mathbf 1_{\{u_j\}} .
\]
Here $\R$ carries counting measure. Each vector has at most
countably many nonzero coordinates, since for each $m\ge1$ only
finitely many can have modulus at least $1/m$.
In the variable $\log t$ this is the Hilbert space of Besicovitch
almost periodic functions of order two. In defining subspaces of $\BB$
we integrate only elements of $\PP$, so no choice of pointwise
representatives in the completion is needed.

\subsection{Independence of the imaginary powers}
By \eqref{character}, a combination of characters gives a combination of
the unitary operators $A^{-\ii u}$. To exclude cancellations between
different imaginary powers we need a condition on the spectrum. We say that
$\sigma(A)$ is \emph{logarithmically dense at infinity} if
\begin{equation}\label{LD}
  \forall\,\kappa>1\quad \exists\,r_\kappa>0\quad
  \forall\,r\ge r_\kappa\colon\quad
     \sigma(A)\cap[r,\kappa r]\ne\emptyset .
\end{equation}
This holds, for instance, if
$\sigma(A)$ contains a sequence $\lambda_n\to\infty$ with
$\lambda_{n+1}/\lambda_n\to1$, such as $\lambda_n=n^a$ with $a>0$.
Indeed, for large $r$ the first term $\lambda_n\ge r$ has
$\lambda_{n-1}<r$ and $\lambda_n\le\kappa\lambda_{n-1}<\kappa r$.

\begin{lemma}\label{lem:indep}
Suppose that $\sigma(A)$ is logarithmically dense at infinity. Let
$q(s)=\sum_{j=1}^l\alpha_j\e^{\ii u_js}$ with distinct real numbers $u_j$ and
scalars $\alpha_j$. Then
\[
  \Big\|\sum_{j=1}^l\alpha_j A^{\ii u_j}\Big\|
  =\sup_{\lambda\in\sigma(A)\setminus\{0\}}|q(\log\lambda)|
  =\sup_{s\in\R}|q(s)|.
\]
In particular the operators $A^{\ii u}$, $u\in\R$, are linearly independent.
\end{lemma}
\begin{proof}
The spectral theorem bounds the operator norm by the first
supremum. For the reverse inequality we fix $\lambda>0$ in $\sigma(A)$.
By continuity, $|q(\log\xi)|\ge|q(\log\lambda)|-\varepsilon$
on a small open interval about $\lambda$. Its spectral projection
is nonzero, since the support of the spectral measure is $\sigma(A)$.
Applying the operator to a unit vector in the range of this projection
gives the desired lower bound as $\varepsilon\downarrow0$.

For the second equality we use recurrence of the values of $q$.
The translates of $q$ form a totally bounded set in the supremum norm.
Indeed, they lie in the compact image of the torus $\mathbb T^l$
under the continuous map
$(z_j)_j\mapsto\sum_j\alpha_j z_j\e^{\ii u_j\,\cdot}$.
Given $\varepsilon>0$, we choose $s_1,\ldots,s_m$ so that for every $s$
there is an $s_j$ with
\[
  \|q(\cdot+s-s_j)-q\|_\infty
      =\|q(\cdot+s)-q(\cdot+s_j)\|_\infty<\varepsilon .
\]
We fix $x\in\R$ and set $y=x+s-s_j$. Since the $s_j$ form a finite
set, taking $s$ large gives arbitrarily large $y$ with
$|q(y)-q(x)|<\varepsilon$. By uniform continuity we choose $\eta>0$
such that $|q(y+v)-q(y)|<\varepsilon$ for $0\le v\le\eta$ and all $y$.
For $y$ sufficiently large, \eqref{LD} with $\kappa=\e^\eta$
gives a spectral point $\lambda\in[\e^y,\e^{y+\eta}]$. Hence
$|q(\log\lambda)-q(x)|<2\varepsilon$. This proves the second
equality. If the operator sum vanishes, then $q=0$, so all its
coefficients vanish by \eqref{bohrnorm} in logarithmic coordinates.
\end{proof}

Some condition is needed here. If $\sigma(A)=\{2^n:n\ge1\}$, then
$A^{\ii u}=I$ for $u=2\pi/\log2$.

\subsection{The null spaces}
For $k=0,1,\ldots$ we have, by \eqref{decay},
\[
  \psi_k(\xi):=(\ii\log\xi)^k\psi(\xi)\quad(\xi>0),\qquad
  \int_0^\infty|\psi_k(\xi)|\,\frac{\mathrm d\xi}{\xi}<\infty .
\]
For $w\in\PP$ we define a bounded operator on $H$ by
\[
 T_kw=\int_0^\infty w(t)\psi_k(tA)\dt .
\]

Here and below the integral is the limit on each vector of the
integrals over $[a,b]$ as $a\downarrow0$ and $b\to\infty$.
To justify the definition, we let $E$ be the spectral measure of $A$,
fix $h\in H$ and put $\mu_h(B)=\|E(B)h\|^2$. The measure $\mu_h$
has no mass at zero since $A$ is injective. The map
$t\mapsto\psi_k(tA)h$ is weakly measurable by the spectral theorem
and the joint Borel measurability of $(t,\xi)\mapsto\psi_k(t\xi)$.
It takes its values in the cyclic spectral subspace generated by $h$,
which is isometric to the separable space $L^2(\mu_h)$. Expanding
in an orthonormal basis of this subspace gives a sequence of
measurable finite sums converging in norm at each $t$. This proves
strong measurability without any separability assumption on $H$.
For $0<a<b<\infty$ we put
\[
   q_{a,b}(\xi)=\int_a^b w(t)\psi_k(t\xi)\dt .
\]
Pairing with a vector in $H$ and applying Fubini's theorem to
the spectral integral gives
\[
   \int_a^b w(t)\psi_k(tA)h\dt=q_{a,b}(A)h,
\]
since $w$ and $\psi_k$ are bounded. More explicitly, on pairing
with $h'\in H$ the spectral measure becomes the complex measure
$B\mapsto\iprod{E(B)h}{h'}$, whose total variation is at most
$\|h\|\|h'\|$ by orthogonality and Cauchy--Schwarz. This gives
absolute integrability on the product with $[a,b]$.
For $\xi>0$ the substitution
$v=t\xi$ gives
\[
 \Bigl|\int_a^b w(t)\psi_k(t\xi)\dt\Bigr|
 \le\|w\|_\infty\int_0^\infty|\psi_k(v)|\,\frac{\mathrm dv}{v}.
\]
The estimate also holds with absolute values inside the integral.
Consequently $q_{a,b}$ has a bounded pointwise limit $q$, and
\[
 \|q_{a,b}(A)h-q(A)h\|^2
     =\int_{(0,\infty)} |q_{a,b}-q|^2\dd\mu_h\to0
\]
by dominated convergence. Thus $T_kw=q(A)$, in particular
$T_0w=g_w(A)$.

Any two Borel representatives satisfying \eqref{decay} and agreeing
almost everywhere give the same scalar integral for every $\xi>0$,
hence the same $T_kw$.

For $w=\chi_u$
the same substitution and \eqref{derivatives} give
\[
   \int_0^\infty t^{\ii u}\bigl(\ii\log(t\xi)\bigr)^k\psi(t\xi)\dt
   =\xi^{-\ii u}\int_0^\infty v^{\ii u}(\ii\log v)^k\psi(v)\,\frac{\mathrm dv}{v}
   =c^{(k)}(u)\,\xi^{-\ii u}\qquad(\xi>0),
\]
that is,
\begin{equation}\label{diagT}
             T_k\chi_u=c^{(k)}(u)A^{-\ii u}.
\end{equation}
It is precisely because $\psi_k(t\xi)$ contains $\log(t\xi)$ that the
substitution $v=t\xi$ gives the derivative in \eqref{diagT} without
additional terms.

For $r=1,2,\ldots$ we define
\begin{equation}\label{spaces}
 \K_r=\overline{\{w\in\PP:T_kw=0
                         \ \text{for }0\le k<r\}}^{\,\BB},
 \qquad
 \K=\bigoplus_{r\ge1}\K_r.
\end{equation}
Although these subspaces of $\BB$ are decreasing, the direct sum in
\eqref{spaces} uses a separate copy of each. To see why, we suppose that
$c$ has a double zero at $u$. Then $T_k\chi_u=0$ for $k=0,1$ but not
for $k=2$, so $\chi_u$ occurs once in each of the first two summands. Since a selfadjoint operator has no nontrivial Jordan
blocks, we use these separate copies to record the order of a zero as
the multiplicity of an eigenvalue.

\begin{proposition}\label{prop:null}
Let $\psi$ be Borel measurable, nonzero on a set of positive measure
and satisfying \eqref{decay}. Suppose that $\sigma(A)$ is
logarithmically dense at infinity.
\begin{enumerate}
\item[\rm(1)] Let $w=\sum_{j=1}^l\alpha_j\chi_{u_j}$ with distinct $u_j$
and nonzero $\alpha_j$. For $r\ge1$ we put $Z_r:=\{\gamma\in Z:\nu_\gamma\ge r\}$.
Then
\[
   T_kw=0\quad(0\le k<r)
     \quad\Longleftrightarrow\quad
   \{u_1,\ldots,u_l\}\subseteq Z_r .
\]
\item[\rm(2)] The family $(\chi_\gamma)_{\gamma\in Z_r}$ is an
orthonormal basis of $\K_r$.
\item[\rm(3)] The dilations $U_sw(t)=w(\e^st)$, acting in each summand of
$\K$, extend to a strongly continuous unitary group on $\K$. Its
selfadjoint generator $D$ has compact resolvent, and
\[
 \sigma(D)=Z,\qquad
 \dim\ker(D-\gamma I)=\nu_\gamma \quad(\gamma\in Z).
\]
On the first summand alone every eigenvalue is simple.
\end{enumerate}
\end{proposition}
\begin{proof}
By \eqref{diagT},
\[
   T_kw=\sum_j\alpha_j\,c^{(k)}(u_j)\,A^{-\ii u_j}.
\]
The operators $A^{-\ii u_j}$ are linearly independent by
Lemma~\ref{lem:indep}, and the coefficients $\alpha_j$ are nonzero. Hence
$T_kw=0$ if and only if $c^{(k)}(u_j)=0$ for every $j$. The simultaneous
conditions for $k<r$ say precisely that $u_j$ is a zero of $c$ of order at
least $r$. This proves (1), and hence
\[
    \bigcap_{k=0}^{r-1}\ker T_k
      =\operatorname{span}\{\chi_\gamma:\gamma\in Z_r\}.
\]
Taking the closure in $\BB$ gives (2) by \eqref{spaces} and
\eqref{bohrnorm}.

We write $\chi_{\gamma,r}$ for the character $\chi_\gamma$ in the $r$th copy. The
identity $U_s\chi_{\gamma,r}=\e^{\ii s\gamma}\chi_{\gamma,r}$ gives an isometry on
finite sums with inverse $U_{-s}$. These operators therefore extend
to unitaries and satisfy the group law. For $w=\sum_{\gamma,r}
\alpha_{\gamma,r}\chi_{\gamma,r}$ we have
\[
  \|U_sw-w\|^2
       =\sum_{\gamma,r}|\e^{\ii s\gamma}-1|^2|\alpha_{\gamma,r}|^2
        \to0\qquad(s\to0)
\]
by dominated convergence, with majorant $4|\alpha_{\gamma,r}|^2$.
This proves strong continuity. The generator is the diagonal operator
\begin{equation}\label{generator}
 \D(D)=\Big\{w:\sum_{\gamma,r}\gamma^2|\alpha_{\gamma,r}|^2
                 <\infty\Big\},\qquad
 Dw=\sum_{\gamma,r}\gamma \alpha_{\gamma,r}\chi_{\gamma,r}.
\end{equation}
Indeed, for a vector in this domain the difference quotients
$(U_sw-w)/(\ii s)$ converge by
$|\e^{\ii s\gamma}-1|\le|s\gamma|$. Conversely, existence of a
limit forces its coefficients to be $\gamma \alpha_{\gamma,r}$, which
must be square summable. The diagonal operator is selfadjoint.
Indeed, testing the adjoint identity against each basis vector forces
the coefficients of $D^*w$ to be $\gamma\alpha_{\gamma,r}$ as well,
and this puts $w$ in $\D(D)$. The reverse inclusion follows by
symmetry since $\gamma$ is real. On finite sums $D$ acts as
$-\ii t\,\mathrm d/\mathrm dt$ in each copy.

Every bounded interval contains only finitely many points of $Z$, all of
finite order. For $z\notin Z$ the numbers $(\gamma-z)^{-1}$ are
therefore bounded. The diagonal operator with these entries maps
$\K$ into $\D(D)$, since $\gamma/(\gamma-z)=1+z/(\gamma-z)$
is bounded as well. It inverts $D-zI$ coordinate by coordinate.
Keeping only the entries with $|\gamma|\le R$ gives a finite-rank
operator, since each $\gamma$ occurs only $\nu_\gamma$ times.
The norm of the discarded part is at most $(R-|z|)^{-1}$ for
$R>|z|$. This proves compactness of the resolvent. Every $\gamma\in Z$
is an eigenvalue, and its eigenspace has as basis the copies
$\chi_{\gamma,r}$ with $1\le r\le\nu_\gamma$.
\end{proof}

\begin{remark}\label{rem:soft}
(i) The spaces $\K_r$ and the generator $D$ depend on $\psi$ only
through the real zeroes of $c$ and their orders. The spectral hypothesis on $A$ ensures the
independence in Lemma~\ref{lem:indep}. To see this directly, let
$D_{\BB}$ be the generator of dilations on $\BB$. By \eqref{bohrnorm}
the characters $\chi_u$, $u\in\R$, form an orthonormal basis of $\BB$,
and $D_{\BB}\chi_u=u\chi_u$. Since every $c^{(k)}$ is bounded on
$\R$ by \eqref{derivatives}, Proposition~\ref{prop:null}\,(2) gives
\[
 \K_r=\bigcap_{k=0}^{r-1}\ker c^{(k)}(D_{\BB}),\qquad
 D=\bigoplus_{r\ge1}D_{\BB}|_{\K_r}.
\]
Indeed, the functional calculus multiplies the coefficient of $\chi_u$
by $c^{(k)}(u)$. The common kernel therefore consists exactly of
the vectors supported on $Z_r$. Each of these coordinate subspaces
reduces $D_{\BB}$, which gives the direct sum formula with domain
\eqref{generator}.

For multiplicative convolution we use the convention
\[
    (f*g)(\xi)=\int_0^\infty f(t)g(\xi/t)\dt,\qquad
    \check w(t)=w(1/t).
\]
Thus $g_w=\check w*\psi$. For $w\in\PP$, Proposition~\ref{prop:null}\,(1)
with $r=1$ gives
\[
 (\check w*\psi)|_{\sigma(A)\setminus\{0\}}=0
 \quad\Longleftrightarrow\quad
 w\in\operatorname{span}\{\chi_\gamma:\gamma\in Z\}.
\]

(ii) We now suppose that $A$ has simple eigenvalues $1,2,3,\ldots$. Then the norm
of $\BB$ can be computed from the values on the spectrum. Indeed, for
$w\in\PP$,
\[
 \|w\|_M^2=\lim_{n\to\infty}\frac1{\log n}
                   \sum_{k=1}^n\frac{|w(k)|^2}{k}.
\]
On expanding the square this follows from
\[
   \sum_{k\le n}\frac1k=\log n+O(1),\qquad
   \sum_{k\le n}k^{-1+\ii a}=O_a(1)\quad(a\in\R\setminus\{0\}).
\]
For the second bound we compare the sum with an integral. Since the
derivative of $\xi^{-1+\ii a}$ has modulus $|{-1}+\ii a|\,\xi^{-2}$, we have
\[
   \Bigl|k^{-1+\ii a}-\int_k^{k+1}\xi^{-1+\ii a}\dd\xi\Bigr|
     \le\frac{|{-1}+\ii a|}{k^2},
   \qquad
   \int_1^n\xi^{-1+\ii a}\dd\xi=\frac{n^{\ii a}-1}{\ii a},
\]
and both the sum of the errors and the integral are bounded in $n$.

(iii) In \eqref{spaces} we first take the common null space in $\PP$ and
then pass to its closure. With the strong operator topology on the
range, $T_0$ on $\PP\subseteq\BB$ is not even closable. Indeed,
we take distinct $u_j\to u$ with $c(u)\ne0$ and put
$w_m=m^{-1}\sum_{j=1}^m\chi_{u_j}$. Then $\|w_m\|_M=m^{-1/2}$, whereas
\[
 T_0w_m=\frac1m\sum_{j=1}^m c(u_j)A^{-\ii u_j}
       \longrightarrow c(u)A^{-\ii u}\ne0
\]
strongly. Indeed, the spectral theorem gives
\[
  \|(A^{-\ii u_j}-A^{-\ii u})h\|^2
  =\int_{(0,\infty)}|\xi^{-\ii u_j}-\xi^{-\ii u}|^2\dd\mu_h(\xi)
     \to0
\]
by dominated convergence. We now use continuity of $c$ and take
arithmetic means. The closure of the graph thus contains two different
values at zero.

We now assume that $\sigma(A)$ satisfies \eqref{LD}. With the operator
norm on each factor, however, the map
\[
  \mathcal T_r:\PP\subseteq\BB\to\mathcal L(H)^r,\qquad
  w\mapsto(T_0w,\ldots,T_{r-1}w)
\]
is closable and $\ker\overline{\mathcal T_r}=\K_r$. Indeed, for
$w=\sum_u a_u\chi_u$, we put $q_k(s)=\sum_u a_uc^{(k)}(u)\e^{-\ii us}$.
By \eqref{diagT}, Lemma~\ref{lem:indep} and \eqref{bohrnorm},
\[
  \|T_kw\|=\|q_k\|_\infty,\qquad
  \|q_k\|_M^2=\sum_u|a_uc^{(k)}(u)|^2
             \le\|c^{(k)}\|_\infty^2\|w\|_M^2 ,
\]
where the mean on $\R$ is taken over $[-R,R]$. If $w_n\to0$ in $\BB$
and $\mathcal T_rw_n$ converges in norm, the corresponding $q_{k,n}$
are uniformly Cauchy by the first identity applied to differences.
We write $q$ for the uniform limit for a fixed $k$. The second identity
gives $\|q_{k,n}\|_M\to0$, and
\[
 \limsup_{R\to\infty}
 \Bigl(\frac1{2R}\int_{-R}^R |q(s)|^2\dd s\Bigr)^{1/2}
 \le\|q-q_{k,n}\|_\infty+\|q_{k,n}\|_M .
\]
Thus $q$ has mean square zero. Its translates are totally bounded,
since a finite $\varepsilon$-net for the translates of $q_{k,n}$
is a $2\varepsilon$-net for those of $q$ when
$\|q-q_{k,n}\|_\infty<\varepsilon$. If $q(x)\ne0$,
the proof of Lemma~\ref{lem:indep} with $\varepsilon=|q(x)|/2$
gives finitely many $s_j$ such that
\[
  \sum_{j=1}^m |q(x+s-s_j)|^2\ge |q(x)|^2/4 \qquad(s\in\R).
\]
Each translate still has mean square zero, since translating the
interval of integration by a fixed amount changes the average of a
bounded function by $O(1/R)$. Taking means now gives a contradiction.
Thus all the limits are zero, so $\|T_kw_n\|\to0$ for every $k<r$.
This proves closability.

Finally, we suppose $w_n\to w$ and $\mathcal T_rw_n\to0$. For any
$u\notin Z_r$ we choose $k<r$ with $c^{(k)}(u)\ne0$. Then
\[
 |\iprod{w_n}{\chi_u}_M c^{(k)}(u)|
    \le\|q_{k,n}\|_M\le\|q_{k,n}\|_\infty=\|T_kw_n\|\to0.
\]
Thus $\iprod{w}{\chi_u}_M=0$ outside $Z_r$, so $w\in\K_r$.
Conversely each $w\in\K_r$ is a limit of finite sums annihilated
by all the $T_k$, $k<r$, by \eqref{spaces}.
\end{remark}

\begin{example}[A dilation generator with double eigenvalues]\label{ex:double}
For the kernel $p(t)=t^{-1}\e^{-1/t}$ of \cite{UC},
the substitution $s=1/t$ gives
\[
 c_p(u)=\int_0^\infty t^{\ii u}p(t)\dt
       =\int_0^\infty s^{-\ii u}\e^{-s}\dd s
       =\Gamma(1-\ii u)\ne0\qquad(u\in\R).
\]
Thus $\K_1=\{0\}$ for this kernel if $\sigma(A)$ satisfies \eqref{LD}.
Keeping this assumption on $A$, we fix $a>0$ and take a sum of three dilates,
\[
 p_a(t)=p(t)+2p(\e^at)+p(\e^{2a}t).
\]
This positive kernel satisfies \eqref{decay}, since $p$ decays faster than
any power at zero and is $O(t^{-1})$ at infinity. Changing variables in
the last two integrals gives
\[
 c_{p_a}(u)=(1+\e^{-\ii au})^2\Gamma(1-\ii u).
\]
Its real zeroes are $\gamma_j=(2j+1)\pi/a$, $j\in\Z$, each of order two.
By Proposition~\ref{prop:null},
\[
 \K_1=\K_2,\qquad \K_r=\{0\}\quad(r\ge3),\qquad \K=\K_1\oplus\K_1.
\]

In the variable $s=\log t$ the characters $\chi_{\gamma_j}$ become
$\e^{\ii\gamma_j s}$. Since these functions are obtained by multiplying
the usual Fourier basis by $\e^{\ii\pi s/a}$, they form an orthonormal
basis of $L^2((0,a),\mathrm ds/a)$. Thus restriction to $(0,a)$ in the variable
$s$ extends from their span to a unitary map from $\K_1$ onto this
$L^2$ space. Since $\e^{\ii\gamma_j a}=-1$, dilations act by translation
of the antiperiodic extensions. In each copy the selfadjoint generator is
\[
 Df=-\ii f',\qquad
 \D(D)=\{f\in H^1(0,a):f(a)=-f(0)\}.
\]
Indeed, multiplication by $\e^{-\ii\pi s/a}$ turns the boundary
condition into the periodic one and the frequencies $\gamma_j$
into $2\pi j/a$. Since $1+\gamma_j^2$ is comparable to $1+j^2$,
the domain condition in \eqref{generator} is precisely the Fourier
coefficient criterion for the resulting periodic function to belong
to $H^1(0,a)$. Differentiation of the original series now holds in
$L^2$, since the series of derivatives converges in that space.

We can also record the double zero by allowing weights containing the
factor $\log t$. Indeed, differentiating
$g_{\chi_u}(\xi)=c_{p_a}(u)\xi^{-\ii u}$ at $u=\gamma_j$ shows that
both $\chi_{\gamma_j}$ and $\chi_{\gamma_j}\log t$ have identically zero
symbol. On their span the differential operator
$\mathfrak D=-\ii t\,\mathrm d/\mathrm dt$ satisfies
\[
 (\mathfrak D-\gamma_j I)(\chi_{\gamma_j}\log t)=-\ii\chi_{\gamma_j},
 \qquad (\mathfrak D-\gamma_j I)\chi_{\gamma_j}=0 .
\]
The weight $\chi_{\gamma_j}\log t$ thus gives a single Jordan block of
size two.
In $\K$ the same multiplicity is represented by two orthogonal
eigenvectors. We shall encounter these two constructions again in
Sections~\ref{sec:strip} and~\ref{sec:HP}.
\end{example}

\section{The Poisson trace and uniqueness from the values at the integers}\label{sec:samples}

For the kernel \eqref{intro:psi} we can dispense with the restriction
to finite sums of characters. We first identify its Mellin transform
and then prove that the positive integers form a uniqueness set for
the resulting symbols.

\subsection{Number operators}
For the rest of the paper $N$ is a selfadjoint operator in a separable
Hilbert space $H$ such that
\begin{equation}\label{number}
  \sigma(N)=\{1,2,3,\ldots\},\qquad \dim\ker(N-nI)=1\quad(n=1,2,\ldots).
\end{equation}
By analogy with the harmonic oscillator we call such an operator a
\emph{number operator}.
The spectral projections of the singletons $\{n\}$ have rank one
and sum strongly to the identity, since their union carries the
whole spectral measure. Choosing a unit vector $e_n$ in each range
therefore gives an orthonormal basis with $Ne_n=ne_n$. Writing
$h_n=\iprod{h}{e_n}$, we have
$\D(N)=\{h\in H:\sum_{n\ge1}n^2|h_n|^2<\infty\}$.
Mapping one such basis to another intertwines the operators and
maps their domains onto one another.
Examples are
\[
 \begin{aligned}
   Nh&=(nh_n)_{n\ge1} &&\text{on }\ell^2,\\
   N&=\half\Bigl(-\frac{\mathrm d^2}{\mathrm ds^2}+s^2\Bigr)+\half
        &&\text{on }L^2(\R),\\
   N&=-\ii\,\frac{\mathrm d}{\mathrm d\vartheta}
        &&\text{on }H^2(\mathbb T)\ominus\C1
           =\overline{\operatorname{span}}\{\e^{\ii n\vartheta}:n\ge1\},\\
   N&=\frac1\pi\sqrt{-\Delta} &&\text{on }L^2(0,1).
 \end{aligned}
\]
The second example is the shifted harmonic oscillator and the third
acts on the Hardy space of the circle modulo constants,
with closure taken in $L^2(\mathbb T)$. In the last example $\Delta$
is the Dirichlet Laplacian, so $N^2=-\Delta/\pi^2$.

The spectrum of $N$ is logarithmically dense at infinity, since
$(n+1)/n\to1$. In particular, the results of Section~\ref{sec:weights}
apply with $A=N$.

\subsection{The Poisson trace and its Mellin transform}
For $\xi>0$ the eigenvalues of $\e^{-\xi N}$ are summable and the geometric
series gives
\[
 \Tr(\e^{-\xi N})=\sum_{n\ge1}\e^{-n\xi}=\frac1{\e^\xi-1}.
\]
Replacing the sum by the integral $\int_0^\infty\e^{-y\xi}\dd y$
gives $1/\xi$. Their difference, taken in the order
\[
 b(\xi)=\frac1\xi-\frac1{\e^\xi-1},
\]
is the kernel associated with the exponential in the general
Nyman--Beurling criterion of B\'aez-Duarte \cite{BD}. More precisely,
the M\"untz transform
\[
   \sum_{n\ge1}g(n\xi)-\frac1\xi\int_0^\infty g(y)\dd y
\]
of $g(\xi)=\e^{-\xi}$ equals $-b(\xi)$. The same kernel occurs in
\cite{Exp}. Since $\e^\xi-1>\xi$ we have $0<b(\xi)<1/\xi$. At zero,
\[
   \e^\xi-1=\xi\bigl(1+\tfrac12\xi+O(\xi^2)\bigr),\qquad\text{and hence}\qquad
   b(\xi)=\tfrac12+O(\xi).
\]
In particular $b(\xi)\le C\min(1,\xi^{-1})$, and the kernel
\begin{equation}\label{psiN}
 \psi(\xi)=\sqrt \xi\,b(\xi)=\sqrt \xi\Bigl(\frac1\xi-\Tr(\e^{-\xi N})\Bigr)
\end{equation}
satisfies \eqref{decay} with $\delta=\half$.

\begin{lemma}\label{lem:mellin}
For $0<\re s<1$ one has
\[
 \int_0^\infty t^{s-1}b(t)\dd t=-\Gamma(s)\zeta(s).
\]
In particular the Mellin transform of the kernel \eqref{psiN} is
\[
 c(u)=-\Gamma(\half+\ii u)\zeta(\half+\ii u)\qquad(|\im u|<\half).
\]
\end{lemma}
\begin{proof}
Let $\re s>1$. The substitution $v=nt$ gives
$\int_0^\infty t^{s-1}\e^{-nt}\dd t=\Gamma(s)n^{-s}$, and the integrals of
the absolute values sum to $\Gamma(\re s)\sum_{n\ge1}n^{-\re s}<\infty$.
We may therefore integrate the geometric series
$\sum_{n\ge1}\e^{-nt}=1/(\e^t-1)$ term by term against $t^{s-1}$, and obtain
\[
   \Gamma(s)\zeta(s)=\int_0^\infty\frac{t^{s-1}}{\e^t-1}\dd t .
\]
We split this integral at $t=1$. On $(0,1)$ we add and subtract $1/t$ and
use $\int_0^1t^{s-2}\dd t=1/(s-1)$. This gives
\[
 \Gamma(s)\zeta(s)=
 \int_0^1 t^{s-1}\Bigl(\frac1{\e^t-1}-\frac1t\Bigr)\dd t
 +\frac1{s-1}+\int_1^\infty\frac{t^{s-1}}{\e^t-1}\dd t.
\]
On every strip $0<a\le\re s\le b_0<\infty$ the two integrands
are bounded in modulus by $Ct^{a-1}$ on $(0,1)$ and by
$Ct^{b_0-1}\e^{-t}$ on $(1,\infty)$, respectively. For the first
bound we used the cancellation at zero in $-b(t)$. Both integrals
are therefore holomorphic for $\re s>0$. By analytic
continuation the identity therefore holds for $\re s>0$, $s\ne1$.
For $0<\re s<1$ we may write
$1/(s-1)=-\int_1^\infty t^{s-2}\dd t$. Inserting this, we find
\[
 \Gamma(s)\zeta(s)=-\int_0^1t^{s-1}b(t)\dd t-\int_1^\infty t^{s-1}b(t)\dd t,
\]
which is the first identity. For the kernel \eqref{psiN} and
$s=\half+\ii u$ we have
\[
   c(u)=\int_0^\infty t^{\ii u}\sqrt t\,b(t)\dt=\int_0^\infty t^{s-1}b(t)\dd t,
\]
and $0<\re s<1$ if and only if $|\im u|<\half$. This gives the last
assertion.
\end{proof}

Euler's identity
\[
   \Gamma(s)\Gamma(1-s)=\frac{\pi}{\sin(\pi s)}
\]
shows that $\Gamma$ has no zeroes in $0<\re s<1$, because the right-hand
side has none and $\Gamma(1-s)$ is finite there. Thus for the present
kernel
\[
  Z=\{\gamma\in\R:\zeta(\half+\ii\gamma)=0\},\qquad
  \nu_\gamma=\operatorname{ord}_{s=\half+\ii\gamma}\zeta(s)\quad(\gamma\in Z).
\]
Since $b$ is positive, $c(0)>0$ and hence $0\notin Z$. Moreover,
$c(-u)=\overline{c(u)}$ for $u\in\R$ because $b$ is real, so
$Z=-Z$ and $\nu_{-\gamma}=\nu_\gamma$.

\begin{remark}\label{residual}
It is instructive to compare \eqref{character} for the kernel \eqref{psiN}
with the approximation problem in \cite{Exp}. For arbitrary scalars
$\alpha_1,\ldots,\alpha_n$ we put
\[
   F_n(\xi)=\sqrt\xi\,\Bigl(\e^{-\xi}-\sum_{k=1}^n\alpha_kb(k\xi)\Bigr)
   \qquad(\xi>0).
\]
For $s=\half+\ii u$ with $u$ real, Lemma~\ref{lem:mellin}, the
substitution $v=kt$ in the integrals of $b(kt)$, and \eqref{character}
give
\[
 \int_0^\infty t^{\ii u}F_n(tN)\dt
  =\Gamma(s)\Bigl(1+\zeta(s)\sum_{k=1}^n\alpha_kk^{-s}\Bigr)N^{-\ii u}.
\]
Indeed, on $e_m$ the substitution $v=mt$ extracts $m^{-\ii u}$.
The remaining integral has the factor $v^{s-1}$, so the exponential
contributes $\Gamma(s)$ and each $b(kv)$ contributes
$-k^{-s}\Gamma(s)\zeta(s)$. At a zero of $\zeta$ the result is
independent of all the $\alpha_k$.
We now take the coefficients of \cite[(1.4)--(1.5)]{Exp},
\[
   \alpha_k=-\mu(k)W\Bigl(\frac{\log k}{\log n}\Bigr)\qquad(1\le k\le n),
\]
where $\mu$ is the M\"obius function and $W$ is the smooth cutoff
function of \cite[(1.4)]{Exp}. For the truncated integral the same substitution
$v=mt$ gives
\[
 \int_{1/n}^1 t^{\ii u} F_n(tN)e_m\dt
    =m^{-\ii u}\Bigl(\int_{m/n}^{m}v^{\ii u}F_n(v)\,\frac{\mathrm dv}{v}\Bigr)e_m .
\]
Both the lower endpoint and $F_n$ now depend on $n$, so the full
Mellin identity alone gives no limit. The scalar coefficient on the
left is precisely the finite Mellin average $G_{n,u}(m)$ in
\cite[Section~7]{Exp}. As a consequence of the Riemann hypothesis,
\cite[Theorem~7.1]{Exp} gives, for each fixed $m\ge1$,
\[
  \lim_{n\to\infty}\int_{1/n}^1 t^{\ii u}F_n(tN)e_m\dt
    =\begin{cases}
       \Gamma(\half+\ii u)m^{-\ii u}e_m,&u\in Z,\\
       0,&u\notin Z.
     \end{cases}
\]
Thus these limits single out precisely the real numbers $u$ for which
$c(u)=0$. Lemma~\ref{lem:mellin} identifies these numbers unconditionally.
\end{remark}

\subsection{Uniqueness from the values at the integers}
From now on $\psi$ is given by \eqref{psiN}, and we
use the same formula on the right half-plane with the principal square
root. For a measurable weight $w$ we put $F(x)=w(\e^x)$. Besides the case
$F\in L^p(\R)$ we consider the growth condition
\begin{equation}\label{weightgrowth}
   |F(x)|\le C(1+|x|)^k\e^{a|x|}\quad\text{for almost every }x\in\R,
   \qquad 0\le a<\half,\quad k=0,1,\ldots .
\end{equation}
Both cases, including $p=\infty$, imply the integrability condition
\begin{equation}\label{weightedL1}
       I(F):=\int_\R |F(x)|\e^{-|x|/2}\dd x<\infty .
\end{equation}
This follows from H\"older's inequality in the first case and from
$a<\half$ in the second. In fact \eqref{weightedL1} is precisely the
condition for absolute convergence of the integral defining $g_w(1)$,
since
$\psi(t)>0$ for $t>0$ and
\[
   \psi(t)\sim\half\sqrt t\quad(t\downarrow0),\qquad
   \psi(t)\sim t^{-1/2}\quad(t\to\infty).
\]
Indeed the quotient of $\psi(t)$ by $\min(\sqrt t,1/\sqrt t)$
is positive and continuous, with positive finite limits at both
endpoints, so it is bounded above and away from zero.
We write $\mathcal A$ for the space of weights with norm
\[
   \|w\|_{\mathcal A}
     =\int_0^\infty |w(t)|\min(\sqrt t,1/\sqrt t)\dt=I(F).
\]
For $w\in\mathcal A$ let $\D(T(w))$ be the set of $h\in H$ for which
\[
   T(w)h=\lim_{\substack{\alpha\downarrow0\\ \eta\to\infty}}
       \int_\alpha^\eta w(t)\psi(tN)h\dt
\]
exists in $H$. The integrals over $[\alpha,\eta]$ exist for every
$h\in H$, since $\psi$ is bounded and $w$ is integrable on
$[\alpha,\eta]$. For $w\in\PP$ the limit is $(T_0w)h$
in the notation of Section~\ref{sec:weights}.

\begin{lemma}\label{lem:sampling}
Suppose that \eqref{weightedL1} holds. Then
\[
  g_w(z):=\int_0^\infty w(t)\psi(tz)\dt\qquad(\re z>0)
\]
is holomorphic. The integral defining $T(w)$ converges absolutely
in $\mathcal L(\D(N^{1/2}),H)$, and
\[
          \bigcap_{v\in\mathcal A}\D(T(v))=\D(N^{1/2}).
\]
If $F\in L^p(\R)$ for some $1\le p\le\infty$, then $\D(T(w))=H$ and
$T(w)$ is bounded. Moreover,
\[
 T(w)|_{\D(N^{1/2})}=0
 \quad\Longleftrightarrow\quad
 g_w(n)=0\quad(n=1,2,\ldots)
 \quad\Longleftrightarrow\quad
 g_w(z)=0\quad(\re z>0).
\]
\end{lemma}

\begin{proof}
\emph{The half-plane estimate.}
We put $r=|z|$ and $\sigma=\re z>0$. For $tr\le1$ the function
$b(tz)$ is bounded, since the singularity of $b$ at zero is removable.
For $tr\ge1$ we use $|\e^{tz}-1|\ge\e^{t\sigma}-1$ to obtain
$|b(tz)|\le 2/(t\sigma)$. Thus
\[
 |\psi(tz)|\le C\frac r\sigma\min\bigl((tr)^{1/2},(tr)^{-1/2}\bigr)
   = C\frac r\sigma\,\e^{-|\log t+\log r|/2}.
\]
For $t=\e^x$ the last exponential is bounded by
$\max(r^{1/2},r^{-1/2})\e^{-|x|/2}$ by the triangle inequality.
On compact subsets of the right half-plane both the maximum and
$r/\sigma$ are bounded. The integrand in logarithmic coordinates
is therefore dominated there by a constant times
$|F(x)|\e^{-|x|/2}$. Since $\psi(tz)$ is holomorphic in $z$ for
each $t>0$, this proves holomorphy of $g_w$. We have also proved
\begin{equation}\label{testbound}
 \int_0^\infty |w(t)\psi(tz)|\dt
    \le C\frac r\sigma\max(r^{1/2},r^{-1/2})I(F).
\end{equation}

\emph{The common domain.}
Since $N\ge I$, the norm $\|N^{1/2}h\|$ on $\D(N^{1/2})$ is
equivalent to the graph norm. In this norm the vectors $e_n/\sqrt n$
form an orthonormal basis. Their images under $\psi(tN)$ are
orthogonal, so by the estimate on the positive axis,
\[
 \|\psi(tN)\|_{\mathcal L(\D(N^{1/2}),H)}
   =\sup_{n\ge1}\frac{|\psi(nt)|}{\sqrt n}
   \le C\min(\sqrt t,1/\sqrt t).
\]
In fact each term in the supremum is bounded by
$C\min(\sqrt t,1/(n\sqrt t))$. Thus on $t\ge\varepsilon>0$ the
tail after the first $m$ entries has norm at most
$C/((m+1)\sqrt\varepsilon)$. The finite diagonal sections are
continuous, hence so is $t\mapsto\psi(tN)$ in this operator norm.
The bound by $C\min(\sqrt t,1/\sqrt t)$ proves absolute convergence
after multiplication by $w$ and integration with respect to $\mathrm dt/t$.
Taking coordinates gives
\[
     T(w)h=\sum_{n\ge1}g_w(n)h_ne_n=g_w(N)h
                      \qquad(h\in\D(N^{1/2})).
\]
Applying this identity to the vectors $e_n$ proves the first
equivalence. In particular, vanishing of $T(w)$ on $\D(N)$ alone gives
the same criterion.

To prove maximality, we fix $h$ in the intersection of the domains.
Even before we know that $h\in\D(N^{1/2})$, taking the $n$th
coordinate in the truncated integral and passing to the limit gives
$\iprod{T(v)h}{e_n}=g_v(n)h_n$ for every $v\in\mathcal A$.
If $v_j\to v$ in $\mathcal A$ and $T(v_j)h\to y$ in $H$, then
\eqref{testbound} gives $g_{v_j}(n)\to g_v(n)$ for every $n$.
Thus $y$ and $T(v)h$ have the same coordinates. Since $\mathcal A$
is a weighted $L^1$ space, the closed graph theorem now yields
$\|T(v)h\|\le C_h\|v\|_{\mathcal A}$.

To extract the factor $\sqrt n$, concentrate the weights near zero.
For $0<\delta<1/2$ we take
\[
 v_\delta(t)=\frac{\mathbf1_{[\delta,2\delta]}(t)}
                  {\int_\delta^{2\delta}\sqrt u\,\mathrm du/u}.
\]
Then $\|v_\delta\|_{\mathcal A}=1$. The number $g_{v_\delta}(n)$
is the average of $\psi(nt)/\sqrt t=\sqrt n\,b(nt)$ with respect to
$\sqrt t\dt$ on $[\delta,2\delta]$. For fixed $n$ this function
tends to $\sqrt n/2$ at zero, so its average has the same limit.
Fatou's lemma applied to the squared coordinates gives
\[
 \frac14\sum_{n\ge1} n|h_n|^2
    \le\liminf_{\delta\downarrow0}\|T(v_\delta)h\|^2<\infty ,
\]
so $h\in\D(N^{1/2})$.

\emph{Convergence on $H$ for $L^p$ weights.}
Let $1\le p\le\infty$ and let $p'$ be the conjugate exponent.
For $F\in L^p(\R)$ we keep the translation inside the exponential.
H\"older's inequality gives
\[
  \int_0^\infty |w(t)\psi(nt)|\dt
    \le C\|F\|_p\|\e^{-|\cdot+\log n|/2}\|_{p'}
    = C_p\|F\|_p .
\]
This bound is independent of $n$ and holds for every truncation.
Thus the squared moduli of the coordinates of the truncated
integrals on $h$ are dominated by the summable sequence
$C_p^2\|F\|_p^2|h_n|^2$. The coordinates converge separately, so we
obtain convergence in $H$ and $\|T(w)\|\le C_p\|F\|_p$.

\emph{Uniqueness from the samples.}
We now return to an arbitrary $w\in\mathcal A$. For $\sigma>\half$ we have
$r>\half$, so \eqref{testbound} gives $|g_w(z)|\le C(1+r)^{3/2}I(F)$.
Since $|1+z|^2\ge 1+r^2$, the quotient $g_w(z)/(1+z)^2$ is bounded
on this half-plane. The map $z\mapsto1-1/z$ takes it bijectively onto
the unit disc, since $|z-1|<|z|$ is equivalent to $\re z>\half$.
It takes the positive integers to $a_n=1-1/n$. Since
$\sum_n(1-|a_n|)=\infty$, these points violate the Blaschke condition
for the zeroes of a nonzero bounded holomorphic function.

For completeness, if a bounded holomorphic function $f$ on the disc
vanishes at all the $a_n$, we divide it by the first $m$ factors
$(a_n-z)/(1-a_nz)$. The quotient is holomorphic, and for fixed $m$
the modulus of the finite product tends uniformly to one on circles
of radii tending to one. The maximum principle on these circles
therefore bounds the quotient by $\|f\|_\infty$. At each $y\in(-1,0)$
the factors are positive and
\[
   \frac{a_n-y}{1-a_ny}=1-\frac{1+y}{n(1-a_ny)} .
\]
Since $1-a_ny\le 1-y$, we obtain
\[
 |f(y)|\le \|f\|_\infty
  \exp\Bigl(-\frac{1+y}{1-y}\sum_{n=1}^m\frac1n\Bigr)\to0 .
\]
Hence $f$ vanishes on $(-1,0)$ and therefore throughout the disc.
If all the samples vanish, applying this to
$f(\zeta)=g_w(z)/(1+z)^2$ with $z=1/(1-\zeta)$ gives
$g_w=0$ on $\re z>\half$. Analytic continuation gives vanishing
on $\re z>0$, and the converse follows by evaluation at the integers.
\end{proof}

In fact, the proof applies to any subsequence $(n_j)$ of the
positive integers for which $\sum_j1/n_j=\infty$. In particular
the odd positive integers alone suffice.

The choice of the points matters here. For instance, we take $r>1$
so large that $u=2\pi/\log r$ satisfies $c(u)\ne0$, which is possible
since $c(0)>0$. For
\[
 w=\frac{\chi_0}{c(0)}-\frac{\chi_u}{c(u)}
 \qquad\text{we have}\qquad
 g_w(\xi)=1-\xi^{-\ii u}.
\]
The symbol $g_w$ vanishes at all the points $r^n$, $n\ge1$, although
$w$ is not a null weight.

\section{Null weights in \texorpdfstring{$L^p$}{Lp} and of polynomial growth in \texorpdfstring{$\log t$}{log t}}\label{sec:lp}

We use additive convolution on $\R$ and the Fourier transform
$\widehat h(u)=\int_\R \e^{-\ii ux}h(x)\dd x$. For
$K(x)=\psi(\e^{-x})$ we have
\begin{equation}\label{nullconv}
 (F*K)(x)=g_w(\e^{-x}),\qquad
 \widehat K(u)=c(u)=-\Gamma(\half+\ii u)\zeta(\half+\ii u).
\end{equation}
Indeed, writing $t=\e^y$ gives
\[
  \int_\R F(y)K(x-y)\dd y
     =\int_\R w(\e^y)\psi(\e^{y-x})\dd y=g_w(\e^{-x}).
\]
In the Fourier integral for $K$ the substitution $t=\e^{-x}$ gives
$\e^{-\ii ux}=t^{\ii u}$, explaining the sign in \eqref{nullconv}.
The spaces of weights in Lemma~\ref{lem:sampling} are stable under
dilations. In particular $I(F(\cdot+s))\le\e^{|s|/2}I(F)$ by the
triangle inequality. Their null spaces are stable too, since $U_sw$
corresponds to $F(\cdot+s)$ and
$F(\cdot+s)*K=(F*K)(\cdot+s)$.

For $F\in L^2(\R)$ we can go further. If $T(w)=0$, then $F*K=0$
and hence $\widehat F\,c=0$ almost
everywhere by Plancherel's theorem. Since the zero set $Z$ of $c$
on $\R$ is discrete, we obtain $F=0$. On the other hand each
$\chi_\gamma$, $\gamma\in Z$, is a nonzero bounded null weight.
We next characterise the solutions in all $L^p$ spaces and
allow polynomial growth in logarithmic coordinates.

For $k=0,1,\ldots$ we put
\[
 \omega_k(x)=(1+|x|)^k,\qquad
 Y_k=L^1(\R,\omega_k(x)\dd x),\qquad
 X_k=Y_k^*=\{F:F/\omega_k\in L^\infty(\R)\},
\]
with pairing $\int_\R F(x)h(x)\dd x$ and norm
$\|F\|_{X_k}=\|F/\omega_k\|_\infty$. For $r\ge1$ we put
\begin{equation}\label{Vr}
   V_r=\operatorname{span}
     \{t\mapsto t^{\ii\gamma}(\log t)^j:
              \gamma\in Z,\ 0\le j<r,\ j<\nu_\gamma\},\qquad V_0=\{0\}.
\end{equation}
All these functions are null weights. Indeed, for $\xi>0$ and
$u\in\R$, differentiation of \eqref{character} gives
\[
 \int_0^\infty t^{\ii u}(\ii\log t)^j\psi(t\xi)\dt
     =\frac{\mathrm d^j}{\mathrm du^j}\bigl(c(u)\xi^{-\ii u}\bigr).
\]
The bound \eqref{decay} justifies differentiation, and the right-hand
side vanishes at $u=\gamma$ if $j<\nu_\gamma$.

\begin{theorem}\label{thm:sampled}
Let $N$ satisfy \eqref{number} and let $\psi$ be given by \eqref{psiN}.
\begin{enumerate}
\item[\rm(1)] If $w\in L^p((0,\infty),\mathrm dt/t)$ with $1\le p<\infty$
and $T(w)=0$, then $w=0$.
\item[\rm(2)] For $F(x)=w(\e^x)$ one has
\[
 \begin{aligned}
 \{F\in X_k:T(w)|_{\D(N^{1/2})}=0\}
  &=\overline{\{v(\e^{\,\cdot}):v\in V_{k+1}\}}^{\,\sigma(X_k,Y_k)}\\
  &=\overline{\operatorname{span}
       \{\e^{\ii\gamma x}x^j:\gamma\in Z,\ 0\le j\le k,\ j<\nu_\gamma\}}
                   ^{\,\sigma(X_k,Y_k)}.
 \end{aligned}
\]
If $k=0$, every uniformly continuous $F$ in this null space can
be approximated uniformly on $\R$ by finite sums of these characters.
\end{enumerate}
\end{theorem}

\begin{proof}
In both cases we suppose that $T(w)$ vanishes on $\D(N^{1/2})$, so that
$F*K=0$. We first localise in the Fourier variable.
To this end we take a Schwartz function $\varphi$ with
$\widehat\varphi\in C_c^\infty(\R)$ and choose a compact interval $I$
containing its Fourier support in its interior. We put
\[
 P(u)=\prod_{\gamma\in Z\cap I}(u-\gamma)^{\nu_\gamma}.
\]
The product is finite, with value one if the index set is empty.
We shall use it to obtain a differential equation for $F*\varphi$.
At each $\gamma\in Z\cap I$ we write $c(u)=(u-\gamma)^{\nu_\gamma}d(u)$,
where $d$ is holomorphic near $\gamma$ and $d(\gamma)\ne0$.
The corresponding factor in $P$ cancels this zero. Thus
$P\widehat\varphi/c$ extends smoothly across all the zeroes in $I$.
It vanishes near the endpoints, so extension by zero outside $I$
gives a compactly supported smooth function $\widehat\eta$ with
Schwartz inverse transform $\eta$. By construction
$P\widehat\varphi=c\widehat\eta$. Multiplication by $u$ on the Fourier
side corresponds to $-\ii\,\mathrm d/\mathrm dx$. By \eqref{nullconv}
and uniqueness of the Fourier transform on $L^1(\R)$ we obtain
the first identity below. Convolving with $F$ then gives the second,
\[
 P\Bigl(-\ii\frac{\mathrm d}{\mathrm dx}\Bigr)\varphi=K*\eta,
 \qquad
 P\Bigl(-\ii\frac{\mathrm d}{\mathrm dx}\Bigr)(F*\varphi)
       =(F*K)*\eta=0 .
\]
To check the change of order, we put $H_1=|K|*|\eta|$. For $F\in L^p$
the absolute double integral is bounded by
$\|F\|_p\|K\|_1\|\eta\|_{p'}$ by H\"older's and Young's inequalities.
For $F\in X_k$ we use
$\omega_k(x-y)\le\omega_k(x)\omega_k(y)$ to get
\[
  (|F|*H_1)(x)\le\|F\|_{X_k}\omega_k(x)
                   \|K\|_{Y_k}\|\eta\|_{Y_k}.
\]
These norms are finite by exponential decay of $K$ and rapid decay
of $\eta$. Differentiation passes to $\varphi$ in $F*\varphi$,
since its difference quotients converge to the derivative in the
Schwartz space and hence in both $L^{p'}$ and $Y_k$. The same
applies at every subsequent differentiation.

We can now solve the differential equation. If $P=1$ it gives
$F*\varphi=0$. Otherwise, for each
$\gamma$ the factor $(-\ii\,\mathrm d/\mathrm dx-\gamma)^{\nu_\gamma}$
annihilates $\e^{\ii\gamma x}$ times every polynomial of degree
less than $\nu_\gamma$. The spaces obtained for distinct $\gamma$
are independent, being generalised eigenspaces for distinct
eigenvalues. Their dimensions sum to $\deg P$, the dimension of
the solution space by existence and uniqueness for the initial
value problem. Thus
\[
 (F*\varphi)(x)=\sum_{\gamma\in Z\cap I}
      \sum_{j=0}^{\nu_\gamma-1}b_{\gamma,j}\e^{\ii\gamma x}x^j .
\]

If $F\in L^p(\R)$, $p<\infty$, then $F*\varphi\in C_0(\R)$.
Indeed, for $F_M=F\mathbf1_{[-M,M]}$ this follows from continuity
and decay of $\varphi$, and
$\|(F-F_M)*\varphi\|_\infty\le\|F-F_M\|_p\|\varphi\|_{p'}\to0$.
If the displayed sum is nonzero, we let $d$ be the highest
power of $x$ with a nonzero coefficient. Dividing by $x^d$ and
letting $|x|\to\infty$ would give
$\sum_\gamma b_{\gamma,d}\e^{\ii\gamma x}\to0$, taking missing
coefficients to be zero. A bounded function tending to zero at
both ends has mean square zero, as one sees by splitting the mean
at a fixed large $|x|$. But \eqref{bohrnorm} gives the positive
mean square $\sum_\gamma |b_{\gamma,d}|^2$. Thus $F*\varphi=0$.
If $F\in X_k$, the bound
\[
 |(F*\varphi)(x)|\le\|F\|_{X_k}\omega_k(x)\|\varphi\|_{Y_k}
\]
gives $b_{\gamma,j}=0$ for $j>k$ by the same argument.

To remove the frequency restriction, we choose $\varphi$ as
above with $\widehat\varphi(0)=1$ and put $\varphi_m(x)=m\varphi(mx)$.
Since $\widehat{\varphi_m}(u)=\widehat\varphi(u/m)$ still has
compact support, the preceding argument applies to every $m$.
Since $\int_\R\varphi=1$, for almost every $x$ we have
\[
 (F*\varphi_m)(x)-F(x)=\int_\R\varphi(y)\bigl(F(x-y/m)-F(x)\bigr)\dd y .
\]
In (1) the norm in $L^p$ tends to zero by strong continuity of
translations and dominated convergence with majorant
$2|\varphi(y)|\|F\|_p$. Each convolution vanishes, so $F=0$.
The same proof in the supremum norm gives uniform approximation
by the finite sums in (2) when $k=0$ and $F$ is uniformly continuous.

For general $F\in X_k$ we move the translations to the test function.
With the bilinear pairing above, Fubini's theorem gives, for $h\in Y_k$,
\[
  \int_\R (F*\varphi_m-F)h
    =\int_\R\varphi(y)\int_\R F(x)\bigl(h(x+y/m)-h(x)\bigr)\dd x\dd y .
\]
To justify Fubini and the subsequent limit, we use the translation
bound $\|h(\cdot+z)\|_{Y_k}\le\omega_k(z)\|h\|_{Y_k}$. In particular,
\[
 \int_\R |F(x)|\,|h(x+y/m)-h(x)|\dd x
 \le 2\|F\|_{X_k}\|h\|_{Y_k}\omega_k(y).
\]
The right hand side is integrable against $|\varphi(y)|\mathrm dy$.
For each fixed $y$ the left hand side tends to zero by strong
continuity of translations on $Y_k$. This continuity follows first
on $C_c(\R)$ and then on $Y_k$ by density and the local norm bound.
Dominated convergence gives weak$^*$ convergence of $F*\varphi_m$ to $F$.

Conversely, we have seen that $V_{k+1}$ consists of null weights.
Each map $F\mapsto g_w(n)$ is weak$^*$ continuous since
$x\mapsto K(-\log n-x)$ belongs to $Y_k$. Hence the weak$^*$ closure
in (2) also consists of null weights.
\end{proof}

In particular the bounded null weights are precisely the weak$^*$
limits in $L^\infty((0,\infty),\mathrm dt/t)$ of finite sums of the
characters $\chi_\gamma$ with $\gamma\in Z$. The completion in the
mean square norm in \eqref{spaces} serves a different purpose. It
makes these characters orthonormal and gives the Hilbert space on
which we defined the selfadjoint dilation generator.

When $a>0$ in \eqref{weightgrowth}, the convolution with $\varphi$
used in this proof need no longer exist. In
Section~\ref{sec:synthesis} we use half-line Laplace transforms to
identify the powers of $t$ and of $\log t$
needed to approximate each individual null weight satisfying
\eqref{weightgrowth}.

\section{The Berry--Keating operator and the nontrivial zeroes}\label{sec:strip}

The powers occurring in Theorem~\ref{thm:sampled} have purely imaginary
exponents.
Indeed, for polynomial growth in logarithmic coordinates the
convolution equation can be studied by Fourier transformation on
$\R$. To allow power growth in $t$ we shall use the Mellin transform
throughout the critical strip.

An example illustrates the limitation of the selfadjoint construction
of Section~\ref{sec:weights}. With
$\psi$ as in \eqref{psiN}, $a=\e^{-1}$ and $h>2$, the positive kernel
\[
 \widetilde\psi(t)=(1+a^2)\psi(t)+a\psi(\e^h t)+a\psi(\e^{-h}t)
\]
has Mellin transform
\[
 \widetilde c(u)=(1+a\e^{\ii hu})(1+a\e^{-\ii hu})c(u).
\]
On the real line the extra factor is at least $(1-a)^2$, so the spaces
$\K_r$ and the selfadjoint generator $D$ are unchanged. Yet this factor
vanishes at $(\pi\pm\ii)/h$. Since $c(0)>0$, for all sufficiently large
$h$ these points lie in a neighbourhood of zero on which $c$ does
not vanish. Thus even for positive kernels the real zeroes with their
orders do not determine the nonreal zeroes.

\subsection{Finite-dimensional spaces of dilates}
Returning to the kernel \eqref{psiN}, we now allow the spectral parameter
$\rho$ to range over the whole critical strip. As observed in the
introduction, the eigenvalue equation for the differential expression
$\ii H_{\mathrm{BK}}$ is
\[
    t w'(t)+\half w(t)=\rho w(t),
\]
so its solutions are the multiples of $t^{\rho-1/2}$. Differentiating
this power with respect to $\rho$ gives the logarithmic factors needed
to detect the order of a zero. We are thus led to consider
\[
   w_{\beta,k}(t):=t^\beta(\log t)^k\quad(t>0),\qquad
   \mathcal W:=\operatorname{span}
     \{w_{\beta,k}:|\re\beta|<\half,\ k=0,1,\ldots\}.
\]

There is an intrinsic description of this span. Among the continuous
weights satisfying
\[
  |w(t)|\le C\max(t^a,t^{-a})\qquad(t>0)
  \quad\text{for some }0\le a<\half ,
\]
the elements of $\mathcal W$ are precisely those for which the dilates
$w(\e^s\,\cdot)$, $s\in\R$, span a finite-dimensional space. Indeed, one
implication follows by expanding $(\log t+s)^k$, since the dilates of
$w_{\beta,k}$ then lie in the span of $w_{\beta,0},\ldots,w_{\beta,k}$.
For a finite sum we can choose $a$ strictly between the largest
$|\re\beta|$ occurring in the sum and $\half$. In the variable $x=\log t$
the factor $\e^{(a-|\re\beta|)|x|}$ absorbs every power of $|x|$, giving
the asserted bound. For the converse we put
$F(x)=w(\e^x)$ and suppose the translates of $F$ span a finite-dimensional
space $Y$. The point evaluations span the dual of $Y$, since the only
function annihilated by all of them is zero. We choose a basis of evaluations
at points $x_1,\ldots,x_d$. In these coordinates the translate
$S_sG=G(\cdot+s)$ has entries $G(x_i+s)$, continuous in $s$. Thus the
$S_s$ form a continuous matrix group.

To see why this gives a matrix exponential, we average the matrices over
a short interval. As $\delta\downarrow0$,
\[
 A_\delta=\frac1\delta\int_0^\delta S_t\,\dd t\longrightarrow I .
\]
We fix $\delta>0$ so small that $A_\delta$ is invertible. The group law gives
\[
 S_s A_\delta=\frac1\delta\int_s^{s+\delta}S_t\,\dd t .
\]
The right hand side is differentiable in $s$, so $S_s$ is differentiable
as well. Putting $B=S'_0$ and differentiating $S_{s+t}=S_sS_t$ at
$t=0$ gives $S'_s=S_sB$. Hence $S_s\e^{-sB}$ is constant and $S_s=\e^{sB}$.

For an eigenvector $G$ of
$B$ with eigenvalue $\beta$ we have $G(x)=\e^{\beta x}G(0)$. Every
element of $Y$ satisfies a bound by a constant times $\e^{a|x|}$, so
$|\re\beta|\le a$ by letting $x$ tend to either end of the line.
Here $G(0)\ne0$, for otherwise $G$ vanishes everywhere.
On a Jordan block $\beta I+J$ of size $r$ we have $J^r=0$, so that
\[
 \e^{x(\beta I+J)}=\e^{\beta x}\sum_{j=0}^{r-1}\frac{x^j}{j!}J^j .
\]
Consequently $F(x)=(\e^{xB}F)(0)$ is a finite linear combination of
functions $\e^{\beta x}x^j$,
which gives $w\in\mathcal W$.

For $\beta=\ii u$, $u\in\R$, we have $w_{\ii u,0}=\chi_u$. Power weights
with $k=0$ are used in \cite[Section~6]{WC} to recover fractional powers.
Although the additional weights are unbounded, their Calder\'on
integrals on $\D(N^{1/2})$ require no regularisation. Indeed, since
$|\psi(v)|\le C\min(v^{1/2},v^{-1/2})$, the substitution $v=t\xi$ gives,
for $\xi>0$,
\begin{equation}\label{powerbound}
\begin{aligned}
 \int_0^\infty|w_{\beta,k}(t)\psi(t\xi)|\dt
 &=\xi^{-\re\beta}\int_0^\infty v^{\re\beta}|\log v-\log \xi|^k|\psi(v)|
     \,\frac{\mathrm dv}{v}\\
 &\le C_{\beta,k}\,\xi^{-\re\beta}(1+|\log \xi|)^k .
\end{aligned}
\end{equation}
Here we used $|\log v-\log\xi|\le(1+|\log v|)(1+|\log\xi|)$ and
\[
  C_{\beta,k}:=\int_0^\infty v^{\re\beta}(1+|\log v|)^k|\psi(v)|
                 \,\frac{\mathrm dv}{v},\qquad
  \sup_{|\re\beta|\le a}C_{\beta,k}<\infty\quad(0\le a<\half).
\]
For the uniform bound we put $v=\e^x$. The integrand with respect to
$\dd x$ is bounded by $C(1+|x|)^k\e^{-(\half-a)|x|}$, which is integrable
on both half-lines. For fixed $\xi$ the substitution $t=\e^x/\xi$
gives the same majorant, up to a constant depending on $\xi$, for
the absolute values of
$\partial_\beta^j(t^\beta\psi(t\xi))=(\log t)^j t^\beta\psi(t\xi)$
for $0\le j\le k$.

On the strip $|\re\beta|<\half$ we put
\[
 \mathcal C(\beta)=\int_0^\infty v^\beta\psi(v)\,\frac{\mathrm dv}{v}
          =-\Gamma(\half+\beta)\zeta(\half+\beta),
\]
by Lemma~\ref{lem:mellin}, so that $c(u)=\mathcal C(\ii u)$. The same
substitution gives
\[
   \int_0^\infty t^\beta\psi(t\xi)\dt=\xi^{-\beta}\mathcal C(\beta).
\]
We differentiate this identity $k$ times with respect to $\beta$. On the
left we may differentiate under the integral sign, by the locally uniform
bound \eqref{powerbound}, and on the right we use Leibniz's rule for the
product $\xi^{-\beta}\mathcal C(\beta)$. We obtain
\begin{equation}\label{powersymbol}
 \int_0^\infty w_{\beta,k}(t)\psi(t\xi)\dt
 =\xi^{-\beta}\sum_{n=0}^k\binom kn\mathcal C^{(n)}(\beta)(-\log \xi)^{k-n}.
\end{equation}
All weights in $\mathcal W$ satisfy \eqref{intro:growth} for some
$a$ and $k$. Consequently Lemma~\ref{lem:sampling} applies.
In particular, $T(w)h=g_w(N)h$ for $w\in\mathcal W$ and $h\in\D(N^{1/2})$.

For a single power the condition that $T(w)$ vanish on $\D(N^{1/2})$ is
particularly transparent.
Taking $\beta=\rho-\half$ and $k=0$ in \eqref{powersymbol} gives
\[
 T(w_{\rho-\half,0})h
   =-\Gamma(\rho)\zeta(\rho)\,N^{\half-\rho}h
       \qquad(0<\re\rho<1,\ h\in\D(N^{1/2})).
\]
Since $\Gamma$ has no zeroes and $N^{\half-\rho}e_1=e_1$, it follows that
\[
 T(w_{\rho-\half,0})|_{\D(N^{1/2})}=0
       \quad\Longleftrightarrow\quad \zeta(\rho)=0 .
\]
Thus the differential equation allows every $\rho$ in the strip,
and the arithmetic restriction enters through the Mellin transform of
$\psi$. To identify the full null space we must also exclude
cancellations between different powers and determine how many
logarithmic factors are allowed at each zero.

\subsection{The Jordan blocks}
\begin{theorem}\label{thm:strip}
Let $N$ satisfy \eqref{number} and let $\psi$ be the kernel \eqref{psiN}.
For $0<\re\rho<1$ we put $m_\rho=\operatorname{ord}_{s=\rho}\zeta(s)$,
with $m_\rho=0$ if $\zeta(\rho)\ne0$.
\begin{enumerate}
\item[\rm(1)] Let
\[
 w=\sum_{j=1}^l\sum_{k=0}^{k_j}\alpha_{j,k}w_{\beta_j,k},
 \qquad |\re\beta_j|<\half,\qquad \alpha_{j,k_j}\ne0
       \quad(1\le j\le l),
\]
where the $\beta_j$ are distinct. Then
\[
 T(w)|_{\D(N^{1/2})}=0
    \quad\Longleftrightarrow\quad
 m_{\half+\beta_j}\ge k_j+1\quad(1\le j\le l).
\]
\item[\rm(2)] The null space is given by
\[
 \begin{aligned}
 V&:=\{w\in\mathcal W:T(w)h=0\ \text{for all }h\in\D(N^{1/2})\}\\
  &=\operatorname{span}\{w_{\rho-\half,k}:0<\re\rho<1,\ 0\le k<m_\rho\}.
 \end{aligned}
\]
It is invariant under dilations. On $V$ we have
\[
   (U_sw)(t)=w(\e^st),\qquad U_s=\e^{\ii s\mathfrak D},\qquad
   \mathfrak D:=-\ii t\,\frac{\mathrm d}{\mathrm dt}.
\]
On the spanning weights this operator acts by
\[
  \mathfrak Dw_{\beta,k}=-\ii\beta\,w_{\beta,k}-\ii k\,w_{\beta,k-1}.
\]
Here the term with $w_{\beta,k-1}$ is omitted when $k=0$.
It follows that the eigenvalues of $\half I+\ii\mathfrak D$ on $V$ are
precisely the nontrivial zeroes $\rho$ of $\zeta$, with a single Jordan
block of size $m_\rho$ for each $\rho$.
\item[\rm(3)] There exists an inner product on $V$ for which the dilations
$U_s$ are unitary if and only if
\[
   0<\re\rho<1,\quad \zeta(\rho)=0
     \quad\Longrightarrow\quad
   \re\rho=\half,\quad m_\rho=1 .
\]
In that case, with $\K_1$ as in \eqref{spaces} and $D$ as in
Proposition~\ref{prop:null} for $A=N$,
\[
 V=\operatorname{span}\{\chi_\gamma:\gamma\in Z\},\qquad
 \overline V^{\,\BB}=\K_1,\qquad \mathfrak D=D|_V .
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(1) By Lemma~\ref{lem:sampling}, $T(w)$ vanishes on $\D(N^{1/2})$
if and only if $g_w(\xi)=0$ for every $\xi>0$. By \eqref{powersymbol},
\[
 g_w(\xi)=\sum_{j=1}^l\xi^{-\beta_j}Q_j(\log \xi),\qquad
 Q_j(y)=\sum_{k=0}^{k_j}\alpha_{j,k}\sum_{n=0}^k\binom kn
              \mathcal C^{(n)}(\beta_j)(-y)^{k-n}.
\]

The functions $y\mapsto\e^{-\beta_j y}Q_j(y)$ belong to distinct
generalised eigenspaces of $\mathrm d/\mathrm dy$. Indeed, each is
annihilated by $(\mathrm d/\mathrm dy+\beta_j)^{k_j+1}$. The sum
of these spaces is direct. To see this, we fix $j$ and apply the product
of the corresponding operators for all indices other than $j$.
This kills every other term and is invertible on the space of
$\e^{-\beta_j y}$ times polynomials of degree at most $k_j$, since
for $i\ne j$ we have
\[
 \Bigl(\frac{\mathrm d}{\mathrm dy}+\beta_i\Bigr)
   \bigl(\e^{-\beta_j y}P(y)\bigr)
   =\e^{-\beta_j y}\bigl((\beta_i-\beta_j)P(y)+P'(y)\bigr).
\]
In the monomial basis the map on polynomials is triangular with
nonzero diagonal $\beta_i-\beta_j$. Its powers and products of
such powers are therefore invertible. Taking $y=\log\xi$ we conclude that $g_w=0$ if
and only if $Q_j=0$ for every $j$.

For $0\le n\le k_j$ the coefficient of $(-y)^{k_j-n}$ in $Q_j$ is
\[
   \sum_{k=k_j-n}^{k_j}
        \alpha_{j,k}\binom{k}{k_j-n}\mathcal C^{(k-k_j+n)}(\beta_j).
\]
In this sum the term with $k=k_j$ is
$\alpha_{j,k_j}\binom{k_j}{n}\mathcal C^{(n)}(\beta_j)$, a nonzero multiple
of $\mathcal C^{(n)}(\beta_j)$, and the remaining terms involve only
derivatives of $\mathcal C$ of order less than $n$. For $n=0$ the
coefficient equals $\alpha_{j,k_j}\mathcal C(\beta_j)$. By induction on
$n$, the vanishing of these coefficients for $n=0,\ldots,k_j$ is therefore
equivalent to $\mathcal C^{(n)}(\beta_j)=0$ for $n=0,\ldots,k_j$. Since $\Gamma$ has no
zeroes, this says that $\half+\beta_j$ is a zero of $\zeta$ of order at
least $k_j+1$.

(2) Every nontrivial zero satisfies $0<\re\rho<1$, so that the
corresponding $\beta=\rho-\half$ lies in the strip $|\re\beta|<\half$. By
(1), applied to a single weight, $T(w_{\beta,k})=0$ on $\D(N^{1/2})$ whenever
$\half+\beta$ is a zero of order greater than $k$. Conversely, if a nonzero
$w\in\mathcal W$ belongs to $V$, we write it as in (1). Then
$m_{\half+\beta_j}>k_j$ for every $j$, so every term in the sum
belongs to the stated family of null weights. This proves the
description of $V$. The same direct sum argument applied to
$w(\e^y)$ gives linear independence of the $w_{\beta,k}$. Thus
$V$ is the direct sum, over the nontrivial zeroes, of the spans of the
corresponding weights $w_{\beta,k}$. From
$U_sw_{\beta,k}(t)=\e^{s\beta}t^\beta(\log t+s)^k$ we see that $U_s$ maps
the span of $w_{\beta,0},\ldots,w_{\beta,k}$ into itself. Since
\[
   \frac{\mathrm d}{\mathrm ds}\Big|_{s=0}U_sw_{\beta,k}
      =\beta\,w_{\beta,k}+k\,w_{\beta,k-1},
\]
multiplication by $-\ii$ gives the formula for $\mathfrak D$. On each of
these finite-dimensional spaces $(U_s)_{s\in\R}$ is a one-parameter group
with generator $\ii\mathfrak D$, so that $U_s=\e^{\ii s\mathfrak D}$.
Writing $\beta=\ii u$ with $u\in\C$, the formula reads
\[
   (\mathfrak D-uI)w_{\beta,k}=-\ii k\,w_{\beta,k-1}.
\]
Thus, on the span of the $w_{\beta,k}$ with $k$ less than the order of the
zero, $\mathfrak D-uI$ is nilpotent with a one-dimensional kernel, spanned
by $w_{\beta,0}$. This is a single Jordan block for the eigenvalue $u$ of
$\mathfrak D$, and the corresponding eigenvalue of
$\half I+\ii\mathfrak D$ is $\half+\ii u=\half+\beta=\rho$.

(3) We first suppose that the operators $U_s$ are unitary for some inner product on
$V$. For every nontrivial zero $\rho$ we take $\beta=\rho-\half$. Since
$U_sw_{\beta,0}=\e^{s\beta}w_{\beta,0}$, preservation of its norm gives
$\re\beta=0$. If $m_\rho\ge2$, we also have $w_{\beta,1}\in V$, and
\[
 \|U_sw_{\beta,1}\|=\|w_{\beta,1}+s w_{\beta,0}\|
   \ge |s|\|w_{\beta,0}\|-\|w_{\beta,1}\|.
\]
This contradicts preservation of the norm as $s\to\infty$.
Conversely, if all
nontrivial zeroes are simple and lie on the critical line, then $V$ is the
span of the characters $\chi_\gamma$ with $\gamma\in Z$, and the inner
product of $\BB$ has the required property by
Proposition~\ref{prop:null}. Its description of $\K_1$ gives
$\overline V^{\,\BB}=\K_1$. Since both $D$ and $\mathfrak D$ map
$\chi_\gamma$ to $\gamma\chi_\gamma$, they agree on $V$.
\end{proof}

In fact, for the finite sums of Theorem~\ref{thm:strip}\,(1) we may
replace the equations $g_w(n)=0$ by $g_w(\xi)=0$ on any subset
of $(0,\infty)$ satisfying the logarithmic density condition
\eqref{LD} in place of $\sigma(A)$. Indeed, we suppose that
$g_w$ vanishes on such a set but some $Q_j$ is nonzero. We put
$I=\{j:Q_j\ne0\}$ and
\[
   \sigma=\max_{j\in I}(-\re\beta_j),\qquad
   d=\max_{\substack{j\in I\\-\re\beta_j=\sigma}}\deg Q_j,\qquad
   J=\{j\in I:-\re\beta_j=\sigma,\ \deg Q_j=d\}.
\]
Then
\[
 \xi^{-\sigma}(\log \xi)^{-d}g_w(\xi)
   =\sum_{j\in J}b_j\e^{-\ii(\im\beta_j)\log \xi}+o(1)\qquad(\xi\to\infty),
\]
where $b_j$ is the leading coefficient of $Q_j$. The omitted terms
have smaller real exponent or a smaller power of the logarithm at the
maximal real exponent. The numbers $\im\beta_j$, $j\in J$, are distinct.
By \eqref{LD} and the proof of Lemma~\ref{lem:indep} there are
arbitrarily large points of the set at which the modulus of the
trigonometric sum exceeds a fixed positive number, a contradiction.

\subsection{The restriction on the spectral parameter}
Theorem~\ref{thm:strip} admits a short reformulation which makes
the role of the zeta function explicit. On $\mathcal W$ we put
$L=\half I+\ii\mathfrak D$. On the span of $w_{\beta,0},\ldots,w_{\beta,k}$
we have $L=sI+B$, where $s=\half+\beta$, $Bw_{\beta,0}=0$ and
$Bw_{\beta,j}=j w_{\beta,j-1}$ for $1\le j\le k$. For a function $f$
holomorphic on $0<\re s<1$ we can therefore define
\[
     f(L)=\sum_{j=0}^k\frac{f^{(j)}(s)}{j!}B^j
\]
on this span. The definitions agree as $k$ increases since $B^{k+1}$
annihilates the entire span. In the product $f(L)g(L)$ the coefficient
of $B^n$ for $n\le k$ is
\[
 \sum_{j=0}^n\frac{f^{(j)}(s)g^{(n-j)}(s)}{j!(n-j)!}
     =\frac{(fg)^{(n)}(s)}{n!},
\]
so $(fg)(L)=f(L)g(L)$. Moreover, $B^jw_{\beta,k}$ equals
$k!w_{\beta,k-j}/(k-j)!$ for $0\le j\le k$. Thus
\[
 (f(L)w_{\beta,k})(1/\xi)
   =\xi^{-\beta}\sum_{j=0}^k\binom{k}{j}f^{(j)}(s)(-\log\xi)^{k-j}.
\]
Taking $f=-\Gamma\zeta$ gives exactly \eqref{powersymbol}. By linearity,
\[
    g_w(\xi)=-\bigl(\Gamma(L)\zeta(L)w\bigr)(1/\xi)
          \qquad(w\in\mathcal W,\ \xi>0).
\]
By Lemma~\ref{lem:sampling} the values $g_w(n)$, $n\ge1$, determine
$g_w$.

As $\xi$ ranges over $(0,\infty)$ so does $1/\xi$. Thus $g_w$ vanishes
identically if and only if $\Gamma(L)\zeta(L)w$ is the zero function.
Since $\Gamma(L)$ has inverse $(1/\Gamma)(L)$, we conclude that
\[
       V=\ker\bigl(\zeta(L)\colon\mathcal W\to\mathcal W\bigr).
\]
Thus we can define $V$ from the Poisson trace before locating any of
the zeroes. The Mellin transform identifies exactly which restriction
this definition imposes on the solutions of the differential equation.

\subsection{The two dilation groups}
Theorem~\ref{thm:strip}\,(2) describes the action of $\ii H_{\mathrm{BK}}$
on the null space $V$. Indeed, if $\rho$ is a zero
of order $m_\rho$, then for $0\le k<m_\rho$ we have
\[
  (\ii H_{\mathrm{BK}}-\rho I)w_{\rho-\half,k}
       =k\,w_{\rho-\half,k-1},
\]
where the right-hand side is zero for $k=0$. This is an algebraic
identity. The weight $w_\rho(t)=t^{\rho-1/2}$ lies outside
$L^2((0,\infty),\mathrm dt)$, since
\[
  \int_1^\infty |w_\rho(t)|^2\dd t
       =\int_1^\infty t^{2\re\rho-1}\dd t=\infty .
\]
Pointwise multiplication by $t^{-1/2}$ gives the formal
eigenfunction $t^{\rho-1}$ of Section~\ref{sec:introBK}, for which
\[
  \int_0^\infty |t^{\rho-1}|^2\dd t
       =\int_0^\infty t^{2\re\rho-2}\dd t=\infty .
\]
Indeed, convergence at zero requires $\re\rho>\half$ and convergence
at infinity requires $\re\rho<\half$. Thus neither description
gives eigenvectors of the usual selfadjoint operator on this space.

The same Jordan blocks occur in the proof of
\cite[Corollary~4.2]{Meyer}.
In Meyer's Fourier--Laplace representation
the operator acts by multiplication by $s$. Its transpose acts on
the functionals $h\mapsto h^{(k)}(\rho)$ according to
\[
  (sh)^{(k)}(\rho)=\rho h^{(k)}(\rho)+k h^{(k-1)}(\rho),
\]
with the second term omitted for $k=0$. This is precisely the action
of $\half I+\ii\mathfrak D$ on $w_{\rho-\half,k}$. On the original weights the eigenvalue
of $H_{\mathrm{BK}}$ is $-\ii\rho$, which is nonreal for every zero
in the strip. Hence no inner product on $V$ makes $H_{\mathrm{BK}}$
symmetric. The unitarity assertion in (3) concerns the group
$U_s=\e^{\ii s\mathfrak D}$. If the Riemann hypothesis holds, the
remaining condition for this group to preserve an inner product on
$V$ is simplicity of the nontrivial zeroes.

On $V$ the two groups are related by
\[
  \e^{\ii sH_{\mathrm{BK}}}=\e^{s/2}U_s,
\]
as can be seen by exponentiating $\ii H_{\mathrm{BK}}=\half I+\ii\mathfrak D$
on each finite-dimensional invariant subspace. Thus even when $\rho$
lies on the critical line the first group multiplies $t^{\rho-1/2}$
by a scalar of modulus $\e^{s/2}$.

\section{The dilation generator and spectral synthesis}\label{sec:synthesis}

Theorem~\ref{thm:strip} determines the null weights whose dilates span
a finite-dimensional space. We now pass to a closed space of null
weights. Throughout this section we use logarithmic coordinates,
identifying $w$ with $F(x)=w(\e^x)$ and dilation with translation
$U_s F=F(\cdot+s)$. We recall that $K(x)=\psi(\e^{-x})$ and
$(F*K)(x)=g_w(\e^{-x})$ by \eqref{nullconv}.

The key to the approximation will be the resolvent of the generator.
The equation $F*K=0$ will give a meromorphic continuation of this
resolvent. Locating the poles identifies the possible exponents in
the approximating sums. To prove density we shall need a second
step, which shows that the principal parts at these poles determine
the resolvent in operator norm.
For background on mean-periodicity and zeta functions we refer to
Fesenko, Ricotta and Suzuki \cite[Section~2]{FRS}. For spectral
synthesis in spaces of functions of exponential growth, including
spaces with an inductive limit topology, we refer to Platonov
\cite[Theorem~1.1]{Platonov}. We give a direct proof for the kernel
\eqref{psiN} which allows us to specify the weight in the topology
of approximation.

\subsection{The Hilbert space of null weights}\label{sec:weightedG}
We put
\[
 v(x)=\sqrt{1+x^2}\,\e^{-|x|/2},\qquad \HH=L^2(\R,v^2\dd x)
\]
as in \eqref{intro:H}, and define
\begin{equation}\label{Ntests}
    \NN=\{F\in\HH:(F*K)(-\log n)=0\ \text{for all }n\ge1\}.
\end{equation}
Every $F$ satisfying \eqref{weightgrowth} belongs to $\HH$, since
$|F(x)v(x)|^2$ is bounded by a polynomial in $|x|$ times
$\e^{-(1-2a)|x|}$ and $1-2a>0$.
Conversely, an element of $\HH$ need not satisfy such a pointwise
bound, but by Cauchy--Schwarz
\[
  I(F)=\int_\R |F(x)|\e^{-|x|/2}\dd x
    \le\Bigl(\int_\R\frac{\mathrm dx}{1+x^2}\Bigr)^{1/2}\|F\|_{\HH}
    =\sqrt\pi\,\|F\|_{\HH}.
\]
It follows from Lemma~\ref{lem:sampling} and \eqref{testbound} that
the functionals $F\mapsto(F*K)(-\log n)$ in \eqref{Ntests} are
continuous and
\begin{equation}\label{Nall}
             \NN=\{F\in\HH:F*K=0\}.
\end{equation}
In particular $\NN$ is closed. Since
$(U_s F)*K=U_s(F*K)$, it is also invariant under translations
once we know that these act on $\HH$.
The polynomial factor in the measure is useful here. Without it
$\mathbf1_{(0,\infty)}(x)\e^{x/2}/(1+x)$, taken to be zero for $x\le0$,
would lie in the Hilbert space, although the integral for $n=1$ diverges
since $K(-x)\sim\e^{-x/2}$ as $x\to\infty$.

For $x\ne0$ we have
$(\log v)'(x)=x/(1+x^2)-\half\operatorname{sgn}x$, whose absolute
value is at most $\half$. Thus $\log v$ is Lipschitz with constant
$\half$ on each half-line and, by continuity at zero, on $\R$.
It follows that $v(y-s)\le\e^{|s|/2}v(y)$. Substituting $y=x+s$
gives
\[
  \|U_s F\|_{\HH}^2=\int_\R |F(y)|^2v(y-s)^2\dd y
                   \le\e^{|s|}\|F\|_{\HH}^2 ,
\]
so
\begin{equation}\label{groupbound}
              \|U_s\|_{\mathcal L(\HH)}\le\e^{|s|/2}\qquad(s\in\R).
\end{equation}
For a continuous function of compact support the translates with
$|s|\le1$ have a common compact support and converge uniformly to the
function as $s\to0$. By density and the uniform bound in
\eqref{groupbound} for these $s$, the group is strongly continuous
on $\HH$, and hence on $\NN$. We write $G$ for its
generator on $\NN$, in the convention $GF=\lim_{s\to0}(U_s F-F)/s$.

\begin{theorem}\label{thm:closed}
The generator $G$ on $\NN$ has compact resolvent and is given by
\[
    GF=F',\qquad \D(G)=\{F\in\NN:F'\in\HH\}
\]
with distributional derivative. Moreover,
\[
   \sigma(\half I+G)=\{\rho:0<\re\rho<1,\ \zeta(\rho)=0\}.
\]
At each such $\rho$ the root space consists of a single Jordan block
with basis
\[
       x\mapsto\e^{(\rho-1/2)x}\frac{x^j}{j!},
                 \qquad 0\le j<m_\rho .
\]
Their linear span $V$ is a core for $G$. Every closed linear subspace
of $\NN$ invariant under all $U_s$, $s\in\R$, is the closed span
of the root vectors of $G$ which it contains.
\end{theorem}

Under $t=\e^x$ the restriction of $\half I+G$ to $V$ is exactly
$L=\ii H_{\mathrm{BK}}$ of Theorem~\ref{thm:strip}. Thus the theorem
identifies the closure of this operator in $\NN$. To see why no other
spectrum occurs we first consider an abstract group.

\subsection{A convolution identity and the resolvent}
For a strongly continuous group $(U_s)_{s\in\R}$ with generator $G$ on
a complex Banach space $X$, we write $\res(z)=(zI-G)^{-1}$. All integrals
involving the group will be taken on vectors. At a pole of $\res$ we
call the coefficients of the negative powers in its Laurent expansion
the \emph{principal coefficients}.

\begin{lemma}\label{lem:resolvent}
Suppose $\|U_s\|\le M\e^{b|s|}$ with $b\ge0$. Let $\varkappa$ be
measurable with
\[
  \int_\R |\varkappa(t)|\e^{a|t|}\dd t<\infty\quad\text{for some }a>b,\qquad
  \int_\R \varkappa(t)U_{-t}x\dd t=0\quad(x\in X).
\]
We put $d(z)=\int_\R \varkappa(t)\e^{-zt}\dd t$ for $|\re z|<a$ and assume
$d(0)\ne0$. Then $\res$ is meromorphic in the plane. Its poles are
the spectral points of $G$ and occur only at zeroes of $d$ in
$|\re z|\le b$, with order at most the order of the zero.
Every resolvent operator is in the operator norm closure of the
linear span of the principal coefficients of $\res$ at all these poles.
\end{lemma}
\begin{proof}
\emph{The resolvent as a quotient.}
For a scalar $\lambda$ the difference $\e^{-\lambda t}-\e^{-zt}$
is divisible by $z-\lambda$. We use the integral form of this
divided difference with $U_{-t}$ in place of $\e^{-\lambda t}$.
The hypothesis on $\varkappa$ will eliminate the term $U_{-t}$.
For $|\re z|<a$ we put
\[
 Q(z)x=-\int_\R \varkappa(t)\int_0^t\e^{-z(t-u)}U_{-u}x\dd u\dd t ,
\]
using oriented integrals for $t<0$. Since $|t-u|+|u|=|t|$ on the
interval of integration, the inner integral and its derivatives of
order $k\ge0$ are bounded in norm on $|\re z|\le h<a$ by
\[
             M|t|^{k+1}\exp(\max(b,h)|t|)\|x\| .
\]
After multiplication by $|\varkappa(t)|$ the bound is integrable,
since $\max(b,h)<a$. In particular the estimate for $k=2$ on a
slightly larger substrip bounds the first-order Taylor remainder
by $C|\Delta z|^2\|x\|$ after integration. This proves holomorphy
of $Q$ in operator norm, and $k=0$ gives boundedness on each
closed substrip.

For $x\in\D(G)$ we have $GU_{-u}x=U_{-u}Gx$, so the same estimates
with $Gx$ in place of $x$ justify integration in the graph norm.
Differentiating
$\e^{-z(t-u)}U_{-u}x$ in $u$ amounts to applying $zI-G$ to this
expression. Integration from $0$ to $t$ gives $U_{-t}x-\e^{-zt}x$.
Multiplication by $-\varkappa(t)$ and integration in $t$ therefore give
\[
       (zI-G)Q(z)x=d(z)x=Q(z)(zI-G)x \qquad(x\in\D(G)).
\]
For $x_n\in\D(G)$ tending to $x\in X$, the identity
$GQ(z)x_n=zQ(z)x_n-d(z)x_n$ and closedness give
$Q(z)x\in\D(G)$ and $(zI-G)Q(z)x=d(z)x$. Consequently
\begin{equation}\label{quotientres}
            \res(z)=Q(z)/d(z)\qquad(|\re z|<a,\ d(z)\ne0).
\end{equation}
The function $d$ is holomorphic on the strip $|\re z|<a$ and not
identically zero, so its zeroes have no accumulation point in this
strip. In particular only finitely many of them lie in each bounded
subset of the closed strip $|\re z|\le b$.
On $|\re z|>b$ the group resolvents are given by
\[
  \res(z)x=
  \begin{cases}
    \displaystyle\int_0^\infty\e^{-zt}U_t x\dd t,&\re z>b,\\[4pt]
    \displaystyle-\int_{-\infty}^0\e^{-zt}U_t x\dd t,&\re z<-b .
  \end{cases}
\]
They agree with \eqref{quotientres} on the overlaps and satisfy
$\|\res(z)\|\le M/(|\re z|-b)$. To see what happens at a removable
singularity $\beta$, let $B$ be the norm limit of $\res(z)$ as
$z\to\beta$. For $x\in X$,
\[
 \res(z)x\to Bx,\qquad G\res(z)x=z\res(z)x-x\to\beta Bx-x .
\]
Closedness gives $(\beta I-G)Bx=x$. For $x\in\D(G)$, taking limits
in $\res(z)(zI-G)x=x$ gives the other inverse identity. Thus the
only spectral points are the genuine poles, whose orders are
bounded by \eqref{quotientres}.

\emph{Approximation by the principal coefficients.}
Meromorphy alone leaves open the possibility of an entire
contribution to the resolvent. We shall eliminate it using the
bounds on the two outer half-planes.

Let $\mathcal M$ be the norm closed linear span in $\mathcal L(X)$ of
all the principal coefficients.
In the quotient Banach space $\mathcal L(X)/\mathcal M$ the function
$W(z)=\res(z)+\mathcal M$ extends to an entire function, since the
quotient map kills every negative power in each Laurent expansion.
To show $W=0$, we fix a continuous linear functional $\ell$ on the
quotient and write $f=\ell W$. The bound for $\res$ controls $f$
away from the central strip. To extend this bound across the strip
we first estimate how fast $f$ can grow in the imaginary direction.
We choose
\[
                         b<h<r<a .
\]
In $|\re z|<r$ both $d$ and $df=\ell(Q+\mathcal M)$ are bounded and
holomorphic.
We map this strip to the unit disc by $\xi=\tan(\pi z/(4r))$.
Indeed, $w=\exp(\ii\pi z/(2r))$ ranges over the right half-plane,
and $\xi=-\ii(w-1)/(w+1)$. In particular the centre $z=0$ goes
to $\xi=0$. We write $\langle u\rangle_R$ for the mean of $u$ on $|\xi|=R<1$,
viewing the functions on the strip as functions of $\xi$.
We may suppose $f$ is not identically zero, and set $\log^+0=0$.
The submean inequality gives
$\langle\log|d|\rangle_R\ge\log|d(0)|$. The logarithmic singularities
at any zeroes on the circle are integrable. With
$\log^\pm t=\max\{\pm\log t,0\}$, we write
$\log^-|d|=\log^+|d|-\log|d|$. This controls the mean of the
negative part, which is the term we need when dividing by $d$.
Indeed,
\[
 \langle\log^+|f|\rangle_R
 \le\log^+\|df\|_\infty+\langle\log^-|d|\rangle_R 
 \le\log^+\|df\|_\infty+\log^+\|d\|_\infty-\log|d(0)|=:C ,
\]
where the norms are taken on $|\re z|<r$. For $|\xi|<R$ the
Poisson kernel on this circle is at most $(R+|\xi|)/(R-|\xi|)$.
Applying the Poisson estimate to the subharmonic function
$\log^+|f|$ and letting $R\uparrow1$ gives
\[
 \log^+|f(z)|\le C\frac{1+|\xi|}{1-|\xi|}
       \le C_h\exp\Bigl(\frac{\pi|\im z|}{2r}\Bigr)
                         \qquad(|\re z|\le h).
\]
For the last inequality we put $v=\pi\re z/(2r)$ and
$u=\pi\im z/(2r)$. Then $w=\e^{-u+\ii v}$, so
\[
  1-|\xi|^2=\frac{|w+1|^2-|w-1|^2}{|w+1|^2}
       =\frac{2\cos v}{\cosh u+\cos v}.
\]
Now $(1+|\xi|)/(1-|\xi|)\le4/(1-|\xi|^2)$ and $\cos v$ is
bounded below by the positive number $\cos(\pi h/(2r))$.

The choice of two different widths $h$ and $r$ now allows us to
take $\pi/(2r)<q<\pi/(2h)$. For $\eta>0$ we put
$f_\eta(z)=f(z)\exp(-\eta\cos(qz))$. On $|\re z|\le h$ we have
$\re\cos(qz)\ge\cos(qh)\cosh(q\im z)$. Thus for $|\im z|=T$
in this strip,
\[
 |f_\eta(z)|\le \exp\Bigl(C_h\e^{\pi T/(2r)}
                         -\eta\cos(qh)\cosh(qT)\Bigr)\to0 .
\]
Here $\cos(qh)>0$ and the negative term grows faster in absolute
value than the positive one. On the rectangle with these horizontal
sides we can therefore use the maximum principle.
On the vertical sides $|\re z|=h$ we have
$|f_\eta(z)|\le |f(z)|\le M\|\ell\|/(h-b)$ by the group resolvent
bound. Letting $T\to\infty$ gives this bound for $f_\eta$ throughout
the strip. Letting $\eta\downarrow0$ gives it for $f$. Since the same
bound holds outside the strip, Liouville's theorem makes $f$ constant.
The resolvent estimate on the positive real axis forces the constant
to be zero. Thus every $\ell$ annihilates $W(z)$ and Hahn--Banach
separation gives $W(z)=0$, as required.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:closed}}
\emph{The generator domain.}
On each compact interval $v$ is bounded below by a positive constant,
so convergence in $\HH$ implies local $L^1$ convergence. For
$F\in\D(G)$ and $\varphi\in C_c^\infty(\R)$ we obtain
\[
 \int_\R (GF)(x)\varphi(x)\dd x
 =\lim_{s\to0}\int_\R F(x)\frac{\varphi(x-s)-\varphi(x)}{s}\dd x
 =-\int_\R F(x)\varphi'(x)\dd x .
\]
Thus $GF=F'$ in the sense of distributions.
Conversely, if $F\in\NN$ and $F'\in\HH$, then
\[
                U_sF-F=\int_0^s U_tF'\dd t
\]
as distributions, by integrating the derivative of
$t\mapsto\langle F,\varphi(\cdot-t)\rangle$ for each test function
$\varphi$. The integral of the translates of $F'$ exists also
in $\HH$ by strong continuity. Dividing by $s$ and letting $s\to0$
therefore gives $F'$ as the limit in $\HH$ of difference quotients
belonging to $\NN$. By closedness $F'\in\NN$,
which proves the assertion.

\emph{Improving the decay of the kernel.}
To apply Lemma~\ref{lem:resolvent} we need an exponential moment of
order greater than $\half$. The kernel $K$ decays at rate $\half$ at
both ends. We cancel the two leading terms in turn by taking
differences of translates. We put $h=\log 2$ and $t=\e^{-x}$. Then
\[
 A(x):=\sqrt2\,K(x-h)-K(x)=\frac{\sqrt t}{\e^t+1},
\]
since $2b(2t)-b(t)=1/(\e^t+1)$. A second difference gives
\[
 \varkappa(x):=A(x)-\frac1{\sqrt2}A(x-h)
   =\sqrt t\Bigl(\frac1{\e^t+1}-\frac1{\e^{2t}+1}\Bigr)>0 .
\]
This is $O(t^{3/2})$ as $t\downarrow0$ and $O(\sqrt t\,\e^{-t})$
as $t\to\infty$. In particular $\varkappa(x)=O(\e^{-3|x|/2})$ and
$d(0)=\int_\R\varkappa(x)\dd x>0$.

For every $F$ satisfying \eqref{weightedL1}, $F*K=0$ implies
$F*\varkappa=0$, since $\varkappa$ is a linear combination of
translates of $K$. For $F\in\NN$ the integral
$\int_\R\varkappa(u)U_{-u}F\dd u$ exists in $\NN$ by \eqref{groupbound}.
For each compact interval $J$ the estimate
\[
  \int_J |F(x-u)|\dd x\le C_J\|U_{-u}F\|_{\HH}
                 \le C_J\e^{|u|/2}\|F\|_{\HH}
\]
justifies Fubini's theorem after multiplication by $|\varkappa(u)|$.
The vector integral therefore equals $F*\varkappa$ in
$L^1_{\rm loc}(\R)$, and so is zero. Thus
Lemma~\ref{lem:resolvent} applies with $a=1$ and $b=\half$.

The transform $d$ of $\varkappa$ is holomorphic for $|\re z|<3/2$.
In the open strip $|\re z|<\half$ each shift by $h$ contributes
a factor $\e^{-zh}=2^{-z}$, so
\begin{equation}\label{dkernel}
 d(z)=(2^{1/2-z}-1)(1-2^{-1/2-z})\,\mathcal C(z),
\end{equation}
where $\mathcal C(z)=\int_\R \e^{-zx}K(x)\dd x
=-\Gamma(\half+z)\zeta(\half+z)$ by Lemma~\ref{lem:mellin}.
Both factors preceding $\mathcal C(z)$ are nonzero in this open
strip. We exclude poles on its boundary directly from the norm.

\emph{From the poles to the Jordan chains.}
Let $\beta$ be a pole of $\res$ of order $m$. We write its principal
part as $\sum_{j=1}^m C_{-j}(z-\beta)^{-j}$. On a small positively
oriented circle $\mathcal C_\beta$ about $\beta$ the identity
$G\res(z)=z\res(z)-I$ gives continuity of $\res(z)$ as a map into
the bounded operators from $\NN$ to $\D(G)$ with the graph norm.
We may therefore apply $G$ under the integral in
\[
 C_{-j}F=\frac1{2\pi\ii}\int_{\mathcal C_\beta}
           (z-\beta)^{j-1}\res(z)F\dd z .
\]
Since $(G-\beta I)\res(z)=(z-\beta)\res(z)-I$, we obtain
\[
       (G-\beta I)C_{-j}=C_{-j-1},\qquad C_{-m-1}=0 .
\]
Iterating this identity gives $(G-\beta I)^mF=0$ for every $F$
in one of these ranges. By the domain description,
\[
  (\e^{-\beta x}F)^{(m)}=\e^{-\beta x}(G-\beta I)^mF=0
\]
in distributions. A distribution with vanishing first derivative
is constant, so successive integration gives $F(x)=\e^{\beta x}p(x)$
with $p$ a polynomial of degree less than $m$. In particular the
coefficients have finite rank. If $\re\beta=\half$, the integrand
in the squared $\HH$ norm on $x>0$ is $(1+x^2)|p(x)|^2$, which is
integrable only for $p=0$. For $\re\beta=-\half$ the same conclusion
holds on $x<0$. Either case contradicts $C_{-m}\ne0$.

In the open strip Lemma~\ref{lem:resolvent} and \eqref{dkernel}
give $m\le m_{\half+\beta}$. Conversely, for $\rho=\half+\beta$ a
zero, Theorem~\ref{thm:strip} gives the whole chain in the statement
of Theorem~\ref{thm:closed}. We write $e_j(x)=\e^{\beta x}x^j/j!$ for
its members. Since $e_j'=\beta e_j+e_{j-1}$ with $e_{-1}=0$, the
domain description gives $e_j\in\D(G^n)$ for every $n\ge1$. For $z$
in the resolvent set, direct application of $zI-G$ gives the finite
inverse formula
\[
 \res(z)e_j=\sum_{l=0}^j\frac{e_{j-l}}{(z-\beta)^{l+1}} .
\]
Taking $j=m_\rho-1$ shows that the pole has order at least $m_\rho$,
hence exactly $m_\rho$. The residue acts as the identity on the
chain and its range is contained in the span of the chain by the
preceding paragraph. Every root vector belongs to this range, since
the same inverse formula with $e_{j-l}$ replaced by $(G-\beta I)^l F$
holds whenever $(G-\beta I)^{j+1}F=0$, with $F$ in place of $e_j$
on the left. This proves the assertions on the spectrum and
the algebraic multiplicities.

\emph{Compactness and synthesis.}
It now follows from Lemma~\ref{lem:resolvent} that each resolvent is
a norm limit of finite-rank operators and has range in the closure
of $V$. This proves compactness of the resolvent. Its range
$\D(G)$ is dense, so $V$ is dense in $\NN$. To see that $V$ is
a core, we take $F\in\D(G)$ and approximate $(I-G)F$ in $\NN$ by
$H_n\in V$. Then $F_n=\res(1)H_n$ belongs to $V$ by the finite
inverse formula, and
\[
  F_n\to F,\qquad GF_n=F_n-H_n\to GF .
\]

Finally, let $Y$ be a closed subspace invariant under every $U_s$.
The convolution identity still holds on $Y$, and the generator of
the restricted group agrees with $G$ on its domain, since the
difference quotients are the same. We apply Lemma~\ref{lem:resolvent}
to this group. The contour argument on $Y$ shows that the ranges
of the principal coefficients consist of root vectors of $G$
in $Y$ and the zero vector. Their closed linear span contains the
range of the restricted resolvent and hence all of $Y$. This proves
the last assertion of Theorem~\ref{thm:closed}. \hfill$\square$\par
\addvspace{\baselineskip}

This proof gives approximation by finite linear combinations of root
vectors. It makes no assertion about convergence of the series obtained
by arranging the residues in order of increasing height.

\subsection{The dilates of an individual weight}\label{sec:individual}
Theorem~\ref{thm:closed} applies in particular to the closed span
of the translates of a single $F\in\NN$. We now determine which
root vectors are needed for this particular $F$. The answer can
be read off from the poles of a half-line Laplace transform. We
first work under the sole integrability condition \eqref{weightedL1}.
We put
\[
    E=L^1(\R,\e^{-|x|/2}\dd x),\qquad \|F\|_E=I(F).
\]
For $F\in E$ with $F*K=0$, let
\[
 F_+=F\mathbf1_{[0,\infty)},\qquad F_-=-F\mathbf1_{(-\infty,0)},
 \qquad H_F=F_+*\varkappa=F_-*\varkappa .
\]
The last equality follows from $F=F_+-F_-$ and $F*\varkappa=0$.
Its advantage is that on either half-line we can choose the
representation for which the arguments of $H_F$ and of $F$ have
opposite signs. For instance, if $x\le0$ then $|x-y|=|x|+y$ for
$y\ge0$, so
\[
 |H_F(x)|\le C\e^{-3|x|/2}
          \int_0^\infty|F(y)|\e^{-3y/2}\dd y
          \le C\e^{-3|x|/2}\|F\|_E .
\]
For $x\ge0$ we use $F_-$ to obtain the same bound.
Thus, with $d$ the transform of $\varkappa$, the function
\[
   A_F(z)=\frac{1}{d(z)}\int_\R\e^{-zx}H_F(x)\dd x
                       \qquad(|\re z|<3/2)
\]
is meromorphic. To identify it for $\half<\sigma=\re z<3/2$, we use
$H_F=F_+*\varkappa$. Both $\e^{-\sigma x}F_+(x)$ and
$\e^{-\sigma x}\varkappa(x)$ are integrable. Fubini's theorem
therefore factors the numerator into the transform of $F_+$ times
$d(z)$. Using $F_-$ in the opposite strip gives, after cancellation
and removal of common zeroes,
\begin{equation}\label{halflaplace}
 A_F(z)=
 \begin{cases}
  \displaystyle\int_\R \e^{-zx}F_+(x)\dd x,& \half<\re z<3/2,\\[6pt]
  \displaystyle\int_\R \e^{-zx}F_-(x)\dd x,& -3/2<\re z<-\half.
 \end{cases}
\end{equation}
The integrals extend $A_F$ to the two half-planes
$\re z>\half$ and $\re z<-\half$, respectively. Both remain bounded
by $\|F\|_E$ up to the boundary, excluding poles there. Hence the
set $\mathcal P_F$ of poles of $A_F$ and their orders $n_\beta$
satisfy
\[
    \beta\in\mathcal P_F\quad\Longrightarrow\quad
    |\re\beta|<\half,\qquad n_\beta\le m_{\half+\beta}
\]
by \eqref{dkernel}. For example, if $F(x)=\e^{\beta x}x^j$ is a
null weight in $E$, differentiating
$\int_0^\infty\e^{-(z-\beta)x}\dd x=1/(z-\beta)$ $j$ times in
$\beta$ gives $A_F(z)=j!/(z-\beta)^{j+1}$.

If $F$ satisfies \eqref{weightgrowth}, the half-line integrals
converge even for $\re z>a$ and $\re z<-a$, respectively.
Consequently $|\re\beta|\le a$. At $|\re\beta|=a$ we also have
$n_\beta\le k+1$. Indeed, approach $\beta$ from the outer half-plane
along the horizontal line through it. At distance $\delta$ from the
pole the modulus of $A_F$ is bounded by a constant times
\[
 \int_0^\infty(1+x)^k\e^{-\delta x}\dd x
 =\delta^{-k-1}\int_0^\infty(\delta+u)^k\e^{-u}\dd u
 =O(\delta^{-k-1})
\]
as $\delta\downarrow0$, whereas a pole of order $n_\beta$ gives
growth comparable to $\delta^{-n_\beta}$.

For weights with this growth bound we shall use two further
topologies. For $a<b_0<\half$ we put
\[
 Y=L^1(\R,\e^{b_0|x|}\dd x),\qquad
 C_{b_0}=\{f:\e^{-b_0|\cdot|}f\in C_0(\R)\},\qquad
 \|f\|_{b_0}=\sup_{x\in\R}\e^{-b_0|x|}|f(x)|.
\]
We use the weak$^*$ topology of $Y^*$ with pairing
$\int_\R F(x)h(x)\dd x$, and for continuous functions also the
norm of $C_{b_0}$. The strict inequality $a<b_0$ absorbs the
polynomial factor in \eqref{weightgrowth}.

\begin{theorem}\label{thm:synthesis}
Let $F\in E$ satisfy $F*K=0$. Then
\[
 \overline{\operatorname{span}}\{F(\cdot+y):y\in\R\}
   =\overline{\operatorname{span}}
       \{x\mapsto\e^{\beta x}x^j:\beta\in\mathcal P_F,\ 0\le j<n_\beta\}
\]
in the norm of $E$, and also in the norm of $\HH$ if $F\in\HH$.
If $F$ satisfies \eqref{weightgrowth} and $a<b_0<\half$, the
equality holds for the weak$^*$ closures in $Y^*$ and, for continuous
$F$, for the norm closures in $C_{b_0}$.
\end{theorem}

Under $t=\e^x$ each function on the right becomes a null weight
in $V$ by Theorem~\ref{thm:strip}. In the last case, for every
$\varepsilon>0$ there is therefore a $v\in V$ which is a linear
combination of the functions $t^\beta(\log t)^j$ with
$\beta\in\mathcal P_F$ and $0\le j<n_\beta$ such that
\[
  \sup_{t>0}\min(t^{b_0},t^{-b_0})|w(t)-v(t)|<\varepsilon .
\]

\begin{proof}[Proof of Theorem~\ref{thm:synthesis}]
\emph{The spaces on which to apply the resolvent lemma.}
In each of $E$, $\HH$ and $C_{b_0}$ let $X$ be the subspace of
solutions of $f*K=0$. Each space embeds continuously in $E$. We
have proved this for $\HH$, and for $C_{b_0}$ we have
\[
 \|f\|_E\le\|f\|_{b_0}\int_\R\e^{-(1/2-b_0)|x|}\dd x
           =\frac{2\|f\|_{b_0}}{1/2-b_0}.
\]
Thus pointwise convolution with $K$ defines continuous
functionals and $X$ is closed. Translations are strongly
continuous by density of continuous functions of compact support
and have norm at most $\e^{|s|/2}$, by \eqref{groupbound} for $\HH$
and directly in the other two cases. As in the proof of
Theorem~\ref{thm:closed}, the convolution identity with $\varkappa$
allows us to apply Lemma~\ref{lem:resolvent} on $X$ with group
bound $\e^{|s|/2}$ and exponential moment of order one.

For the weak$^*$ topology we work on a predual. We put
\[
 Z_K=\{f\in Y^*:f*K=0\},\qquad X=Y/(Z_K)_\perp .
\]
Since $K(t-\cdot)\in Y$ for every $t$, the space $Z_K$ is weak$^*$
closed and $X^*=Z_K$. The maps $h\mapsto h(\cdot-s)$ on $Y$ preserve
the preannihilator $(Z_K)_\perp$ by translation invariance of $Z_K$.
They induce a strongly continuous group $V_s$ on $X$ with
$\|V_s\|\le\e^{b_0|s|}$ and transpose $V_s^\top=U_s$ on $Z_K$.
Since $Y^*$ embeds continuously in $E$, we have $f*\varkappa=0$ for
$f\in Z_K$. For $h\in Y$ we therefore obtain
\[
 \Bigl\langle\int_\R \varkappa(t)V_{-t}[h]\dd t,f\Bigr\rangle
   =\int_\R h(x)(f*\varkappa)(x)\dd x=0 ,
\]
where the absolute integral is at most
\[
   \|h\|_Y\|f\|_{Y^*}\int_\R|\varkappa(t)|\e^{b_0|t|}\dd t
\]
by $|f(x-t)|\le\|f\|_{Y^*}\e^{b_0|x|+b_0|t|}$ almost everywhere.
Since $X^*$ separates points, the vector integral on the left
vanishes in $X$. Thus the same lemma applies on $X$ without any
assumption of norm continuity of the orbits in $Y^*$.

\emph{The resolvent of a single orbit.}
We write $R_F(z)$ for the resolvent of the group generator on $X$ applied
to $F$ in the norm cases, and for its transpose applied to $F$ in
the weak$^*$ case. For $\re z>\half$ the Laplace formula, followed
by $u=x+t$ and \eqref{halflaplace}, gives
\begin{equation}\label{orbitres}
 R_F(z)(x)=\int_0^\infty \e^{-zt}F(x+t)\dd t 
 =\e^{zx}\Bigl(A_F(z)-\int_0^x\e^{-zu}F(u)\dd u\Bigr).
\end{equation}
For the transpose, we pair against $h\in Y$ and use Fubini's theorem.
The integral of the absolute value is bounded by
\[
 \|h\|_Y\|F\|_{Y^*}\int_0^\infty \e^{-(\re z-b_0)t}\dd t<\infty .
\]
For each $R>0$, $R_F(z)$ and the last expression in \eqref{orbitres}
continue meromorphically to the plane with values in $L^1([-R,R])$,
by Lemma~\ref{lem:resolvent} and the construction of $A_F$,
respectively. Indeed the finite integral on the right is entire
there, since for $|x|\le R$ its $k$th derivative is bounded by
$R^k\e^{R|\re z|}\int_{-R}^R |F(u)|\dd u$.
Uniqueness of continuation for every $R$ identifies $R_F(z)$
with this last expression in $L^1_{\rm loc}(\R)$, which determines
the elements of all the spaces under consideration. The Laplace
integral itself was needed only in the initial half-plane.

At a pole $\beta$ of $A_F$ we write $\sum_{l=1}^{n_\beta}a_{-l}(z-\beta)^{-l}$
for its principal part. In \eqref{orbitres} only the term
$\e^{zx}A_F(z)$ contributes negative powers. Multiplying the
principal part by the Taylor series of
$\e^{\beta x}\e^{(z-\beta)x}$ gives as coefficient of $(z-\beta)^{-k}$
\[
       \e^{\beta x}\sum_{l=k}^{n_\beta}
           a_{-l}\frac{x^{l-k}}{(l-k)!}\qquad(1\le k\le n_\beta).
\]
Taking $k=n_\beta,n_\beta-1,\ldots,1$ gives polynomials of
successive degrees $0,1,\ldots,n_\beta-1$ after removing the
exponential. Each leading coefficient is nonzero since
$a_{-n_\beta}\ne0$. Thus the coefficients span exactly the functions
$\e^{\beta x}x^j$ with $0\le j<n_\beta$. Formula~\eqref{orbitres}
also shows that $R_F$ has no poles outside $\mathcal P_F$.

\emph{The two inclusions.}
Let $S$ denote the closed span of the translates and $P$ the
closed span of the exponential monomials in the theorem, each in
the topology under consideration.

A continuous functional in any of the norm cases, or a predual
functional in the weak$^*$ case, annihilating the translates of $F$
annihilates $R_F(z)$ for $\re z>\half$ by the Laplace formula.
By continuation it annihilates every principal coefficient.
By Hahn--Banach separation each such coefficient belongs to $S$,
so $P\subseteq S$.

Conversely, an operator norm approximation by Laurent coefficients
as in Lemma~\ref{lem:resolvent} remains valid on taking transposes,
since transposition preserves the norm. Applying it to $F$ shows
that $R_F(m)\in P$ for every positive integer $m$. To recover $F$,
we write $T_t$ for the group on $X$, with generator $B$. For $u\in X$,
\[
 m(mI-B)^{-1}u=\int_0^\infty\e^{-s}T_{s/m}u\dd s\to u .
\]
Indeed the integrand tends to $\e^{-s}u$ by strong continuity and
has norm at most $\e^{-s/2}\|u\|$. Taking $u=F$ in the norm cases,
or pairing with $F$ for arbitrary $u$ in the predual case, gives
$mR_F(m)\to F$ in the required topology. Hence $F\in P$. The
binomial expansion of $(x+y)^j$ shows that translating each
monomial uses only monomials with the same exponent and no higher
degree. Since translations are continuous in each topology, $P$
is translation invariant. Thus $S\subseteq P$.
\end{proof}

\subsection{The spectrum of a single translation}\label{sec:annulus}
We return to the Hilbert space $\HH$ of \eqref{intro:H} and set
\[
  \NN_0=\overline{\operatorname{span}}^{\,\HH}
             \{x\mapsto\e^{\ii\gamma x}:\gamma\in Z\}.
\]
The space $\NN_0$ is a closed invariant subspace of $\NN$.
The generator $G_0$ of the restricted group has compact resolvent,
with $\sigma(G_0)=\ii Z$ and simple eigenvalues. Indeed, the argument
of Theorem~\ref{thm:closed} applies on $\NN_0$. On a character the
resolvent acts by multiplication by $(z-\ii\gamma)^{-1}$. A principal
coefficient at any other point, or of any higher order, would vanish
on the dense character span and hence everywhere. The residue at
$\ii\gamma$ fixes the corresponding character and kills every other
one. Its range is therefore precisely that one-dimensional space,
even if the zero of $\zeta$ is multiple.

The spectral mapping equality can fail for a group even when its
generator has compact resolvent. An example is given in
\cite[Chapter~IV, Counterexample~3.4 and Exercise~3.5(1)]{EN}.
Here we can determine the entire spectrum of each group element.
We recall that $\lambda\in\sigma_{\rm ap}(T)$ means that
$\inf_{\|f\|=1}\|(T-\lambda I)f\|=0$. We write
$\sigma_{\ess}(T)$ and $\|T\|_{\ess}$ for the spectrum and norm
of the image of $T$ in the quotient by the compact operators.

\begin{theorem}\label{thm:annulus}
Let $s\ne0$. For each of the spaces $Y=\NN_0$ and $Y=\NN$ we have
\begin{equation}\label{annulus}
 \sigma_{\ess}(U_s|_Y)=\sigma_{\rm ap}(U_s|_Y)=\sigma(U_s|_Y)
 =\{\lambda\in\C:\e^{-|s|/2}\le|\lambda|\le\e^{|s|/2}\}.
\end{equation}
Furthermore $\|U_s|_Y\|_{\ess}=\|U_s|_Y\|=\e^{|s|/2}$. The point spectra are
\[
 \sigma_{\rm p}(U_s|_{\NN_0})=\{\e^{\ii s\gamma}:\gamma\in Z\},\qquad 
  \sigma_{\rm p}(U_s|_{\NN})=\{\e^{s(\rho-1/2)}:0<\re\rho<1,\ \zeta(\rho)=0\}.
\]
\end{theorem}
\begin{proof}
We shall use clusters of frequencies in $Z$ to approximate
eigenvectors of translation on the ambient space $\HH$. The
frequencies in each cluster are distinct, but we need no lower
bound for their mutual distances.

\emph{The clusters.} By
Conrey's lower bound for the proportion of \emph{simple} zeroes on the
line \cite[(11)--(12) and Theorem~1]{Conrey} and the Riemann--von
Mangoldt formula \cite[Corollary~1.2]{HSW},
\[
          \#\{\gamma\in Z:0<\gamma\le T\}\ge cT\log T
\]
for large $T$ and some $c>0$. These ordinates are counted without
repetition. For each integer $j\ge1$ we can therefore find $T_j>j$
such that $[T_j,T_j+1/j]$ contains at least $j+1$ distinct ordinates.
Otherwise each of the $O(jT)$ intervals of length $1/j$ needed
to cover $[j+1,T]$ would contain at most $j$ ordinates. For fixed
$j$ this gives a bound $O_j(T)$, contradicting the lower bound.

Let $M_j f(x)=\e^{\ii T_jx}f(x)$. We claim that
\begin{equation}\label{cluster}
                  \dist(M_j f,\NN_0)\to0\qquad(f\in\HH).
\end{equation}
In fact, let $W_j$ be the span of the characters corresponding to
$j+1$ distinct ordinates in $[T_j,T_j+1/j]$. We prove \eqref{cluster}
with $W_j$ in place of $\NN_0$.

The point of passing to $W_j^\perp$ is that the approximation
problem becomes a bound for holomorphic functions with many
prescribed zeroes. We put $f_z(x)=\e^{zx}$ and fix $|\re z|<r<\half$.
For $g\in W_j^\perp$
of norm one, the function
\[
        F(w)=\iprod{M_j f_w}{g}_{\HH}
            =\int_\R \e^{(w+\ii T_j)x}\overline{g(x)}v(x)^2\dd x
\]
is holomorphic on $|\re w|<r$ and bounded there by
$C_r=\|\e^{r|\cdot|}\|_{\HH}$, by Cauchy--Schwarz. Indeed the
same estimate with $|x|\e^{r|x|}$ in place of $\e^{r|x|}$
justifies differentiation under the integral. Each chosen ordinate
$\gamma$ gives a zero at $w=\ii(\gamma-T_j)$, since $M_j f_w$
then belongs to $W_j$.

The map $\Phi(w)=\exp(-\ii\pi w/(2r))$ sends this strip conformally
onto the right half-plane. The $j+1$ zeroes of $F\circ\Phi^{-1}$
just found lie in $[1,\e^{\pi/(2r)}]$. For each such zero $a$ the map
$\xi\mapsto(\xi-a)/(\xi+a)$ takes the half-plane conformally onto the
unit disc and sends $a$ to zero. By Schwarz's lemma, division by this
factor preserves the bound $C_r$. The other zeroes persist, so
successive division gives
\[
  |F(z)|\le C_r q^{j+1},\qquad
  q=\max_{1\le a\le\e^{\pi/(2r)}}
            \Bigl|\frac{\Phi(z)-a}{\Phi(z)+a}\Bigr|<1 .
\]
Here $q<1$ by compactness, since $\re\Phi(z)>0$ and $a>0$.
The supremum of $|F(z)|$ over the unit vectors of $W_j^\perp$
is the norm of the component of $M_jf_z$ orthogonal to $W_j$.
Thus $\dist(M_j f_z,W_j)\le C_r q^{j+1}$. This bound uses only
that the offsets are distinct and belong to $[0,1]$.

The functions $f_{\ii u}$, $u\in\R$, have dense linear span in $\HH$.
Indeed, if $g\in\HH$ is orthogonal to all of them, the Fourier
transform of $\overline g\,v^2\in L^1(\R)$ vanishes, hence $g=0$.
For a finite linear combination $p$ of these characters the
distance of $M_jp$ to $W_j$ tends to zero by the preceding estimate
applied to each term. Since each $M_j$ is an isometry,
\[
 \dist(M_jf,W_j)\le\|f-p\|_{\HH}+\dist(M_jp,W_j).
\]
First letting $j\to\infty$ and then approximating $f$ by $p$
proves \eqref{cluster}.

\emph{Approximate eigenvectors.}
We pass to a subsequence on which $\e^{\ii sT_j}\to\eta$. Given $\lambda$
in the interior of the annulus, we take $\beta$ with $|\re\beta|<\half$
and $\eta\e^{s\beta}=\lambda$. Indeed any logarithm of
$\lambda/\eta$ divided by $s$ has real part $\log|\lambda|/s$,
of absolute value less than $\half$. Then $f(x)=\e^{\beta x}$
belongs to $\HH$ and
\[
    (U_s-\lambda I)M_jf=(\e^{\ii sT_j+s\beta}-\lambda)M_jf\to0 .
\]
By \eqref{cluster} we can replace $M_jf$ by its orthogonal projection
onto $\NN_0$ at a cost tending to zero in norm. The norms of the
projections tend to $\|f\|_{\HH}>0$. Moreover, $M_j f\to0$ weakly
by the Riemann--Lebesgue lemma applied to
$f\overline g\,v^2\in L^1(\R)$ for $g\in\HH$. Thus the normalised
projections form a weakly null sequence of approximate eigenvectors
in $\NN_0$, hence also in $\NN$. We write $u_j$ for these unit vectors
and $T=U_s|_Y$. If $A(T-\lambda I)=I+C$ with $A$ bounded and $C$
compact, then
\[
 u_j=A(T-\lambda I)u_j-Cu_j\longrightarrow0
\]
in norm, since a compact operator takes a weakly null sequence to
a norm null sequence. This contradicts $\|u_j\|=1$. Hence $\lambda$
belongs to both the approximate point spectrum and the essential
spectrum.

Both sets are closed. For the former this follows because
$\lambda\mapsto\inf_{\|f\|=1}\|(T-\lambda I)f\|$ is $1$-Lipschitz,
and the latter is a spectrum in a Banach algebra. This adds the two
boundary circles. Conversely \eqref{groupbound} gives
$\|T\|,\|T^{-1}\|\le\e^{|s|/2}$. The Neumann series for
$I-T/\lambda$ outside the outer circle and for $I-\lambda T^{-1}$
inside the inner circle exclude all other points from the spectrum.
Since the spectral radius in the quotient by the compact operators
is bounded by the quotient norm, we obtain
\[
  \e^{|s|/2}\le\|U_s|_Y\|_{\ess}\le\|U_s|_Y\|\le\e^{|s|/2}.
\]

\emph{Actual eigenvectors.}
If $U_s f=\lambda f$ with $0\ne f\in Y$, we take $\mu$ with
$\e^{s\mu}=\lambda$. The continuous function $t\mapsto\e^{-\mu t}U_t f$
is periodic of period $p=|s|$. Its Fourier coefficients are
\[
 h_k=\frac1p\int_0^p \e^{-(\mu+2\pi\ii k/p)u}U_u f\dd u
 \qquad(k\in\mathbb Z).
\]
Some $h_k$ is nonzero. Otherwise pairing with a functional nonzero
on $f$ would give a scalar continuous periodic function with all
Fourier coefficients zero but nonzero value at the origin. In
$U_t h_k$ we change variables from $u$ to $u+t$. The integral of the
periodic integrand over $[t,t+p]$ equals its integral over $[0,p]$,
giving
\[
 U_t h_k=\e^{(\mu+2\pi\ii k/p)t}h_k .
\]
Differentiating at zero shows that $\mu+2\pi\ii k/p$ is a generator
eigenvalue, and its exponential at time $s$ is $\lambda$.
Conversely, if the generator has eigenvector $h$ with eigenvalue
$\beta$, then $\e^{-\beta t}U_th$ has derivative zero, so
$U_sh=\e^{s\beta}h$. The two generator spectra now give both
formulas.
\end{proof}

\subsection{The Hilbert norm and the growth of the resolvent}\label{sec:compareNorms}
The extra radii in \eqref{annulus} are already present on $\NN_0$.
In particular, for $s\ne0$ the spectral mapping equality fails even
after taking the closure,
\[
  \overline{\exp(s\sigma(G_0))}\ \subseteq\ \{\lambda\in\C:|\lambda|=1\}
       \ \subsetneq\ \sigma(U_s|_{\NN_0}).
\]
The role of the norm can be seen by completing exactly the same span
of characters in a different weighted space.

\begin{corollary}\label{cor:othernorm}
For $0<b<\half$ we put
\[
 \HH_b=L^2(\R,\e^{-2b|x|}\dd x),\qquad
 Y_b=\overline{\operatorname{span}}^{\,\HH_b}
                  \{x\mapsto\e^{\ii\gamma x}:\gamma\in Z\}.
\]
The translation generator on $Y_b$ has compact resolvent and simple
spectrum $\ii Z$, while for every $s\ne0$,
\[
   \sigma_{\ess}(U_s|_{Y_b})=\sigma_{\rm ap}(U_s|_{Y_b})
   =\sigma(U_s|_{Y_b})=\{\lambda\in\C:\e^{-b|s|}\le|\lambda|\le\e^{b|s|}\}.
\]
Moreover $\|U_s|_{Y_b}\|_{\ess}=\|U_s|_{Y_b}\|=\e^{b|s|}$.
\end{corollary}
\begin{proof}
The translations have norm at most $\e^{b|s|}$ on $\HH_b$. The
functionals $F\mapsto(F*K)(-\log n)$ are continuous since
$I(F)\le\|F\|_{\HH_b}\|\e^{-(1/2-b)|\cdot|}\|_2$.
The integral $\int_\R K(t)U_{-t}\dd t$ vanishes on the characters in
$Y_b$ by \eqref{nullconv}, hence on $Y_b$ by boundedness of the
integral operator. Here the original kernel $K$ already has an
exponential moment of order $a$ for any $b<a<\half$, and its
transform at zero is positive. We may therefore apply
Lemma~\ref{lem:resolvent} directly. We write $\varphi_\gamma(x)=\e^{\ii\gamma x}$. On this vector
the resolvent acts by multiplication by $(z-\ii\gamma)^{-1}$.
Thus the residue at $\ii\gamma$ fixes $\varphi_\gamma$ and kills
each $\varphi_\eta$ with $\eta\ne\gamma$. All other principal
coefficients vanish on the character span. Since these coefficients
are bounded operators and the span is dense in $Y_b$, the only
poles are simple poles at $\ii\gamma$, with residues of rank one.
The lemma now gives compactness by finite-rank approximation.

For a single translation we return to the proof of \eqref{cluster}.
The bound for the holomorphic functions in that proof is now
$\|\e^{r|\cdot|}\|_{\HH_b}<\infty$ for $0<r<b$. Thus the distance
of $M_j f_\beta$ to $Y_b$ tends to zero whenever $|\re\beta|<b$,
by choosing $r$ between $|\re\beta|$ and $b$. These functions have
constant norm and tend weakly to zero by the Riemann--Lebesgue
lemma. For each $\lambda$ in the open annulus, we choose a limit
point $\eta$ of $\e^{\ii sT_j}$ and take $\e^{s\beta}=\lambda/\eta$.
The normalised projections onto $Y_b$ along the corresponding
subsequence are weakly null approximate eigenvectors at $\lambda$.
The closure and norm arguments of Theorem~\ref{thm:annulus} now
give the assertions with $b$ in place of $\half$.
\end{proof}

Thus the radii in \eqref{annulus} reflect the interval of real
exponents admitted by the norm. No equivalent Hilbert norm on
$\NN_0$ or $\NN$ can make the group unitary, since passing to an
equivalent norm leaves the spectrum unchanged.

We can use \eqref{cluster} to compare operator norms on the full
space and on the invariant subspace, and to estimate the resolvent
of the restricted generator. In what follows we take
\[
  (X,Y,b)=(\HH,\NN_0,\half),\quad(\HH,\NN,\half)
       \quad\text{or}\quad(\HH_b,Y_b,b)\quad(0<b<\half\text{ in the last case}).
\]
Writing $P_Y$ for the orthogonal projection in $X$ onto $Y$, we have
for the same $T_j$ as in \eqref{cluster}
\begin{equation}\label{modulate}
    \|P_YM_jf-M_jf\|_X\to0,\qquad
    M_jf\rightharpoonup0\qquad(f\in X).
\end{equation}
If $B=\sum_{l=1}^n c_lU_{s_l}$ on $X$, then
\[
            \|B|_Y\|_{\ess}=\|B|_Y\|=\|B\|.
\]
Indeed, we pass to a subsequence on which the phases
$\e^{\ii s_lT_j}$ converge for all $l$. Then
$M_j^{-1}BM_j=\sum_l c_l\e^{\ii s_lT_j}U_{s_l}$ converges in
operator norm to an operator $B'$ with $\|B'\|=\|B\|$, since $M_j$
is unitary on $X$. We set $g_j=P_YM_jf$. By \eqref{modulate}, $g_j$
is weakly null, so $Cg_j\to0$ for every compact operator $C$ on $Y$.
Consequently
\[
 \|(B|_Y+C)g_j-M_j B'f\|_X
 \le\|B\|\,\|g_j-M_jf\|_X+\|Cg_j\|_X 
 +\|(M_j^{-1}BM_j-B')f\|_X\to0 .
\]
Taking norms and using the isometry of $M_j$ again gives
\[
   \|(B|_Y+C)P_YM_jf\|_X\longrightarrow\|B'f\|_X .
\]
Since $\|P_YM_jf\|_X\le\|f\|_X$, taking the supremum over unit
vectors $f\in X$ gives $\|B|_Y+C\|\ge\|B\|$. Taking the infimum
over $C$ yields $\|B|_Y\|_{\ess}\ge\|B\|$, and the reverse
inequalities follow from restriction and passage to the quotient.
For sums of translations on
Le Blanc's quotient we refer to \cite[Corollary~14.4]{LeBlanc}.

\medskip
We next use \eqref{modulate} to determine how large the resolvent
can be at points with large imaginary part. We write $G_Y$ for the generator on $Y$ and put
\[
    m_Y(z)=\inf\{\|(zI-G_Y)g\|_X:g\in\D(G_Y),\ \|g\|_X=1\}.
\]
On the resolvent set this equals $\|(zI-G_Y)^{-1}\|^{-1}$ and at every
spectral point it is zero, since all spectral points are eigenvalues.

\begin{proposition}\label{prop:lower}
For the sequence $T_j$ in \eqref{modulate} we have, locally uniformly
for $z\in\C$,
\[
        \lim_{j\to\infty}m_Y(z+\ii T_j)=\max\{|\re z|-b,0\}.
\]
\end{proposition}
\begin{proof}
We begin with the case $|\re z|<b$ and set $f(x)=\e^{zx}$, $f_j=M_jf$
and $g_j=P_Yf_j$. Although $\|g_j-f_j\|_X\to0$, this estimate gives
no control of derivatives. To obtain approximate eigenvectors in
$\D(G_Y)$, we fix $r>b$ and put
\[
 h_j=(r-z)\bigl((r+\ii T_j)I-G_Y\bigr)^{-1}g_j
    =(r-z)\int_0^\infty \e^{-(r+\ii T_j)t}U_tg_j\dd t .
\]
Since $U_tf_j=\e^{(z+\ii T_j)t}f_j$, the expression on the right
with $f_j$ in place of $g_j$ equals $f_j$ in $X$. Consequently
\[
 \|h_j-f_j\|_X\le |r-z|\int_0^\infty\e^{-(r-b)t}\dd t\,\|g_j-f_j\|_X
             =\frac{|r-z|}{r-b}\|g_j-f_j\|_X\to0 .
\]
Subtracting $(r-z)h_j$ from the resolvent equation for $h_j$ gives
\[
 \bigl((z+\ii T_j)I-G_Y\bigr)h_j=(r-z)(g_j-h_j)\to0 .
\]
As $\|h_j\|_X\to\|f\|_X>0$, this proves the assertion in the open strip.

For every unit vector $g$ in the domain the function
$z\mapsto\|(zI-G_Y)g\|_X$ is $1$-Lipschitz, so its infimum over
these $g$ is $1$-Lipschitz too. For $|\re w|<b$ we thus have
\[
  \limsup_j m_Y(z+\ii T_j)
     \le |z-w|+\limsup_j m_Y(w+\ii T_j)=|z-w|.
\]
Taking the infimum over $w$ gives the distance to the open strip,
namely $\max\{|\re z|-b,0\}$. For $|\re z|>b$ the group bound gives
\[
   \big\|\bigl((z+\ii T_j)I-G_Y\bigr)^{-1}\big\|
              \le\frac{1}{|\re z|-b},
\]
which yields the matching lower bound. On the boundary the upper
bound is already zero. Finally, on a compact set we choose a finite
$\varepsilon$-net. For large $j$ the error is at most $\varepsilon$
on the net. Both functions are $1$-Lipschitz, so the error is at
most $3\varepsilon$ on the whole compact set.
\end{proof}

In particular, on $Y=\NN_0$ and $Y=Y_b$ the spectrum lies on the
imaginary axis, yet for every fixed $z$ with $0<|\re z|\le b$ the
resolvent norms at $z+\ii T_j$ tend to infinity.

\subsection{Comparison with the theta kernel}\label{sec:theta}
Le Blanc's translation group acts on a quotient by the translates
of a theta kernel. We compare this construction with our null space
$\NN$. In the notation of \cite[Section~9.1]{LeBlanc}, we put
\[
 k(x)=\e^{x/2}\sum_{n\ge1}\exp(-\pi n^2\e^{2x}),\qquad
 k_0=k''-\tfrac14 k .
\]
For $\theta(u)=\sum_{n\in\mathbb Z}\exp(-\pi n^2u)$ we have
$2k(x)=\e^{x/2}(\theta(\e^{2x})-1)$. Substituting Poisson's formula
$\theta(u)=u^{-1/2}\theta(1/u)$ gives
\[
  k(x)-k(-x)=(\e^{-x/2}-\e^{x/2})/2 .
\]
The operator $\mathrm d^2/\mathrm dx^2-\tfrac14$ commutes with
reflection and kills both exponentials on the right, so $k_0$ is
even. To check the decay it suffices to consider $x\ge0$. With
$u_n=\pi n^2\e^{2x}$ the first two derivatives of each summand of
$k$ are bounded by $C\e^{x/2}(1+u_n^2)\e^{-u_n}$, as is the
summand itself. Summing and using
$\e^{-u_n/2}\le\e^{-\pi\e^{2x}/4}\e^{-\pi n^2/4}$ shows that
$k_0$ decreases faster than every exponential at both ends.
With $\Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2)$,
its bilateral Laplace transform is
\[
 \Xi(z)=\int_\R \e^{-zx}k_0(x)\dd x
     =\half(z^2-\tfrac14)\,\Gamma_{\R}(\half+z)\zeta(\half+z)
\]
as in \cite[(9.5)]{LeBlanc}. Here is a derivation with our sign
convention. We put $s=\half+z$ and first suppose that $\re s>1$.
Substituting $u=\pi n^2\e^{2x}$ in each summand gives
\[
  \int_\R \e^{zx}k(x)\dd x
  =\half\sum_{n\ge1}(\pi n^2)^{-s/2}\Gamma(s/2)
  =\half\Gamma_{\R}(s)\zeta(s).
\]
The integrals of the absolute values sum to
$\Gamma_{\R}(\re s)\zeta(\re s)/2$. At $+\infty$, $k$ and $k'$
decrease faster than every exponential. At $-\infty$ the reflection
formula and its derivative give $k,k'=O(\e^{-x/2})$. Thus two
integrations by parts give the factor $z^2-\tfrac14$ for $k_0$
with no boundary terms. Evenness of $k_0$ permits the change of
sign in the exponent. The identity extends to all $z$ by analytic
continuation, with the removable singularities filled in. In other
words, $\Xi(z)$ is the Riemann xi function evaluated at $\half+z$.

For $a>\half$ let
\[
 L_a=L^2(\R,2\cosh(2ax)\dd x),\qquad
 Q_a=L_a\big/\overline{\operatorname{span}}\{k_0(\cdot-t):t\in\R\}.
\]
By \cite[Theorem~9.2]{LeBlanc} this is the quotient on which
translations $h\mapsto h(\cdot-t)$ induce his group.

To compare the two kernels we apply the same differential operator
to $K$, putting $K_*=K''-\tfrac14 K$.
As $x\to+\infty$, the power series for $b$ at zero gives
$K(x)=\half\e^{-x/2}-\tfrac1{12}\e^{-3x/2}+O(\e^{-7x/2})$.
As $x\to-\infty$, $K(x)$ equals $\e^{x/2}$ up to a remainder
decreasing faster than every exponential, by \eqref{psiN}.
Both expansions can be differentiated twice. Hence
$K_*(x)=O(\e^{-3|x|/2})$.

\begin{proposition}\label{prop:theta}
In the Hilbert space $\HH$ we have
\[
    \NN=\{F\in\HH:F*K_*=0\}=\{F\in\HH:F*k_0=0\}.
\]
The pairing $(F,[h])\mapsto\int_\R F(x)h(x)\dd x$ induces a continuous
injection of $\NN$ into the dual $Q_a'$ with dense proper range,
intertwining $U_t$ with the transpose group.
\end{proposition}
\begin{proof}
For every $F$ satisfying \eqref{weightedL1} we put $H=F*K$.
For $x$ in a compact interval the bounds
$K^{(j)}(x-y)=O(\e^{-|y|/2})$ for $0\le j\le2$ justify differentiation
under the integral. Thus $F*K_*=H''-H/4$. If this vanishes, then
$H(x)=A\e^{x/2}+B\e^{-x/2}$. To determine $A$ and $B$ we observe that
\[
 \e^{-|x|/2}|K(x-y)|\le C\e^{-(|x|+|x-y|)/2}
                    \le C\e^{-|y|/2}.
\]
The left side tends to zero as $|x|\to\infty$ for each fixed $y$.
Multiplication by $|F(y)|$ gives an integrable majorant, so
$\e^{-|x|/2}H(x)\to0$ at both ends by dominated convergence. The
limit at $+\infty$ is $A$ and that at $-\infty$ is $B$, whence
$H=0$. Conversely $H=0$ gives $F*K_*=0$, proving the first equality
by \eqref{Nall}.

For $|\re z|<\half$, integration by parts and the duplication formula
for $\Gamma$ give
\[
 d_*(z):=\int_\R \e^{-zx}K_*(x)\dd x
    =(z^2-\tfrac14)\mathcal C(z) 
    =-2(2\sqrt\pi)^{z-1/2}\,\Gamma\bigl(\tfrac z2+\tfrac34\bigr)\,\Xi(z).
\]
Indeed the boundary terms vanish by the decay of $K,K'$. For
$s=\half+z$ we have $\mathcal C(z)=-\Gamma(s)\zeta(s)$ and
\[
 \frac{\Gamma(s)}{\Gamma_{\R}(s)}
  =2^{s-1}\pi^{(s-1)/2}\Gamma\bigl((s+1)/2\bigr),
\]
which accounts for the factor in the second line. Since $K_*$
decays at rate $3/2$, the identity between $d_*$ and the last
expression extends to $|\re z|<3/2$ by analytic continuation.
There $\re(z/2+3/4)>0$. The factor multiplying $\Xi$
is holomorphic and zero-free there, so $\Xi$ and $d_*$ have the same
zeroes with the same orders in this strip.

To pass from the equality of zeroes with multiplicity to equality
of the null spaces we use synthesis. For a related invariance
result for outer multipliers on a strip we refer to
\cite[Proposition~9.4]{LeBlanc}.
In $\HH$ the closed subspace of solutions of $F*k_0=0$ satisfies
Lemma~\ref{lem:resolvent} with $\varkappa=k_0$ and $b=\half$.
Indeed $\Xi(0)\ne0$ by the formula for $d_*$ and
$\mathcal C(0)=\int_\R K(x)\dd x>0$. Also $k_0$ has exponential
moments of all orders, so the vector convolution identity follows
by the same local Fubini estimate as in the proof of
Theorem~\ref{thm:closed}. The contour argument there shows that
the ranges of the principal coefficients
at $\beta$ consist of functions $\e^{\beta x}p(x)$ with
$\deg p<\operatorname{ord}_\beta\Xi$. The boundary exponents are
excluded by the norm. In the open strip $|\re\beta|<\half$ the
factor $\beta^2-\tfrac14$ is nonzero, so the order of $\Xi$ at
$\beta$ is precisely that of $\mathcal C$. It follows that each range
lies in $V$. Density of the resolvent range then gives inclusion in
$\overline V=\NN$.

For the converse, we change variables in the convolution and then
differentiate $j$ times with respect to the parameter $z$. The
exponential moments of $k_0$ justify this operation and give
\[
 \int_\R (x-y)^j\e^{\beta(x-y)} k_0(y)\dd y
     =\frac{\mathrm d^j}{\mathrm dz^j}
               \bigl(\e^{zx}\Xi(z)\bigr)\Bigr|_{z=\beta}.
\]
This vanishes for $j<\operatorname{ord}_\beta\Xi$, so convolution
with $k_0$ annihilates $V$ and by continuity its closure $\NN$.
This proves the second equality.

It remains to identify the map into the dual of the quotient.
Under the stated bilinear pairing, $Q_a'$ is the annihilator of
the translates of $k_0$ in the space
\[
            L^2\bigl(\R,(2\cosh(2ax))^{-1}\dd x\bigr).
\]
To see this, we write $w_a(x)=2\cosh(2ax)$. By the Riesz representation
theorem every functional on $L_a$ has the form
$h\mapsto\int_\R h\overline g\,w_a\dd x$ for $g\in L_a$. Setting
$F=\overline g\,w_a$ gives
$\int_\R |F|^2/w_a\dd x=\|g\|_{L_a}^2$, and the substitution is
reversible. Such a functional
descends to the quotient precisely when it kills every translate
of $k_0$. By evenness,
$\int_\R F(x)k_0(x-t)\dd x=(F*k_0)(t)$, so the annihilator is
again the space of solutions of $F*k_0=0$. The weight satisfies
\[
 \tfrac12\e^{-2a|x|}\le (2\cosh(2ax))^{-1}
                  \le\e^{-2a|x|}\le v(x)^2 .
\]
This gives a continuous injection $\iota_a:\NN\to Q_a'$. Let $S_t$ be
the translation induced on the quotient by $h\mapsto h(\cdot-t)$.
A change of variables gives
\[
 \langle S_t^\top \iota_a F,[h]\rangle
    =\int_\R F(x)h(x-t)\dd x 
    =\int_\R F(y+t)h(y)\dd y
     =\langle \iota_a U_tF,[h]\rangle .
\]
Thus $\iota_a$ intertwines the groups with the stated signs.

The logarithm of the square root of the reciprocal weight has
derivative $-a\tanh(2ax)$. As in \eqref{groupbound}, translations
on the larger space are therefore strongly continuous with norm
at most $\e^{a|t|}$. Applying Lemma~\ref{lem:resolvent} on the
annihilator with $b=a$ and any exponential moment of order greater
than $a$ shows that $V$ is dense there too. To see this, we put $s=\half+z$. The Euler product for $\re s>1$
and the classical zero-free line $\re s=1$ \cite{Titch} exclude
zeroes of $\Xi$ for $\re z\ge\half$ away from $z=\half$. At
$z=\half$ the factor $s-1$ cancels the simple pole of $\zeta$,
whose residue is one, giving $\Xi(\half)=\half$. Evenness excludes
zeroes on $\re z\le-\half$ as well. Hence every
principal coefficient still has range in $V$, while the preceding
differentiation formula puts $V$ in the annihilator. Density of the
resolvent range proves that $\iota_a$ has dense range.

Finally, for $t\ne0$ the spectral radius on $\NN$ is $\e^{|t|/2}$
by Theorem~\ref{thm:annulus}, whereas on $Q_a'$ it is $\e^{a|t|}$
by \cite[Theorem~14.3]{LeBlanc} and invariance of the spectrum
under transposition. The latter radius also follows directly from
the proof of Theorem~\ref{thm:annulus}. Indeed, $Q_a'$ contains
all the characters $x\mapsto\e^{\ii\gamma x}$, $\gamma\in Z$, and the
reciprocal weight is
comparable to $\e^{-2a|x|}$, so the same approximation argument
applies with $|\re\beta|<a$. If $\iota_a$ were surjective, the bounded
inverse theorem would make $\iota_a^{-1}$ continuous. The identity
$S_t^\top=\iota_a U_t\iota_a^{-1}$ would then force the two spectral radii to
coincide, contrary to $a>\half$. Thus the range is proper.
\end{proof}

\subsection{Absorption, energy measurements and the limit of sharp spectral lines}
\label{sec:absorption}

Each nontrivial zero $\rho=\sigma+\ii\gamma$ gives an eigenvalue
$\gamma-\ii\sigma$ of the Berry--Keating operator on $\NN$.
In the model below $\gamma$ is the centre of an energy distribution
and $\sigma$ is the rate of decay of the amplitude. All measured
energies are real. Absorption here means loss of probability from
the system. We shall distinguish this loss from the disappearance
of a spectral line in the response to convolution by $K$.

For a zero on the critical line, the same character has energy
$\gamma$ with certainty in the selfadjoint realisation of
Proposition~\ref{prop:null}. We shall obtain this sharp line as
a limit and estimate the effect of interference on the approach
to the limit.

\medskip
\noindent\emph{Loss of probability.}
We take $\hbar=1$ and use the dimensionless parameter $s$ of the
dilation group as time. In logarithmic coordinates the closed
realisation of the Berry--Keating operator and its forward evolution are
\[
 H_{\rm eff}=-\ii\bigl(\half I+G\bigr),\qquad
 \D(H_{\rm eff})=\D(G),\qquad
 T_s=\e^{-\ii sH_{\rm eff}}=\e^{-s/2}U_{-s}\quad(s\ge0).
\]
Here $U_{-s}F(x)=F(x-s)$. In this subsection we reserve $T_s$
for the evolution. Its generator is
$-\ii H_{\rm eff}=-\half I-G$, since $-G$ generates $U_{-s}$.
The estimate $\|U_{-s}\|\le\e^{s/2}$ in \eqref{groupbound} just
cancels the damping factor, so $(T_s)_{s\ge0}$ is a contraction
semigroup. Equivalently, $H_{\rm eff}$ is maximal dissipative.
Our sign convention is
$\im\iprod{H_{\rm eff}F}{F}=\re\iprod{-\ii H_{\rm eff}F}{F}\le0$.
Following Werner \cite[Section~II]{Werner}, we interpret
\[
                 \mathbb P_F(\tau>s)=\|T_sF\|_{\HH}^2
                 \qquad(\|F\|_{\HH}=1)
\]
as the probability that a system initially in the state $F$ remains
unabsorbed at time $s$, regardless of any change of state. We call
$\tau$ the \emph{absorption time} and $\mathbb E_F\tau$ the
\emph{mean lifetime}. Integrating the indicator of $0\le s<\tau$
first in $s$ and then in the probability space, or in the reverse
order, gives
\[
      \mathbb E_F\tau=\int_0^\infty \mathbb P_F(\tau>s)\dd s
             =\int_0^\infty\|T_sF\|_{\HH}^2\dd s .
\]
This use of Tonelli's theorem allows an infinite mean lifetime.

On $\NN$, and even on $\NN_0$, Theorem~\ref{thm:annulus} gives
$\|\e^{-bs}U_{-s}\|=\e^{(1/2-b)s}$ for $s>0$. Thus $\half$ is the
least damping coefficient $b$ for which these operators are
contractive.

The change of density in Section~\ref{sec:introBK} preserves this
damping. Indeed, writing $F(\log t)=w(t)=\sqrt t\,f(t)$, we obtain
at the level of differential expressions
\[
 t^{-1/2}(H_{\rm eff}F)(\log t)
     = H_{\mathrm{BK}}f(t)-\tfrac{\ii}{2}f(t).
\]
Transporting the norm along with the states leaves the survival
probabilities unchanged. Dropping the scalar term changes the
evolution. For example, on the critical line the factor
$\e^{-s/2}\e^{-\ii s\gamma}$ would become $\e^{-\ii s\gamma}$.

Although $\|T_s\|=1$ for every $s\ge0$, each fixed state is
eventually absorbed with probability one.

To prove this and locate the loss of probability, we recall that
$\HH=L^2(\R,v^2\dd x)$ with $v(x)=\sqrt{1+x^2}\,\e^{-|x|/2}$. We put
\[
 a(x)=1-2(\log v)'(x)
     =1+\operatorname{sgn}x-\frac{2x}{1+x^2}\quad(x\ne0),
 \qquad CF=\sqrt a\,F .
\]
Since $0<a\le2$ almost everywhere, $C:\NN\to\HH$ is bounded and
injective. A change of variables gives
\[
 \|T_sF\|_{\HH}^2=\int_\R |F(x)|^2\e^{-s}v(x+s)^2\dd x .
\]
For fixed $x$, we put $B_x(s)=\e^{-s}v(x+s)^2$. This function is
locally absolutely continuous, even across $x+s=0$, and satisfies
$B_x'(s)=-a(x+s)B_x(s)$ almost everywhere. It decreases from
$v(x)^2$ to zero. The integrable majorant $|F(x)|^2v(x)^2$ now
gives $T_sF\to0$ by dominated convergence.

To compute the loss up to time $s$, we integrate $-B_x'$ from $0$ to
$s$, multiply by $|F(x)|^2$ and integrate in $x$. Interchanging
the integrals by Tonelli's theorem leaves, at each time $u$, the
integral
\[
 \int_\R |F(x)|^2 a(x+u)B_x(u)\dd x
    =\int_\R a(y)|\e^{-u/2}F(y-u)|^2v(y)^2\dd y
    =\|CT_uF\|_{\HH}^2 .
\]
We have proved the balance law
\begin{equation}\label{loss}
 \|F\|_{\HH}^2-\|T_sF\|_{\HH}^2
       =\int_0^s\|CT_uF\|_{\HH}^2\dd u .
\end{equation}
For a unit vector $F$ the density of the absorption time at $u$ is
therefore $\|CT_uF\|_{\HH}^2$. It is strictly positive, since $T_u$
and $C$ are injective. Thus at any time $s>0$ the supremum of the
non-absorption probabilities is one and no state attains it.

The unitary map $\mathcal V:\HH\to L^2(\R)$, $\mathcal VF=vF$,
turns the evolution into transport through an absorbing medium,
\[
 (\mathcal VT_sF)(x)
   =\exp\Bigl(-\half\int_{x-s}^{x}a(y)\dd y\Bigr)
        (\mathcal VF)(x-s),\qquad s\ge0 .
\]
Indeed, the multiplier of $(\mathcal VF)(x-s)$ is
$\e^{-s/2}v(x)/v(x-s)$. Its logarithm is the integral of
$(\log v)'-\half=-a/2$ from $x-s$ to $x$.
The wave travels to the right at unit speed. At time $s$ the
probability density at $x$ is $|(\mathcal VT_sF)(x)|^2$ and the
local loss per unit time is $a(x)$ times this density. The rate
$a(x)$ equals $2|x|/(1+x^2)$ for $x<0$ and lies in $[1,2)$ for $x>0$.
On $M=\mathcal V\NN$ the effective Hamiltonian acts by
\[
 \mathcal V H_{\rm eff}\mathcal V^{-1}u
       =-\ii u'-\tfrac{\ii}{2}a u,\qquad
 \mathcal V\D(G)=M\cap H^1(\R).
\]
For the domain assertion, we write $u=vF$. Locally both $v$ and
$1/v$ are Lipschitz. Thus if either $u$ or $F$ is locally in
$H^1$, so is the other, and the weak product rule gives
\[
                       vF'=u'-(\log v)'u .
\]
As $(\log v)'$ is bounded and $u\in L^2(\R)$, we have $F'\in\HH$
if and only if $u'\in L^2(\R)$. Theorem~\ref{thm:closed} gives the
asserted domain, and substitution in $-\ii v(\half F+F')$ gives
the displayed operator. The transport law holds on the whole
ambient space. The zeta function enters through the choice of
the invariant subspace $\NN$.

\medskip
\noindent\emph{A unitary evolution on a larger space.}
To keep track of the probability that has left the system we use
the construction of Kiukas, Ruschhaupt, Schmidt and Werner
\cite[Appendix, Sections~A.1--A.3]{KRSW} for a contraction semigroup
tending strongly to zero. For the general theory of unitary dilations
we refer to \cite{SNFBK}. On $\widetilde{\HH}=L^2(\R,\mathrm du;\HH)$ we put
\[
 (\mathcal JF)(u)=
 \begin{cases}
 CT_uF,&u\ge0,\\
 0,&u<0,
 \end{cases}
 \qquad (W_s\Phi)(u)=\Phi(u+s)\quad(s\in\R).
\]
Letting $s\to\infty$ in \eqref{loss} we find
\[
 \|\mathcal JF\|_{\widetilde{\HH}}^2
       =\int_0^\infty\|CT_uF\|_{\HH}^2\dd u=\|F\|_{\HH}^2 .
\]
Thus $\mathcal J$ is an isometry. The variable $u$ represents the
time remaining until absorption. As time advances, the function
moves to the left at unit speed. The squared norm of its part on
$u<0$ at time $s\ge0$ is
$\int_0^s\|CT_uF\|_{\HH}^2\dd u$, the probability already absorbed
if $F$ has norm one.

We write $Q(B)$ for multiplication by $\mathbf1_B(u)$. For $u\ge0$
we have $(W_s\mathcal JF)(u)=CT_{u+s}F=CT_u(T_sF)$, whence
\[
 Q([0,\infty))W_s\mathcal J=\mathcal JT_s,\qquad
 \mathcal J^*W_s\mathcal J=T_s\qquad(s\ge0).
\]
Thus $W$ is a unitary dilation of the contraction semigroup $T$.
For the second identity we applied $\mathcal J^*$ to the first
and used $\mathcal J^*Q([0,\infty))=\mathcal J^*$.

In this construction $W_s=\e^{-\ii s\widetilde H}$ with
$\widetilde H=\ii\,\mathrm d/\mathrm du$ on $H^1(\R,\HH)$.
The unitary change of variables
$\Phi\mapsto(r\mapsto r^{-1/2}\Phi(-\log r))$ takes $\widetilde H$
to the usual selfadjoint Berry--Keating operator
$-\ii(r\,\mathrm d/\mathrm dr+\half I)$ on
$L^2((0,\infty),\mathrm dr;\HH)$. Indeed, if
$g(r)=r^{-1/2}\Phi(-\log r)$, then the image of $W_s\Phi$ is
$\e^{-s/2}g(\e^{-s}r)$. Differentiation at $s=0$ gives the
generator $-(r\,\mathrm d/\mathrm dr+\half I)$ of this group.
This identification holds irrespective of the arithmetic subspace.
The spectrum of $\widetilde H$ is purely absolutely continuous
and fills $\R$, so this idealised Hamiltonian has no lower energy bound.

\medskip
\noindent\emph{Two measurements.}
A normalised positive operator-valued measure (POVM) is a measure
with positive operator values, countably additive in matrix elements,
whose total mass is $I$. Compression of a spectral measure by an
isometry gives a POVM \cite[Chapters~7 and~9]{BLPY}. Conversely,
Naimark's dilation theorem asserts that every normalised POVM
arises in this way. For the mathematical theory of POVMs and a
proof of this theorem we refer to \cite[Chapter~15]{FA}.
Let $\widetilde E$ be the spectral measure of $\widetilde H$.
The time and energy POVMs on $\NN$ are
\[
 \mathsf F(B)=\mathcal J^*Q(B)\mathcal J,\qquad
 \mathsf M(A)=\mathcal J^*\widetilde E(A)\mathcal J
 \qquad(B\subseteq[0,\infty),\ A\subseteq\R\text{ Borel}).
\]
Both are normalised, since $Q([0,\infty))\mathcal J=\mathcal J$.
One may think of two experiments on identically prepared systems.
In one we record when absorption occurs. In the other we measure
the energy of the enlarged system in the state $\mathcal JF$.
For the first experiment, \eqref{loss} gives
$\iprod{\mathsf F([0,s])F}{F}=\|F\|_{\HH}^2-\|T_sF\|_{\HH}^2$.
For the second, integrating $\e^{-\ii sE}$ against $\widetilde E$
gives $W_s$. Polarising the first identity and compressing the
second, we obtain
\begin{equation}\label{povm}
 \mathsf F([0,s])=I-T_s^*T_s,\qquad
 \int_\R \e^{-\ii sE}\,\mathsf M(\mathrm dE)=T_s\qquad(s\ge0).
\end{equation}
The Fourier transform at negative times is obtained by taking
adjoints. We thus know the Fourier transform on the whole real
line of every finite measure $A\mapsto\iprod{\mathsf M(A)F}{F}$.
Uniqueness of the Fourier transform and polarisation determine
$\mathsf M$ uniquely.

For a unit vector $F$, the Fourier transform of its energy law at
$s\ge0$ is $\iprod{T_sF}{F}=\iprod{W_s\mathcal JF}{\mathcal JF}$.
Its squared modulus is the probability of finding the enlarged
system in its initial state at time $s$ \cite[Section~II]{BF}.
This \emph{return probability} and the \emph{non-absorption probability}
are both called survival probabilities in the literature.
If $\Pi_F$ denotes the orthogonal projection onto $\C F$, then
\[
 \|T_sF\|_{\HH}^2-|\iprod{T_sF}{F}|^2
       =\|(I-\Pi_F)T_sF\|_{\HH}^2 .
\]
The difference accounts for the part of the state that remains
in the system and is orthogonal to $F$. It vanishes for an
eigenstate. We shall exhibit two states with the same energy law,
and hence the same return probabilities, but different mean lifetimes.

\medskip
\noindent\emph{Lifetime and line width.}
For a nontrivial zero $\rho=\sigma+\ii\gamma$ let $F_\rho$ be a normalised
multiple of $x\mapsto\e^{(\rho-1/2)x}$. Then
\[
 H_{\rm eff}F_\rho=(\gamma-\ii\sigma)F_\rho,\qquad
 T_sF_\rho=\e^{-s\sigma}\e^{-\ii s\gamma}F_\rho .
\]
Thus $\gamma$ is the frequency of oscillation and $\sigma$ is the
decay rate of the amplitude. Squaring the amplitude gives
\[
       \mathbb P_\rho(\tau>s)=\e^{-2\sigma s},\qquad
       \mathbb E_\rho\tau=\frac1{2\sigma}.
\]
By \eqref{povm} the Fourier transform of the energy distribution
$\mu_\rho$ is $\e^{-\ii s\gamma-\sigma|s|}$ for $s\in\R$.
The two half-lines in the inversion integral contribute complex
conjugates, so the density is
\[
  \frac1\pi\re\int_0^\infty
        \e^{-(\sigma-\ii(E-\gamma))s}\dd s
    =\frac1\pi\re\frac{1}{\sigma-\ii(E-\gamma)} .
\]
Taking the real part gives the Lorentzian (Breit--Wigner) profile
\begin{equation}\label{lorentz}
 \mu_\rho(\mathrm dE)
   =\iprod{\mathsf M(\mathrm dE)F_\rho}{F_\rho}
   =\frac1\pi\frac{\sigma}{(E-\gamma)^2+\sigma^2}\dd E .
\end{equation}
The density falls to half its maximum at $\gamma\pm\sigma$. Its
full width at half maximum is therefore $2\sigma$, the reciprocal of
the mean lifetime in our units. For the relation between exact
exponential decay and this distribution we refer to Burgarth and Facchi
\cite[Section~III, (8)--(10)]{BF}.

On $\HH$ the same calculation works for every $0<\sigma<1$ and
$\gamma\in\R$. By Theorem~\ref{thm:closed} the eigenstates in $\NN$
correspond precisely to the nontrivial zeroes. A critical zero gives
a line of full width one. The value one reflects our choice of norm
and of the least damping compatible with contractivity. Below we
vary the norm and obtain narrower lines for the same characters.

\medskip
\noindent\emph{Opposite directions of propagation.}
The reflection $(RF)(x)=F(-x)$ is unitary on $\HH$ since $v$ is
even. It preserves $\NN$ by Proposition~\ref{prop:theta}, since
$k_0$ is even as well. Taking positive normalising constants, we have
\[
 RF_\rho=F_{1-\rho},\qquad RT_sR=\e^{-s/2}U_s\quad(s\ge0).
\]
Reflection reverses the direction of propagation and preserves the
damping factor. Both evolutions run forward in time. On $F_\rho$
the reflected evolution acts by $\e^{-s(1-\sigma)}\e^{\ii s\gamma}$,
so the centre of its line is $-\gamma$, the full width is
$2(1-\sigma)$ and the mean lifetime is $1/(2(1-\sigma))$.

The Riemann hypothesis is therefore equivalent to equality of the
two mean lifetimes for each eigenstate. This formulation is
independent of the common damping. Indeed, for any $d\ge\half$ the
two semigroups $\e^{-ds}U_{\mp s}$ give amplitude decay rates
$d+(\sigma-\half)$ and $d-(\sigma-\half)$, respectively. With the original damping
the equivalent condition is that every eigenstate have mean lifetime
one, or full width one. No simplicity assumption is needed.

\medskip
\noindent\emph{Almost sure absorption and infinite mean lifetime.}
Each normalised character in $\NN_0$ has non-absorption probability
$\e^{-s}$. Yet at any prescribed time $s>0$ this probability can
be arbitrarily close to one for a normalised finite sum of
characters, by Theorem~\ref{thm:annulus} and density. In fact some
unit vectors in $\NN_0$ have infinite mean lifetime.

To see this, we define $A_n:\NN_0\to L^2(\R_+;\NN_0)$ by
$(A_nF)(s)=\mathbf1_{[0,n]}(s)T_sF$ for $n\ge1$. For $0\le s\le n$
we have $T_n=T_{n-s}T_s$, so contractivity gives
$\|T_nF\|_{\HH}\le\|T_sF\|_{\HH}\le\|F\|_{\HH}$. Squaring and
integrating, we obtain
\[
 n\|T_nF\|_{\HH}^2\le\|A_nF\|^2
       =\int_0^n\|T_sF\|_{\HH}^2\dd s\le n\|F\|_{\HH}^2 .
\]
Taking suprema over unit vectors at both ends and using
$\|T_n|_{\NN_0}\|=1$ gives $\|A_n\|=\sqrt n$. The uniform
boundedness principle therefore gives a \emph{single} unit vector
$F$ with $\sup_n\|A_nF\|=\infty$. Letting $n\to\infty$ in the
integral, we find $\mathbb E_F\tau=\infty$, although $\tau$ is
finite almost surely.

For each fixed $n$, density and continuity of $A_n$ allow us to
choose a normalised finite sum $F_n$ with $\|A_nF_n\|>\sqrt n/2$.
Its mean lifetime exceeds $n/4$. It is nevertheless finite, since
each of the finitely many coefficients acquires a factor of
modulus $\e^{-s/2}$ under $T_s$, so $\|T_sF_n\|_{\HH}=O_n(\e^{-s/2})$.

\medskip
\noindent\emph{The energy density of an arbitrary state.}
For a unit vector $F\in\NN$ we put
$\mu_F(A)=\iprod{\mathsf M(A)F}{F}$. This measure has a real
analytic density, strictly positive at every real energy. More
precisely,
\begin{equation}\label{energyDensity}
  \frac{\mathrm d\mu_F}{\mathrm dE}(E)
     =\frac{1}{2\pi}\big\|C(H_{\rm eff}-EI)^{-1}F\big\|_{\HH}^2
     >0\qquad(E\in\R).
\end{equation}
Indeed, the unitary Fourier transform with kernel
$\e^{\ii Eu}/\sqrt{2\pi}$ takes
$\widetilde H=\ii\,\mathrm d/\mathrm du$ to multiplication by $E$.
Thus the energy density is the squared norm of the transform of
$\mathcal JF$. To compute it, we first multiply $\mathcal JF$ by
$\e^{-\varepsilon u}$ with $\varepsilon>0$. By the Laplace formula
for the resolvent the transform becomes
\[
  \frac{1}{\sqrt{2\pi}}\int_0^\infty
      \e^{(\ii E-\varepsilon)u}CT_uF\dd u
  =\frac{-\ii}{\sqrt{2\pi}}\,
      C\bigl(H_{\rm eff}-(E+\ii\varepsilon)I\bigr)^{-1}F .
\]
Here $C$ is bounded and the integral converges absolutely by
contractivity. The sign follows from
$(\varepsilon-\ii E)I+\ii H_{\rm eff}
=\ii(H_{\rm eff}-(E+\ii\varepsilon)I)$.

As $\varepsilon\downarrow0$, the damped functions converge to
$\mathcal JF$ in $L^2$ by dominated convergence. Plancherel's
theorem gives convergence of their transforms in
$L^2(\R,\mathrm dE;\HH)$. On the other hand, by
Theorem~\ref{thm:closed} the spectrum of $H_{\rm eff}$ consists
of the points $-\ii\rho$ and is disjoint from $\R$. The resolvent
on the right therefore converges uniformly on each compact real
interval. The two limits agree almost everywhere on each such
interval. We may thus use the resolvent formula as a representative
of the transform on the entire real line.

This representative is holomorphic near each real $E$. Taking the
inner product of its local power series with itself for real
increments gives a convergent real power series for the squared
norm. This proves real analyticity in \eqref{energyDensity}.
Strict positivity follows from injectivity of the resolvent and
of $C$.

The Lorentzian in \eqref{lorentz} has an infinite absolute first
moment. This holds for the energy distribution of every unit
vector $F\in\NN$ in this measurement. In fact, \eqref{povm} gives
$2\int_\R(1-\cos(sE))\,\mu_F(\mathrm dE)=2-2\re\iprod{T_sF}{F}$.
We split the constant $2$ as $(1+\|T_sF\|_{\HH}^2)+(1-\|T_sF\|_{\HH}^2)$
and apply \eqref{loss} to the last term. This gives
\[
  2\int_\R(1-\cos(sE))\,\mu_F(\mathrm dE)
    =\|F-T_sF\|_{\HH}^2+\int_0^s\|CT_uF\|_{\HH}^2\dd u .
\]
We now divide by $s>0$ and let $s\downarrow0$. By strong continuity and
boundedness of $C$, the average of $\|CT_uF\|_{\HH}^2$ over
$[0,s]$ tends to $\|CF\|_{\HH}^2$. The lower limit of the right
hand side is therefore at least $\|CF\|_{\HH}^2>0$. If
$\int_\R |E|\,\mu_F(\mathrm dE)<\infty$, the left hand side would
tend to zero by dominated convergence, since $1-\cos(sE)\le s|E|$.
Thus in \eqref{lorentz} the centre $\gamma$ and the width
$2\sigma$ are well defined even though neither a mean nor a
standard deviation exists. Also
$\mathcal J\NN\cap\D(\widetilde H)=\{0\}$, since membership in
$\D(\widetilde H)$ would give a finite second moment. Direct
compression of $\widetilde H$ would therefore have trivial domain.
The compression in \eqref{povm} acts on the unitary group.

\medskip
\noindent\emph{Removing the absorption.}
There is a different energy measurement on $\NN$ itself. To
separate the conservative part of the evolution from the loss,
we put
\[
   H_{\rm c}=H_{\rm eff}+\frac{\ii}{2}C^*C,\qquad
   \D(H_{\rm c})=\D(G).
\]
For $F\in\D(G)$, we differentiate the two sides of \eqref{loss} at
zero. We obtain
\[
  2\im\iprod{H_{\rm eff}F}{F}
    =\frac{\mathrm d}{\mathrm ds}\|T_sF\|_{\HH}^2\Bigr|_{s=0}
    =-\|CF\|_{\HH}^2 .
\]
Since $\iprod{C^*CF}{F}=\|CF\|_{\HH}^2$, the correction makes
$\iprod{H_{\rm c}F}{F}$ real. Polarisation now gives symmetry.

To see that the domain already gives selfadjointness, we recall that
$-\ii H_{\rm eff}$ generates a group for real times. The bounded
perturbation theorem applied in both time directions shows that
$-\ii H_{\rm c}$ also generates a group
\cite[Chapter~III, Theorem~1.3]{EN}. Each orbit $u(s)$ starting in
$\D(G)$ stays in this domain and satisfies
\[
 \frac{\mathrm d}{\mathrm ds}\|u(s)\|_{\HH}^2
       =2\im\iprod{H_{\rm c}u(s)}{u(s)}=0 .
\]
By density the group consists of isometries, and the inverse at
time $-s$ gives surjectivity. Stone's theorem yields selfadjointness
of $H_{\rm c}$. For compactness we put $R_j=(H_j-\ii I)^{-1}$ for
$j={\rm c},{\rm eff}$. The point $\ii$ belongs to both
resolvent sets by selfadjointness of $H_{\rm c}$ and the location of
the spectrum of $H_{\rm eff}$. The resolvent identity gives
\[
 R_{\rm c}=R_{\rm eff}-\tfrac{\ii}{2}R_{\rm c}C^*C R_{\rm eff} .
\]
Both terms on the right are compact by Theorem~\ref{thm:closed}.

In the description by transport, $H_{\rm c}$ is the compression of
the momentum operator to $M=\mathcal V\NN$. Indeed, if $P_M$ is
the orthogonal projection onto $M$, then
for $u,w\in M$ we have
\[
 \iprod{\mathcal V C^*C\mathcal V^{-1}u}{w}
      =\iprod{\sqrt a\,u}{\sqrt a\,w}=\iprod{au}{w}.
\]
Thus $\mathcal V C^*C\mathcal V^{-1}u=P_M(au)$ for $u\in M$.
Projecting the formula for $\mathcal V H_{\rm eff}\mathcal V^{-1}$
onto $M$ therefore gives
\[
 \mathcal V H_{\rm c}\mathcal V^{-1}u=P_M(-\ii u'),
 \qquad u\in M\cap H^1(\R).
\]

In the eigenstate $F_\rho$, the expectation of $H_{\rm c}$ is
$\re\iprod{H_{\rm eff}F_\rho}{F_\rho}=\gamma$. The energy law
\eqref{lorentz}, on the other hand, comes from measuring
$\widetilde H$ in $\mathcal JF_\rho$. The comparison of energy
moments in \cite[Appendix~A.3, (A.13)--(A.15)]{KRSW} assumes
that the absorbing term vanishes on the initial state. Here this
would require $CF=0$, which excludes every nonzero state.

\medskip
\noindent\emph{The relation with absorption lines.}
In spectroscopy an absorption line is a deficit in the intensity
of a transmitted beam relative to a reference spectrum. For the
formation and width of such lines we refer to Corney
\cite[Chapters~8 and~10]{Corney}. To see what disappears in the
convolution response, we put $\varphi_\gamma(x)=\e^{\ii\gamma x}$
for real $\gamma$. By \eqref{nullconv},
\[
  (\varphi_\gamma*K)(x)=c(\gamma)\varphi_\gamma(x),\qquad
  c(\gamma)=-\Gamma(\half+\ii\gamma)\zeta(\half+\ii\gamma).
\]
Thus a pure oscillation at any $\gamma\in Z$ gives zero response
at every translate of the kernel. These are precisely the characters
we retain as states in $\NN_0$. On unweighted $L^2(\R)$ none of
these characters belongs to the space. In fact, if $f*K=0$ in
this space, then $c\,\widehat f=0$ almost everywhere. The real
zeroes of $c$ are isolated, so $\widehat f=0$ almost everywhere
and $f=0$. The adjoint has multiplier $\overline c$ and hence
also has trivial kernel. As this kernel is the orthogonal
complement of the range, convolution by $K$ has dense range.

For a system prepared in the character $\varphi_\gamma$, $\gamma\in Z$,
the energy density in \eqref{lorentz} peaks at the very ordinate
where the convolution response vanishes. Even for a superposition
the density is strictly positive there, by \eqref{energyDensity}.
To predict a dip in transmitted intensity one would also have to
specify an incident beam, its interaction with the system and a
reference measurement.

Connes's interpretation of the critical zeroes as missing spectral
lines has a related algebraic origin. In his weighted construction
one divides a space of functions on the id\`ele classes by the
closed range of a summation map. The quotient records what is
missing from the range. After integration of the scaling action
against a test function, the critical-line ordinates for the
trivial character enter the trace on the quotient with a plus sign,
with multiplicities limited by the weight. To compute the trace
on the range formally, one subtracts the contribution of the
quotient from that of the ambient space. This accounts for the
minus sign of the zeroes in
\cite[Section~III, Theorem~1, Corollary~2 and (32)--(34)]{Connes}.
The probability in \eqref{lorentz} involves no subtraction of traces.

There is also a quantitative comparison. We write $\delta_\gamma$ for
unit mass at $\gamma$ and put
\[
 P_\lambda(\mathrm dE)=\frac{\lambda}{\pi(E^2+\lambda^2)}\dd E\quad(\lambda>0),
 \qquad P_0=\delta_0 .
\]
The harmonic measure of $\sigma+\ii\gamma$ on the vertical line
$\re z=d$, parametrised by $E=\im z$, is
$\delta_\gamma*P_{|\sigma-d|}$. In other words, averaging bounded
continuous boundary data against this measure gives the value of
their bounded harmonic extension at $\sigma+\ii\gamma$
\cite[Chapter~7, Theorems~7.3 and~7.5]{ABR}. At a point of the line
one simply evaluates the data there.

In the function-field analysis of \cite[Section~VIII, Lemma~3]{Connes}
the harmonic measure is taken relative to the critical line.
In our notation the point is $\rho-\half$ and the boundary is
the imaginary axis. Thus, before accounting for periodicity in
that setting, the profile of a single zero is
$\delta_\gamma*P_\delta$, where $\delta=|\sigma-\half|$. This gives
a sharp line at a critical zero and explains the interpretation
of a zero off the line as a resonance.

In \eqref{lorentz} the point is $\rho$ itself and the boundary is
again the imaginary axis. Since
$\widehat P_\lambda(s)=\e^{-\lambda|s|}$, we have
$P_\lambda*P_\kappa=P_{\lambda+\kappa}$ for $\lambda,\kappa\ge0$.
Indeed, convolution multiplies the two Fourier transforms and
hence adds their decay rates. Now $\mu_\rho=\delta_\gamma*P_\sigma$,
and either $\sigma=\half+\delta$ or $\half=\sigma+\delta$.
Consequently
\[
 \begin{aligned}
   \mu_\rho&=(\delta_\gamma*P_{1/2})*P_\delta
       &&\text{if }\sigma\ge\half,\\
   \delta_\gamma*P_{1/2}&=\mu_\rho*P_\delta
       &&\text{if }\sigma<\half .
 \end{aligned}
\]
Thus at a critical zero the harmonic measure relative to the critical
line is a point mass, whereas the energy law has full width one.

One can also make the comparison using just the forward evolution.
The functional equation and conjugation pair $\rho$ with
$1-\overline\rho$ at the same ordinate $\gamma$. The two
corresponding states, prepared separately, give lines with the
same centre and full widths $2\sigma$ and $2(1-\sigma)$. In
increasing order these widths are $\Gamma_-=1-2\delta$ and
$\Gamma_+=1+2\delta$. The harmonic measure relative to the critical
line is the same for both zeroes. Its full width is
\[
           2\delta=\tfrac12(\Gamma_+-\Gamma_-),
\]
where we assign width zero to a point mass. On the critical line
the two zeroes coincide. This comparison concerns individual
profiles and does not identify the energy observable with a trace
formula.

\medskip
\noindent\emph{The limit of sharp spectral lines.}
For a critical zero, a longer lifetime would give a narrower line.
Theorem~\ref{thm:annulus} prevents us from reducing the damping below
$\half$ while retaining contractivity on $\NN_0$. We therefore
vary the norm together with the damping. We use the idea of
Corollary~\ref{cor:othernorm}, now rescaling the original weight
so that the family starts at $\NN_0$.

For $0<b\le\half$ we put
\[
 v_b(x)^2=\frac b3\,v(2bx)^2
    =\frac b3(1+4b^2x^2)\e^{-2b|x|},\qquad
 \iprod{f}{g}_b=\int_\R f(x)\overline{g(x)}v_b(x)^2\dd x .
\]
Let $\NN_{0,b}$ be the closure of the span of the characters
$\varphi_\gamma$, $\gamma\in Z$, in this norm $\|\cdot\|_b$.
All characters have norm one. Indeed, substituting $y=2bx$ gives
\[
  \int_\R v_b(x)^2\dd x=\frac16\int_\R(1+y^2)\e^{-|y|}\dd y
           =\frac{2(1+2!)}6=1.
\]
At $b=\half$ we have $v_{1/2}^2=v^2/6$, so we recover the original
norm on $\NN_0$ up to a constant. As $b$ decreases the integral
averages over a larger range of logarithmic scales.

On $\NN_{0,b}$ we take $T_s^{(b)}=\e^{-bs}U_{-s}$ for $s\ge0$.
The bound $|(\log v_b)'|\le b$ gives
$\|U_s\|\le\e^{b|s|}$, and strong continuity follows by density
from the character span. In fact $b$ is again the least damping
coefficient giving a contraction semigroup. To see the lower bound,
we fix $0<r<b$ and set $f(x)=\e^{-rx}$. The proof of \eqref{cluster}
applies in $L^2(\R,v_b^2\dd x)$. Indeed, for $r<r'<b$ the bound
used there for the holomorphic functions on $|\re z|<r'$ is now
$\|\e^{r'|\cdot|}\|_b$, which is finite. We thus have
$u_j\in\NN_{0,b}$ with $\varepsilon_j=\|u_j-M_j f\|_b\to0$, where
$M_j f(x)=\e^{\ii T_jx}f(x)$. The functions $M_j f$ have norm
$\|f\|_b$ and translation by $-s$ multiplies them by
$\e^{rs-\ii sT_j}$. Hence, for fixed $s\ge0$,
\[
 \big|\,\|U_{-s}u_j\|_b-\e^{rs}\|f\|_b\,\big|
     \le\|U_{-s}(u_j-M_j f)\|_b\le\e^{bs}\varepsilon_j .
\]
Since $\|u_j\|_b\to\|f\|_b>0$, the ratios
$\|U_{-s}u_j\|_b/\|u_j\|_b$ tend to $\e^{rs}$. Letting $r\uparrow b$
gives $\|U_{-s}|_{\NN_{0,b}}\|=\e^{bs}$.

The calculation of \eqref{loss} gives the loss rate
\[
 a_b(x)=2b-2(\log v_b)'(x)=2b\,a(2bx)
 \quad\text{almost everywhere}.
\]
In fact $\e^{-2bs}v_b(x+s)^2$ decreases to zero at each fixed $x$,
since its logarithmic derivative is $-a_b(x+s)$ almost everywhere
and the polynomial factor is dominated by the exponential as
$s\to\infty$. Dominated convergence again gives strong convergence
of $T_s^{(b)}$ to zero.
Using $C_b f=\sqrt{a_b}\,f$ in the construction of $\mathcal J$
we obtain the absorption time and energy measurements on $\NN_{0,b}$.
By \eqref{povm} these agree at $b=\half$ with the original ones
on states in $\NN_0$, after normalisation. We write $\mathsf M_b$
for the energy POVM. For a single character,
\[
 T_s^{(b)}\varphi_\gamma=\e^{-bs-\ii s\gamma}\varphi_\gamma,
 \qquad
 \iprod{\mathsf M_b(\mathrm dE)\varphi_\gamma}{\varphi_\gamma}_b
     =(\delta_\gamma*P_b)(\mathrm dE).
\]
Its mean lifetime is $1/(2b)$ and its full width at half maximum
is $2b$ (Figure~\ref{fig:width}).

The density and moment conclusions for general states persist
throughout this family. Indeed, $C_b$ is injective and the
translation generator has spectrum $\ii Z$. For $b=\half$ this
was proved in Section~\ref{sec:annulus}. For $b<\half$ we spell
out why the polynomial factor in $v_b^2$ causes no difficulty.
We choose $b<a'<\half$. The kernel satisfies
$\int_\R |K(t)|\e^{a'|t|}\dd t<\infty$, and we have just proved
the group bound with exponent $b$. Thus $\int_\R K(t)U_{-t}\dd t$
defines a bounded operator. It vanishes on each $\varphi_\gamma$ by
\eqref{nullconv}, hence on their closed span. As in the proof of
Corollary~\ref{cor:othernorm}, Lemma~\ref{lem:resolvent} gives a
meromorphic resolvent. On $\varphi_\gamma$ it acts by the scalar
$(z-\ii\gamma)^{-1}$. A principal Laurent coefficient that vanishes
on every character vanishes by density, so the poles are exactly
the points of $\ii Z$. The effective Hamiltonian $-\ii(bI+G_b)$,
where $G_b$ is this translation generator, therefore has spectrum
$Z-\ii b$. This is disjoint from $\R$, as required in the argument
for \eqref{energyDensity}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,
   broad/.style={black,densely dashed,line width=.85pt},
   narrow/.style={blue!55!teal!85!black,line width=1.1pt},
   axis/.style={black!75,line width=.4pt}]
\begin{scope}[x=.425cm,y=2.65cm]
 \node at (6,1.18) {Non-absorption probability};
 \draw[axis] (0,1.04) -- (0,0) -- (12.3,0);
 \foreach \z in {0,3,6,9,12}
   \draw[axis] (\z,0) -- ++(0,-2pt) node[below] {$\z$};
 \foreach \z/\lab in {0/0,.5/0.5,1/1}
   \draw[axis] (0,\z) -- ++(-2pt,0) node[left] {$\lab$};
 \draw[broad] plot[domain=0:12,samples=75] (\x,{exp(-.5*\x)});
 \draw[narrow] plot[domain=0:12,samples=75] (\x,{exp(-.25*\x)});
 \node[below=14pt] at (6,0) {Time $s$};
\end{scope}
\begin{scope}[xshift=9.35cm]
\begin{scope}[x=3.4cm,y=1cm]
 \node at (0,3.127) {Energy density};
 \draw[axis] (-.75,2.756) -- (-.75,0) -- (.78,0);
 \foreach \z/\lab in {-.5/-0.5,-.25/-0.25,0/0,.25/0.25,.5/0.5}
   \draw[axis] (\z,0) -- ++(0,-2pt) node[below] {$\lab$};
 \foreach \z in {0,1,2}
   \draw[axis] (-.75,\z) -- ++(-2pt,0) node[left] {$\z$};
 \draw[broad] plot[domain=-.75:.75,samples=121] (\x,{.25/(pi*(\x*\x+.0625))});
 \draw[narrow] plot[domain=-.75:.75,samples=121] (\x,{.125/(pi*(\x*\x+.015625))});
 \node[below=14pt] at (0,0) {Energy offset $E-\gamma$};
\end{scope}
\end{scope}
\end{tikzpicture}
\caption{A single character at $b=1/4$ (dashed) and $b=1/8$
(solid). Halving $b$ doubles the mean lifetime and halves the full
width at half maximum. Each energy density integrates to one on $\R$.}
\label{fig:width}
\end{figure}

\medskip
\noindent\emph{Two states with the same energy distribution.}
For a superposition we must take account of the inner products
between distinct characters. Substitution of $y=2bx$ gives
\begin{equation}\label{overlap}
 \iprod{\varphi_\gamma}{\varphi_\eta}_b
    =h\Bigl(\frac{\eta-\gamma}{2b}\Bigr),\qquad
 h(t)=\frac16\int_\R \e^{-\ii ty}(1+y^2)\e^{-|y|}\dd y
     =\frac{(1-t^2)(3-t^2)}{3(1+t^2)^3}.
\end{equation}
For the last equality, the integral without the factor $1+y^2$
is $2\re\int_0^\infty \e^{-(1+\ii t)y}\dd y=2/(1+t^2)$.
The extra factor $y^2$ is supplied by differentiating twice in
$t$ and changing sign. This is justified by integrability of
$(1+y^2)\e^{-|y|}$ and gives
\[
 6h(t)=\frac{2}{1+t^2}+\frac{4}{(1+t^2)^2}
                         -\frac{16t^2}{(1+t^2)^3}.
\]

Let $\gamma<\eta$ be two ordinates in $Z$ such that
$0<\Delta:=\eta-\gamma<2b$. They exist by the clustering argument
in the proof of Theorem~\ref{thm:annulus}. We put $t=\Delta/(2b)$
and $g=h(t)$, so $0<g<1$. The sum and difference give unit vectors
\[
 f_\pm=\frac{\varphi_\gamma\pm\varphi_\eta}{\sqrt{2(1\pm g)}} .
\]
The two coefficients in the return amplitude contain the same
factor. Indeed,
\[
 \iprod{\varphi_\gamma}{\varphi_\gamma\pm\varphi_\eta}_b
  =\iprod{\pm\varphi_\eta}{\varphi_\gamma\pm\varphi_\eta}_b=1\pm g .
\]
Cancelling this factor against the normalisation gives
\[
 \iprod{T_s^{(b)} f_\pm}{f_\pm}_b
   =\half\e^{-bs}(\e^{-\ii s\gamma}+\e^{-\ii s\eta})\qquad(s\ge0).
\]
By \eqref{povm} the two energy laws coincide. Each is the equal
mixture of the lines centred at $\gamma$ and $\eta$. Taking squared
norms instead gives the non-absorption probabilities
\[
 \|T_s^{(b)} f_\pm\|_b^2
       =\e^{-2bs}\frac{1\pm g\cos(\Delta s)}{1\pm g}.
\]
Thus the energy law does not determine the law of $\tau$.
Subtracting the probability for $f_+$ from that for $f_-$ gives
$2g\e^{-2bs}(1-\cos(\Delta s))/(1-g^2)$, strictly positive unless
$\Delta s$ is a multiple of $2\pi$. To integrate the oscillating
term we use
\[
 \int_0^\infty\e^{-2bs}\e^{\ii\Delta s}\dd s
       =\frac1{2b-\ii\Delta}=\frac1{2b}\frac{1+\ii t}{1+t^2}.
\]
Taking the real part we obtain
\[
 \mathbb E_{f_\pm}\tau
 =\int_0^\infty\|T_s^{(b)}f_\pm\|_b^2\dd s
 =\frac1{2b}\,\frac{1\pm g/(1+t^2)}{1\pm g}.
\]
Compared with a single character, $f_+$ has a shorter mean lifetime
and $f_-$ a longer one. To find the limiting values in units of
$1/(2b)$, the plus sign allows direct substitution of $t=0$ and
gives $1$. For the minus sign both numerator and denominator vanish.
By \eqref{overlap},
\[
 1-g=\tfrac{13}3t^2+O(t^4),\qquad
 1-\frac{g}{1+t^2}=\frac{1-g+t^2}{1+t^2}
                   =\tfrac{16}3t^2+O(t^4).
\]
The ratio therefore tends to $16/13$ as $t\downarrow0$.

At $s=\pi/\Delta$ the phases in the return amplitude are opposite,
so both return probabilities vanish. The ratio of
the non-absorption probabilities (minus to plus) is
$((1+g)/(1-g))^2$. For fixed $b$, including $b=\half$, this ratio
becomes arbitrarily large as $\Delta\downarrow0$, although both
probabilities tend to zero. Indeed, even the larger one is
$O(t^{-2}\e^{-\pi/t})$. To illustrate the size of the effect,
we choose $0<t_*<1$ with $h(t_*)=\half$, possible since $h(1)=0$.
Taking any gap $\Delta<t_*$ and $b=\Delta/(2t_*)$ gives $g=\half$.
The ratio is then nine at $s=\pi/\Delta$, by which time absorption
is almost certain. The absolute difference is much larger at $s=1/b$.
The table gives the mean lifetimes in units of $1/(2b)$ and the two
non-absorption probabilities for $t_*\approx0.4056$.
\[
  \renewcommand{\arraystretch}{1.12}
  \begin{array}{c@{\qquad}ccc}
     f & 2b\,\mathbb E_f\tau
     & \mathbb P_f(\tau>1/b) & \mathbb P_f(\tau>\pi/\Delta)\\[1pt]
     \hline
    f_+ & 0.953 & 0.121 & 0.00014\\
    f_- & 1.141 & 0.177 & 0.00130
  \end{array}
\]

\medskip
\noindent\emph{Phase and direction of propagation.}
A change of relative phase shows why the restriction to eigenstates
matters in the comparison of the two directions. For $0<\Delta<2b$
we take $f=(\varphi_\gamma+\ii\varphi_\eta)/\sqrt2$, a unit vector
since $g$ is real. Under $\e^{-bs}U_{\mp s}$ the relative coefficient
becomes $\ii\e^{\mp\ii\Delta s}$, with real part $\pm\sin(\Delta s)$.
Expanding the squared norm now gives a sine in place of the cosine.
To integrate it we take the imaginary part of the integral computed
above. For propagation to the right (upper sign) and to the left
(lower sign) we obtain
\[
 \|\e^{-bs}U_{\mp s}f\|_b^2=\e^{-2bs}\bigl(1\pm g\sin(\Delta s)\bigr),
 \quad
 \int_0^\infty\|\e^{-bs}U_{\mp s}f\|_b^2\dd s
       =\frac{1}{2b}\Bigl(1\pm\frac{gt}{1+t^2}\Bigr).
\]
Interference alone can therefore produce different mean lifetimes
in the two directions even when both zeroes lie on the critical line.

\medskip
\noindent\emph{Interference and the sharp-line limit.}
We now fix a finite sum and let $b\downarrow0$. The mean square
norm of \eqref{bohrnorm} emerges in the limit, as in the theory
of almost periodic functions \cite[Chapter~II]{Bes}. To estimate
the effect of interference, we compare the measured energy law
with the mixture obtained by broadening each limiting line
separately. We use $\|\nu\|_{\rm TV}=|\nu|(\R)$ for the total
variation of a finite complex measure.

\begin{proposition}\label{prop:sharp}
Let $S\subseteq Z$ be finite and let
$f=\sum_{\gamma\in S}\alpha_\gamma\varphi_\gamma$ be nonzero. We put
\[
 q=\sum_{\gamma\in S}\alpha_\gamma\chi_\gamma\in\K_1,\qquad
 f_b=f/\|f\|_b,\qquad
 p_\gamma=\frac{|\alpha_\gamma|^2}{\sum_{\eta\in S}|\alpha_\eta|^2}.
\]
As $b\downarrow0$ we have
\[
 \|f\|_b^2=\|q\|_M^2+O_f(b^2),\qquad
 \|T_s^{(b)}f_b\|_b^2=\e^{-2bs}\bigl(1+O_f(b^2)\bigr)
\]
uniformly for $s\ge0$. We define the probability measures
\[
 \mu_{b,f}(A)=\iprod{\mathsf M_b(A)f_b}{f_b}_b,\qquad
 \mu_{0,f}=\sum_{\gamma\in S}p_\gamma\delta_\gamma .
\]
Then
\begin{equation}\label{tvSharp}
 \|\mu_{b,f}-P_b*\mu_{0,f}\|_{\rm TV}
       =O_f\bigl(b^2\log(1/b)\bigr),\qquad
 \mu_{b,f}\Longrightarrow\mu_{0,f}\quad\text{weakly}.
\end{equation}
The limit is the spectral measure of $D|_{\K_1}$ in the state
$q/\|q\|_M$. The order of the total variation estimate is sharp
already for a fixed sum of two characters. Convergence in this
estimate is not uniform over all such sums.
\end{proposition}
\begin{proof}
\emph{The two norm estimates.}
The diagonal entries in \eqref{overlap} are one. For a fixed gap
$\Delta=|\eta-\gamma|>0$ the off-diagonal entry satisfies
\[
 g_{\gamma\eta}:=\iprod{\varphi_\gamma}{\varphi_\eta}_b
   =h\Bigl(\frac{\Delta}{2b}\Bigr)
   \sim\frac{4b^2}{3\Delta^2}\qquad(b\downarrow0).
\]
Translation by $-s$ multiplies $\alpha_\gamma$ by
$\e^{-\ii s\gamma}$. Expanding the squared norm gives
\[
 \|U_{-s}f\|_b^2
   =\sum_{\gamma\in S}|\alpha_\gamma|^2
    +\sum_{\substack{\gamma,\eta\in S\\\gamma\ne\eta}}
       \alpha_\gamma\overline{\alpha_\eta}
       \e^{\ii s(\eta-\gamma)}g_{\gamma\eta}.
\]
The second sum is $O_f(b^2)$ uniformly in $s$, since the set of
gaps is finite and the phases have modulus one. Taking $s=0$ gives
the first norm estimate by \eqref{bohrnorm}. The diagonal sum is
strictly positive. Dividing by $\|f\|_b^2$ and multiplying by
$\e^{-2bs}$ therefore gives the second estimate.

\emph{The off-diagonal measures.}
For each pair consider the complex measure
$\nu_{\gamma\eta}(A)=
 \iprod{\mathsf M_b(A)\varphi_\gamma}{\varphi_\eta}_b$,
suppressing $b$ in the notation. We know that
$\nu_{\gamma\gamma}=\delta_\gamma*P_b$. With
$\widehat\nu(s)=\int_\R\e^{-\ii sE}\nu(\mathrm dE)$,
we have $\widehat\nu_{\gamma\eta}(s)=
\iprod{T_s^{(b)}\varphi_\gamma}{\varphi_\eta}_b$ for $s\ge0$
by \eqref{povm}. For $s<0$ the operator in the first slot is
$(T_{-s}^{(b)})^*$, so the inner product becomes
$\iprod{\varphi_\gamma}{T_{-s}^{(b)}\varphi_\eta}_b$. This is
why different frequencies occur on the two half-lines. For
$\gamma\ne\eta$ we obtain
\[
 \widehat\nu_{\gamma\eta}(s)
   =g_{\gamma\eta}\e^{-b|s|}
     \begin{cases}
       \e^{-\ii s\gamma}, & s\ge0,\\
       \e^{-\ii s\eta}, & s<0 .
     \end{cases}
\]
This transform is integrable. In Fourier inversion the integrals
over the positive and negative half-lines, after the substitution
$s\mapsto-s$ in the second, have respective integrands
$\e^{-(b-\ii(E-\gamma))s}$ and $\e^{-(b+\ii(E-\eta))s}$ apart
from the common factor. Integrating gives
\begin{equation}\label{crossDensity}
 \frac{\mathrm d\nu_{\gamma\eta}}{\mathrm dE}(E)
   =\frac{g_{\gamma\eta}}{2\pi}
     \Bigl(\frac{1}{b-\ii(E-\gamma)}
                  +\frac{1}{b+\ii(E-\eta)}\Bigr).
\end{equation}
It is important to combine the fractions before integrating their
absolute value. The modulus of the sum in parentheses is
\[
 \frac{\sqrt{4b^2+\Delta^2}}
 {\sqrt{b^2+(E-\gamma)^2}\sqrt{b^2+(E-\eta)^2}} .
\]
On $|E-\gamma|\le\Delta/2$ the second factor in the denominator
is at least $\Delta/2$. For $b\le\Delta/2$ the numerator is at
most $\sqrt2\,\Delta$. Up to a constant the integral over this
interval is therefore bounded by
\[
 \int_0^{\Delta/2}\frac{\dd x}{\sqrt{b^2+x^2}}
       =\operatorname{arsinh}\Bigl(\frac{\Delta}{2b}\Bigr)
       =O_\Delta(\log(1/b)).
\]
The same estimate holds near $\eta$. On either remaining half-line
we write $u$ for the distance to the nearer centre. Both distances
are at least $u$, so the integral there is at most
$\sqrt2\,\Delta\int_{\Delta/2}^\infty u^{-2}\dd u=2\sqrt2$.
Restoring the factor $|g_{\gamma\eta}|/(2\pi)$ proves
$\|\nu_{\gamma\eta}\|_{\rm TV}=O_\Delta(b^2\log(1/b))$.

\emph{Convergence of the energy laws.}
In the expansion
\[
 \mu_{b,f}=\frac1{\|f\|_b^2}
       \sum_{\gamma,\eta\in S}
          \alpha_\gamma\overline{\alpha_\eta}\,\nu_{\gamma\eta},
\]
the diagonal part is
$(\|q\|_M^2/\|f\|_b^2)\,P_b*\mu_{0,f}$. The prefactor is
$1+O_f(b^2)$. Since $P_b*\mu_{0,f}$ has mass one, replacing this
prefactor by one costs $O_f(b^2)$ in total variation. The finitely
many off-diagonal terms cost $O_f(b^2\log(1/b))$ in all, which
proves the first assertion of \eqref{tvSharp}.

For a bounded continuous test function $\psi$, we have
\[
  \int_\R\psi(E)\,(\delta_\gamma*P_b)(\mathrm dE)
     =\int_\R\psi(\gamma+bu)\frac{\dd u}{\pi(1+u^2)}
     \longrightarrow\psi(\gamma)
\]
by dominated convergence. We multiply by $p_\gamma$ and sum. Replacing
the mixture by $\mu_{b,f}$ changes the integral by at most
$\|\psi\|_\infty\|\mu_{b,f}-P_b*\mu_{0,f}\|_{\rm TV}$, which tends
to zero. This proves weak convergence. By
Proposition~\ref{prop:null}\,(2)--(3), the $\chi_\gamma$, $\gamma\in Z$, form an
orthonormal eigenbasis of $D|_{\K_1}$. The squared coefficients
of $q/\|q\|_M$ in this basis are exactly the $p_\gamma$.

\emph{Sharpness and dependence on the gap.}
We take $\gamma<\eta$, $\Delta=\eta-\gamma$ and
$f=\varphi_\gamma+\ii\varphi_\eta$. Since $g_{\gamma\eta}$ is
real, $\|f\|_b^2=2$. The diagonal terms already give the desired
mixture, and $\nu_{\eta\gamma}=\overline{\nu_{\gamma\eta}}$ by
selfadjointness of the effects $\mathsf M_b(A)$. Thus
\[
 \mu_{b,f}-P_b*\mu_{0,f}
    =\tfrac12(-\ii\nu_{\gamma\eta}+\ii\overline{\nu_{\gamma\eta}})
    =\im\nu_{\gamma\eta}.
\]
We put $d=\Delta/2$,
$x=E-(\gamma+\eta)/2$ and $r=\sqrt{d^2+b^2}$. By \eqref{crossDensity}
the density of this signed measure is
\[
 \frac{g_{\gamma\eta}}{2\pi}
 \Bigl(\frac{x+d}{b^2+(x+d)^2}-\frac{x-d}{b^2+(x-d)^2}\Bigr)
 =\frac{g_{\gamma\eta}}{4\pi}\frac{\mathrm d}{\mathrm dx}
       \log\frac{b^2+(x+d)^2}{b^2+(x-d)^2}.
\]
The numerator of the difference in parentheses, over a common
denominator, is $2d(r^2-x^2)$. The density thus has one sign
inside $(-r,r)$ and the opposite sign outside. Since the total
mass is zero, the variation is twice the absolute value of the
mass on $(-r,r)$. The logarithm is odd, and at $x=r$ we have
$b^2+(r\pm d)^2=2r(r\pm d)$. Evaluating at the two endpoints
and using $(r+d)(r-d)=b^2$ gives
\[
 \|\mu_{b,f}-P_b*\mu_{0,f}\|_{\rm TV}
   =\frac{|g_{\gamma\eta}|}{\pi}\log\frac{r+d}{r-d}
   =\frac{2|g_{\gamma\eta}|}{\pi}
        \operatorname{arsinh}\Bigl(\frac{\Delta}{2b}\Bigr).
\]
In the last step we used
$\log((r+d)/(r-d))=2\log((r+d)/b)=2\operatorname{arsinh}(d/b)$.
For fixed $d>0$ we have
$\operatorname{arsinh}(d/b)=\log(1/b)+O_d(1)$. Inserting the asymptotic for $g_{\gamma\eta}$
gives $8b^2\log(1/b)/(3\pi\Delta^2)$ as the leading term. For
$\varphi_\gamma\pm\varphi_\eta$ the error is zero by the preceding
calculation of the energy laws. Indeed, the cancellation of
$1\pm g_{\gamma\eta}$ holds for every $\Delta>0$, since strict
Cauchy--Schwarz gives $|g_{\gamma\eta}|<1$.

For the last assertion we return to the relative phase $\ii$ and
choose pairs with $\Delta\downarrow0$. We take $b=\Delta/(2t_*)$ as
above. Now $b\downarrow0$ but $g_{\gamma\eta}=\half$ and the error
is $\operatorname{arsinh}(t_*)/\pi>0$, independently of the pair.
\end{proof}

For the simpler exponential weights of Corollary~\ref{cor:othernorm}
the same proposition holds after rescaling the inner product on
$Y_b$ by $b$. The new density is $b\e^{-2b|x|}$. Its logarithmic
derivative is $-2b\operatorname{sgn}x$, so subtracting this derivative
from $2b$ gives the loss rate $4b\,\mathbf1_{(0,\infty)}$. With
$y=2bx$ the overlap is now
$\half\int_\R\e^{-\ii ty}\e^{-|y|}\dd y=1/(1+t^2)$.
It still decays quadratically at infinity, which gives the same
upper bound and sharp order in \eqref{tvSharp}. For the last
assertion one takes $t_*=1$.
For $f_\pm$ the preceding mean lifetime formula now gives
\[
 \mathbb E_{f_+}\tau=\frac{1+g^2}{2b(1+g)},\qquad
 \mathbb E_{f_-}\tau=\frac{1+g}{2b},\qquad g=\frac1{1+t^2}.
\]
Thus the ratio of the longer to the shorter mean lifetime tends
to $2$ as $t\downarrow0$. The size of the effect depends on the weight.

Even for this loss rate, $C_b$ is injective on $Y_b$. Indeed, if
$C_b f=0$, then $f$ vanishes almost everywhere on $(0,\infty)$.
We choose $b<c<\half$. Cauchy--Schwarz gives
\[
 \int_{-\infty}^0\e^{cx}|f(x)|\dd x
 \le\Bigl(\int_{-\infty}^0\e^{2(c-b)x}\dd x\Bigr)^{1/2}
          \|f\|_{\HH_b}<\infty .
\]
The function $\e^{c\cdot}K$ also belongs to $L^1(\R)$ and decays
exponentially at both ends. Since $\e^{cx}=\e^{c(x-y)}\e^{cy}$,
we can distribute this weight over the factors in the convolution.
Using $f*K=0$ from the proof of Corollary~\ref{cor:othernorm} gives
\[
        (\e^{c\cdot}f)*(\e^{c\cdot}K)=0 .
\]
The product of the two Fourier transforms vanishes. The second
transform is holomorphic in a strip about the real axis and is
nonzero at zero by positivity of $K$. Its real zeroes are therefore
isolated. The first transform vanishes away from these zeroes,
hence everywhere by continuity. Fourier uniqueness gives $f=0$.
Together with Corollary~\ref{cor:othernorm} this gives the same
strict positivity and infinite absolute first moment as before.

For a fixed finite sum the probability of absorption by a fixed
time thus tends to zero, although at every $b>0$ eventual absorption
has probability one. In energy, \eqref{tvSharp} controls the error
of the broadened mixture uniformly over all energy windows.
Convergence to the sharp lines themselves fails in total variation,
since $\mu_{b,f}(S)=0$ and $\mu_{0,f}(S)=1$. Indeed the measures
are mutually singular, so the norm of their difference is two.
This limit on the character span gives each distinct ordinate once.
We now explain
how to recover multiplicities.

\section{The selfadjoint generator of dilations}\label{sec:HP}

Our aim is to obtain a selfadjoint generator whose eigenvalues are
the critical-line ordinates, with their full multiplicities.
Two features of the preceding construction need attention. Even
on the character span the dilations do not preserve the given
norm, and a Jordan chain of length greater than one is incompatible
with selfadjointness. We deal with these issues by changing the norm
and passing to successive quotients. We then realise the resulting
operator on the space on which $N$ acts.

\subsection{Separating the powers of the logarithm}\label{sec:quotients}
The characters in $\NN_0$ are the same as those used to construct
$\K_1$ in Section~\ref{sec:weights} for $A=N$ and the kernel \eqref{psiN}.
Their two completions have very different geometries. Indeed, we take
distinct ordinates $\gamma_j',\gamma_j''$ with
$|\gamma_j'-\gamma_j''|\to0$ as in the proof of Theorem~\ref{thm:annulus}.
In the two norms we have
\[
 \|\chi_{\gamma_j'}-\chi_{\gamma_j''}\|_{\HH}\to0,\qquad
 \|\chi_{\gamma_j'}-\chi_{\gamma_j''}\|_M=\sqrt2 .
\]
Indeed, in logarithmic coordinates the squared modulus of the
difference is $|1-\e^{\ii(\gamma_j''-\gamma_j')x}|^2$. This tends
to zero for each $x$ and is bounded by $4$, which is integrable
against $(1+x^2)\e^{-|x|}\dd x$. The second identity follows from
orthogonality in the mean square norm. In particular these norms
are inequivalent on the same algebraic span.

By Proposition~\ref{prop:null} and Lemma~\ref{lem:mellin}, each
$\gamma\in Z$ occurs with multiplicity $\nu_\gamma$ as an eigenvalue
of $D$. We shall see how the corresponding Jordan chain for $G$
gives rise to these $\nu_\gamma$ orthogonal copies of the character.

Since dilating a weight $t^{\ii\gamma}(\log t)^j$ introduces terms with
lower powers of $\log t$, we pass to successive quotients.
In fact, for the spaces $V_r$ defined in \eqref{Vr},
Theorem~\ref{thm:strip} gives, for $r\ge1$,
\[
 V_r=V\cap\Bigl\{\sum_{l=0}^{r-1}(\log t)^l q_l(t):q_l\in\PP\Bigr\}.
\]
Thus we use only the exponents $\beta=\ii\gamma$ with $\gamma$ real.
On putting $t=\e^x$ we obtain an exponential polynomial in $x$.
Linear independence of the functions $x^l\e^{\ii\gamma x}$ with
distinct pairs $(l,\gamma)$ gives uniqueness of the coefficients
$q_l$ of $w\in V_r$, including the leading coefficient $q_{r-1}$.
Writing $Z_r=\{\gamma\in Z:\nu_\gamma\ge r\}$ as in
Proposition~\ref{prop:null}, we see from \eqref{Vr} that the coefficient
map $\tau_r w:=q_{r-1}$ satisfies
\[
   \ker\tau_r=V_{r-1},\qquad
   \operatorname{ran}\tau_r=\operatorname{span}\{\chi_\gamma:\gamma\in Z_r\}.
\]
Indeed, the coefficient vanishes precisely when $w$ has degree at
most $r-2$ in $\log t$, with the convention that only the zero
function has negative degree. A term of degree $r-1$ is allowed at
$\gamma$ precisely when $\nu_\gamma\ge r$, and then
$\tau_r((\log t)^{r-1}\chi_\gamma)=\chi_\gamma$. Moreover,
\[
 (U_sw)(t)=\sum_{l=0}^{r-1}(s+\log t)^l(U_sq_l)(t).
\]
Its coefficient of $(\log t)^{r-1}$ is $U_sq_{r-1}$, so
$\tau_r U_s=U_s\tau_r$. Thus the terms that mix the different
powers of $\log t$ disappear in the quotient.
It follows from Proposition~\ref{prop:null}\,(2) that
\[
 V_r/V_{r-1}\longrightarrow\K_r,\qquad
 w+V_{r-1}\mapsto q_{r-1},
\]
is an isometry with dense range when the quotient is given the norm
$\|q_{r-1}\|_M$. In this way a zero of order $\nu_\gamma$ on the
critical line contributes one eigenvector to each of the first
$\nu_\gamma$ quotients. Completing these quotients and taking their
orthogonal sum gives exactly the space $\K$ of \eqref{spaces}.

There is a corresponding filtration in Le Blanc's construction.
The closed spans of the translates of $x^j k_0(x)$, $0\le j\le r$,
taken together give an increasing family of subspaces of $L_a$.
In the $r$th successive quotient each number $\rho-\half$, with $\rho$
a zero of order at least $r$, occurs once \cite[Proposition~17.1]{LeBlanc}.
Here we restrict to the critical line and use the mean square norm
of the leading coefficient. This makes the characters orthogonal
and the induced group unitary.

We can also express this last construction in terms of
$H_{\mathrm{BK}}$. On functions of $t>0$ we use $J$ and $J^{-1}$
as pointwise multipliers. Thus $J^{-1}t^{\rho-1/2}=t^{\rho-1}$ and
\[
 H_{\mathrm{BK}}t^{\rho-1}=-\ii(\rho-\half)t^{\rho-1},
 \qquad J^{-1}LJ=\half I+\ii H_{\mathrm{BK}}.
\]
In each quotient we replace the leading coefficient $q=q_{r-1}$ by
$f=J^{-1}q$. The transported norm is given by
\[
 \|f\|_{\rm av}^2
  :=\lim_{R\to\infty}\frac1{2R}
       \int_{\e^{-R}}^{\e^R}|f(t)|^2\dd t=\|q\|_M^2 .
\]
On the orthogonal sum of the resulting completions the closure of
$H_{\mathrm{BK}}$, initially acting on finite sums of these functions
in finitely many summands, is unitarily equivalent to $D$. Indeed,
$JH_{\mathrm{BK}}J^{-1}=\mathfrak D$ on these sums. For
$w=\sum_{\gamma,r}\alpha_{\gamma,r}\chi_{\gamma,r}\in\D(D)$
the square of the graph norm is
\[
  \|w\|^2+\|Dw\|^2=\sum_{\gamma,r}(1+\gamma^2)|\alpha_{\gamma,r}|^2
\]
by \eqref{generator}. The sum is finite, so its tails tend to
zero. This gives approximation in graph norm by finite sums and
justifies taking the closure.

\medskip
\noindent\emph{Detecting multiplicities with approximate eigenvectors.}
We return to the usual selfadjoint realisation of $H_{\mathrm{BK}}$
on $L^2((0,\infty),\mathrm dt)$. We take
$\eta\in C_c^\infty(\R)$ with $\|\eta\|_2=1$. For every $u\in\R$ the
functions
\[
 f_{R,u}(t)=R^{-1/2}\eta\Bigl(\frac{\log t}{R}\Bigr)t^{-1/2+\ii u}
       \qquad(R>0)
\]
belong to $C_c^\infty(0,\infty)$. Substituting $x=(\log t)/R$
in the squared norm gives $\|f_{R,u}\|_2^2=\int_\R|\eta(x)|^2\dd x=1$.
Since the power alone solves the eigenvalue equation, only the
derivative of the cutoff remains in
\[
 (H_{\mathrm{BK}}-uI)f_{R,u}(t)
   =-\ii R^{-3/2}\eta'\Bigl(\frac{\log t}{R}\Bigr)t^{-1/2+\ii u}.
\]
The same substitution gives
$\|(H_{\mathrm{BK}}-uI)f_{R,u}\|_2=\|\eta'\|_2/R$. Thus every
real $u$ occurs as an approximate eigenvalue.

Let $\mu_{R,u}$ be the spectral measure of $H_{\mathrm{BK}}$ at
$f_{R,u}$. It is a probability measure and, for every $\delta>0$,
\[
 \delta^2\mu_{R,u}\{v:|v-u|\ge\delta\}
 \le\int_\R |v-u|^2\dd\mu_{R,u}(v)=\frac{\|\eta'\|_2^2}{R^2}.
\]
For a bounded continuous function $g$, the integral of $|g|^2$
against $\mu_{R,u}$ therefore tends to $|g(u)|^2$. Indeed, on
$|v-u|<\delta$ the difference from $|g(u)|^2$ can be made uniformly
small by choosing $\delta$ small, and the mass of the complement
then tends to zero. Applying the spectral theorem once more with
$g=c^{(j)}$, bounded and continuous by \eqref{derivatives}, gives
\[
   \lim_{R\to\infty}\|c^{(j)}(H_{\mathrm{BK}})f_{R,u}\|_2=|c^{(j)}(u)|.
\]
Thus the first $r$ limits, for $0\le j<r$, vanish simultaneously
precisely when $u\in Z_r$, that is, when $\half+\ii u$ is a zero of
$\zeta$ of order at least $r$. The approximate eigenvectors are
independent of the zeroes. It is the action of the Mellin multipliers
on them that detects the order of vanishing.

\subsection{Ordering}
We count positive ordinates with multiplicity by putting
\[
   N_0(T):=\sum_{\substack{\gamma\in Z\\0<\gamma\le T}}\nu_\gamma
       \qquad(T\ge0).
\]
The estimates used in the proof of Theorem~\ref{thm:annulus}
also give the order of growth of $N_0$. Indeed Conrey's theorem
\cite[Theorem~1]{Conrey} gives the lower bound even for simple
zeroes, and the Riemann--von Mangoldt formula
\cite[Corollary~1.2]{HSW} gives the upper bound for all zeroes.
Hence
\[
  N_0(T)\asymp T\log T\quad(T\to\infty),\qquad
  \gamma_j:=\min\{T>0:N_0(T)\ge j\}\asymp\frac j{\log(2+j)} .
\]
To invert the first estimate in the presence of jumps, we choose
$a,b>0$ such that $aT\log T\le N_0(T)\le bT\log T$ for all large
$T$. At $T=cj/\log(2+j)$ with $c>0$ fixed we have $T\log T\sim cj$.
If $bc<1$, then $N_0(T)<j$ for all large $j$, whence $T<\gamma_j$.
If $ac>1$, then $N_0(T)\ge j$, whence $\gamma_j\le T$. This proves
the second estimate without assuming that $N_0(\gamma_j)=j$.
Each $\gamma>0$
in $Z$ occurs $\nu_\gamma$ times. We set
\begin{equation}\label{d}
 d_{2j-1}=\gamma_j,\qquad d_{2j}=-\gamma_j .
\end{equation}
Thus $|d_n|\asymp n/\log(2+n)$.

\subsection{Realisation on the space of the number operator}\label{sec:realisation}
We shall realise $D$ on $H$ by placing the numbers in \eqref{d}
on the diagonal in the basis $(e_n)_{n\ge1}$. We first give a
construction for an arbitrary sequence of at most linear growth.
For a function $F$ on $(0,\infty)$ the spectral theorem gives
\begin{equation}\label{domain}
 \D(F(N^2))=\Big\{h\in H:
                  \sum_{n\ge1}|F(n^2)h_n|^2<\infty\Big\},\qquad
 F(N^2)h=\sum_{n\ge1}F(n^2)h_ne_n .
\end{equation}

The representation of this operator as a Calder\'on integral uses a
different kernel. Following \cite{UC}, for an entire function
$m(z)=\sum_{j\ge0}a_jz^j$ we put
\begin{equation}\label{Borel}
   p(z)=z^{-1}\e^{-1/z},\qquad W(t)=\sum_{j\ge0}\frac{a_j}{j!}\,t^{-j},
   \qquad P_R(z)=\int_{1/R}^\infty W(t)p(tz)\dt .
\end{equation}
For $\re z>0$ the substitution $s=1/t$ gives
\[
  \int_0^\infty W(t)p(tz)\dt
       =\frac1z\int_0^\infty W(1/s)\e^{-s/z}\dd s .
\]
To see why this recovers $m$, we put $a=\re(1/z)>0$. The sum of
the integrals of the absolute values, before multiplication by
$1/z$, is
\[
 \sum_{j\ge0}\frac{|a_j|}{j!}\int_0^\infty s^j\e^{-as}\dd s
       =\frac1a\sum_{j\ge0}|a_j|a^{-j}<\infty ,
\]
since $m$ is entire. We may therefore integrate term by term.
Repeated integration by parts gives
$\int_0^\infty s^j\e^{-s/z}\dd s=j!z^{j+1}$, so the resulting
series is $\sum_{j\ge0}a_jz^j=m(z)$.

For the operator integral, however, convergence as $R\to\infty$ can
fail even on a vector in $\D(N^\infty):=\bigcap_{j\ge1}\D(N^j)$.
Following \cite{UC} we use heat regularisation, that is, we apply the
semigroup generated by $-N^2$ before integrating, to recover the
operator on its domain.

We put $\sinc v=\sin(v)/v$ for $v\ne0$ and $\sinc0=1$.

\begin{theorem}\label{thm:diag}
Let $N$ satisfy \eqref{number} and let $(d_n)_{n\ge1}$ be a sequence of
complex numbers with $|d_n|\le Cn$. The formula
\[
 m(z)=\sum_{n\ge1}d_n\big\{\sinc^4(\pi(\sqrt z-n))
                              +\sinc^4(\pi(\sqrt z+n))\big\}
\]
defines an entire function satisfying
\[
           |m(v^2)|\le C'(1+|v|)\e^{4\pi|\im v|}\qquad(v\in\C),
\]
so that $m$ has order less than one, and $m(n^2)=d_n$ for every $n\ge1$.
Let $W$ and $P_R$ be as in \eqref{Borel}.
\begin{enumerate}
\item[\rm(1)] In the basis $(e_n)_{n\ge1}$ we have
\[
   \D(m(N^2))=\Bigl\{h\in H:\sum_{n\ge1}|d_n h_n|^2<\infty\Bigr\},\qquad
   m(N^2)h=\sum_{n\ge1}d_nh_ne_n .
\]
The operator $m(N^2)$ is selfadjoint if and only if $d_n\in\R$ for all $n$.
\item[\rm(2)] For every $\varepsilon>0$ the integral
\[
   I_\varepsilon=\int_0^\infty W(t)p(tN^2)\e^{-\varepsilon N^2}\dt
\]
converges absolutely in operator norm. For $h\in H$,
\[
   h\in\D(m(N^2))\quad\Longleftrightarrow\quad
      \lim_{\varepsilon\downarrow0}I_\varepsilon h\ \text{exists in }H.
\]
In this case the limit equals $m(N^2)h$.
\item[\rm(3)] If the sequence $(d_n)_{n\ge1}$ is not identically zero,
there exists a vector $h\in\D(N^\infty)\subseteq\D(m(N^2))$ such that
\[
   \limsup_{R\to\infty}\|P_R(N^2)h\|=\infty .
\]
\end{enumerate}
\end{theorem}
\begin{proof}
We first show that
\[
   |\sinc w|\le\frac{2\e^{|\im w|}}{1+|w|}\qquad(w\in\C).
\]
For $|w|\le1$ this follows from $\sinc w=\int_0^1\cos(tw)\dd t$ and
$|\cos(tw)|\le\e^{|\im w|}$, since $1+|w|\le2$. For $|w|>1$ it follows from
$|\sin w|\le\e^{|\im w|}$, since $1+|w|\le2|w|$. We replace $\sqrt z$ in the
series defining $m$ by $v$. We have
$|d_n|\le Cn$ and $n\le|v|+|v\mp n|\le(1+|v|)(1+|v\mp n|)$. Together with
the bound for $\sinc$, applied to $w=\pi(v\mp n)$, this shows that the
$n$th term of the resulting series is bounded by
\[
 16C(1+|v|)\e^{4\pi|\im v|}
   \bigl\{(1+|v-n|)^{-3}+(1+|v+n|)^{-3}\bigr\}.
\]
On $|v|\le M$ and for $n>2M$ we have $|v\mp n|\ge n/2$.
The bound is therefore summable locally uniformly in $v$, so the
sum is entire. For the global estimate we observe that
$|v-j|\ge|\re v-j|$ for every integer $j$. For any real $\xi$
there are at most two integers $j$ in each range
$l\le|\xi-j|<l+1$, $l=0,1,\ldots$. The sum of the expressions in
braces over $n\ge1$ is thus at most
$2\sum_{l\ge0}(1+l)^{-3}$. This proves the claimed bound for
the sum as a function of $v$.
It is even, since $v\mapsto-v$ interchanges the two terms
in braces. Its Taylor series therefore involves only even powers of $v$ and
defines an entire function of $z=v^2$. By this bound,
$|m(z)|\le C'(1+|z|^{1/2})\exp(4\pi|z|^{1/2})$, which is at most a constant
multiple of $\exp(|z|^{3/4})$. At $v=j$ with $j$ a positive integer only
the term $\sinc^4(\pi(v-n))$ with $n=j$ is nonzero, and it equals one. Thus
$m(j^2)=d_j$.

\medskip
\noindent\emph{The diagonal operator and its heat regularisation.}
The domain and action in (1) follow from \eqref{domain}. Testing
the adjoint against $e_n$ forces its $n$th coordinate at $h$ to be
$\overline{d_n}h_n$. Conversely, if these coordinates are square
summable they give the adjoint identity by summing the coordinate
identities. Thus the adjoint has the same domain and conjugate
diagonal entries, proving the selfadjointness criterion.

For (2) we give the argument of \cite[Theorem~3.1 and Remark~3.2(iii)]{UC} in this
diagonal setting. Since $m$ has exponential type zero, Cauchy's
estimates on $|z|=2r$ give, for every $\delta>0$,
\[
 m^*(r):=\sum_{j\ge0}|a_j|r^j
 \le 2\max_{|z|=2r}|m(z)|\le C_\delta\e^{\delta r}
 \qquad(r>0).
\]
Here the first inequality sums the geometric bounds
$|a_j|r^j\le 2^{-j}\max_{|z|=2r}|m(z)|$.

For $\varepsilon>0$ the diagonal operator
$p(tN^2)\e^{-\varepsilon N^2}$ depends continuously on $t>0$
in operator norm. Indeed $0<p(x)\le 1/\e$ for $x>0$, so the
finite diagonal truncations converge uniformly in $t$, thanks
to the heat factors. Also $W$ is continuous on $(0,\infty)$ by
local uniform convergence. To estimate the norm integral, we bound
the supremum of the positive diagonal entries by their sum and
apply Tonelli's theorem. The scalar formula with $|a_j|$ in place
of $a_j$ gives
\[
 \begin{aligned}
 \int_0^\infty |W(t)|\,\|p(tN^2)\e^{-\varepsilon N^2}\|\dt
  &\le\sum_{n\ge1}\e^{-\varepsilon n^2}
       \int_0^\infty\sum_{j\ge0}\frac{|a_j|t^{-j}}{j!}\,p(tn^2)\dt\\
  &=\sum_{n\ge1}\e^{-\varepsilon n^2}m^*(n^2)<\infty ,
 \end{aligned}
\]
where the last step uses $\delta=\varepsilon/2$.

Evaluating the integral on $e_n$ now gives
$I_\varepsilon e_n=\e^{-\varepsilon n^2}d_ne_n$. If
$I_\varepsilon h\to g$ in $H$, then $g_n=d_nh_n$ for every $n$,
so $(d_nh_n)_{n\ge1}\in\ell^2$. Conversely, for such $h$,
\[
 \|I_\varepsilon h-m(N^2)h\|^2
   =\sum_{n\ge1}|1-\e^{-\varepsilon n^2}|^2|d_nh_n|^2\to0
\]
by dominated convergence.

\medskip
\noindent\emph{Why truncation can fail on smooth vectors.}
For (3) we prove the case $A=N^2$ of
\cite[Theorem~3.3(2)]{UC} directly. We show that
for every nonpolynomial entire function $f$ of exponential type zero,
that is, $|f(z)|\le C_\varepsilon\e^{\varepsilon|z|}$ for every
$\varepsilon>0$, the ordinary truncations are unbounded on some
$h\in\D(N^\infty)$. We first show that a polynomial bound on
the truncated integrals at the squares, uniform in the truncation
parameter, would force $f$ itself to be a polynomial. We then
combine a sequence of violations of such bounds into a single
smooth vector.

We write $f(z)=\sum_{\ell\ge0}a_\ell z^\ell$ and
$B(s)=\sum_{\ell\ge0}a_\ell s^\ell/\ell!$. We denote the truncations
for $f$ by $P_R^f$. The substitution $s=1/t$ gives
\[
 P_R^f(\lambda)=\frac1\lambda\int_0^R B(s)\e^{-s/\lambda}\dd s
       \qquad(\lambda>0).
\]
For every $c>0$ we have
$\int_0^\infty |B(s)|\e^{-cs}\dd s
 \le\sum_{\ell\ge0}|a_\ell|c^{-\ell-1}<\infty$.
We can recover $f(z)$ by taking a second Laplace transform, now
in $R$. Given $\re z>0$, we take $\lambda$ large enough that
$\delta=1/z-1/\lambda$ has positive real part. Integrating over
$0\le s\le R$ in the opposite order gives
\[
 \begin{aligned}
 \int_0^\infty \e^{-\delta R}P_R^f(\lambda)\dd R
 &=\frac1\lambda\int_0^\infty B(s)\e^{-s/\lambda}
                  \int_s^\infty\e^{-\delta R}\dd R\dd s\\
 &=\frac1{\lambda\delta}\int_0^\infty B(s)\e^{-s/z}\dd s
   =\frac{z}{\lambda\delta}f(z).
 \end{aligned}
\]
Indeed, with absolute values the inner integral becomes
$\e^{-s\re\delta}/\re\delta$, so the preceding estimate with
$c=\re(1/z)$ justifies Fubini's theorem.

We suppose that $|P_R^f(n^2)|\le Cn^k$ for all $R>0$ and $n\ge1$, for
some integer $k\ge0$. For $\re z\ge1$ we choose $n=\lceil 2|z|\rceil$
and $\lambda=n^2$. Since $|z|\ge1$, we have $2|z|\le n\le3|z|$ and
\[
 \re\delta=\frac{\re z}{|z|^2}-\frac1{n^2}
      \ge\frac{3}{4|z|^2},\qquad
 |\delta|\le\frac1{|z|}+\frac1{4|z|^2}\le\frac5{4|z|}.
\]
Thus we can use the preceding identity at this square. Bounding
the integral by $Cn^k/\re\delta$ gives
\[
 |f(z)|\le \frac{n^2|\delta|}{|z|\re\delta}\,Cn^k
              \le C'|z|^{k+2}\qquad(\re z\ge1).
\]
To extend this bound, we put $F(w)=f(1-w)/(1+w)^{k+2}$ for $\re w\ge0$.
On the imaginary axis $|1-w|=|1+w|$ and $\re(1-w)=1$, so $F$
is bounded there by the estimate just proved. Let $M_r$ be the
maximum of $\log^+|F|$ on the semicircle $\re w\ge0$, $|w|=r$.
As $|1+w|\ge1$ on this semicircle,
$M_r\le\log^+C_\varepsilon+\varepsilon(1+r)$ for every
$\varepsilon>0$. Dividing by $r$ and then using the arbitrariness
of $\varepsilon$ gives $M_r=o(r)$. On the right
half-disc of radius $r$ we apply the maximum principle to
\[
             F(w)\exp\Bigl(-M_r\frac{2w}{r+w}\Bigr).
\]
The identity
\[
 \re\frac{2w}{r+w}=\frac{2r\re w+2|w|^2}{r^2+2r\re w+|w|^2}
\]
shows that the exponential factor has modulus $\e^{-M_r}$ on
the semicircle and at most one on the diameter. Thus the modulus
of the product is at most
$\max\{1,\sup_{t\in\R}|F(\ii t)|\}$ throughout the half-disc.
For fixed $w$ the exponential factor tends to one as $r\to\infty$
because $M_r=o(r)$. This proves boundedness of $F$. Taking
$w=1-z$ now gives $|f(z)|\le C''|2-z|^{k+2}$ for $\re z\le1$.
Together the two half-plane bounds give polynomial growth of degree
at most $k+2$ on the entire plane. Cauchy's estimates on circles
of radii tending to infinity then give $a_\ell=0$ for $\ell>k+2$,
a contradiction.

For fixed $n$, $P_R^f(n^2)$ is bounded in $R$ by absolute convergence.
For $0<R\le j$ it is bounded by $\int_0^j|B(s)|\dd s$ uniformly in $n$.
In particular $P_R^f(N^2)$ is bounded for each $R>0$.
Since no polynomial bound holds, we can therefore choose strictly
increasing integers $n_j\ge2$ and $R_j>j$ such that
$|P_{R_j}^f(n_j^2)|>j n_j^j$. Indeed, for each $j$ the quotient $|P_R^f(n^2)|/n^j$
is unbounded, and discarding bounded $R$ and finitely many $n$
preserves this property. The vector
\[
       h=\sum_{j\ge1}n_j^{-j}e_{n_j}
\]
belongs to $\D(N^\infty)$. Indeed, for each fixed integer $p\ge0$
the tail of $\sum_j n_j^{2p-2j}$ with $j>p$ is bounded by the
geometric series $\sum_{j>p}4^{p-j}$. On the other hand,
\[
 \|P_{R_j}^f(N^2)h\|\ge n_j^{-j}|P_{R_j}^f(n_j^2)|>j .
\]
This proves the unboundedness along $R_j\to\infty$.

Finally, $|m(n^2)|\le Cn$ gives $\D(N^\infty)\subseteq\D(m(N^2))$.
The bound $|m(x)|\le C'(1+\sqrt x)$ for $x>0$ would force a polynomial
$m$ to be constant. Since $m(0)=0$ by the sinc formula and some $m(n^2)=d_n$ is nonzero,
the preceding argument applies to $f=m$.
\end{proof}

The interpolation works for any sequence of at most linear growth
and, with a higher power of $\sinc$, for any sequence of polynomial
growth. Indeed, if $|d_n|\le Cn^a$ with $a\ge0$, choosing an even
power $p>a+1$ of $\sinc$ leaves the summable bound
$(1+|v\mp n|)^{a-p}$ after factoring out
$C'(1+|v|)^a\e^{p\pi|\im v|}$.

The growth estimate explains our choice of $N^2$. Indeed,
interpolation at the integers in the variable $v$ gives an exponential
bound with a fixed positive exponent. By making the interpolating
function even and passing to $z=v^2$, we obtain a bound of order at
most one half. In particular, the resulting symbol has exponential
type zero. We used this property both in estimating the
heat-regularised integral and in the half-disc argument.

The interpolating function is not unique. For instance, adding a
multiple of $\sqrt z\sin(\pi\sqrt z)$ preserves the interpolation
values and the growth bound. Indeed $v\sin(\pi v)$ is even,
vanishes at all integers and is bounded in modulus by
$|v|\e^{\pi|\im v|}$. As in \cite[Example~3.7]{UC}, the choice
of symbol can affect the convergence of the truncated integrals
$P_R(N^2)h$. For $d_n=1$ the interpolant of Theorem~\ref{thm:diag} and
the constant function $1$ both represent $I$. For the constant
symbol $W(t)=1$ and $P_R(n^2)=1-\e^{-R/n^2}$, so dominated
convergence in the basis gives $P_R(N^2)h\to h$ for every $h\in H$.
For the sinc interpolant the truncations are unbounded on some
$h\in\D(N^\infty)$ by part~(3).

\subsection{The critical-line ordinates}
We now apply this construction to the sequence \eqref{d}. The
following result distinguishes the selection of the ordinates
from their interpolation and the integral representation of the
resulting operator.

\begin{theorem}\label{thm:HP}
Let $N$ satisfy \eqref{number}, let $\psi$ be the kernel \eqref{psiN}, and
let $\K$ and $D$ be the Hilbert space of weights and the dilation generator
of Proposition~\ref{prop:null} for the operator $A=N$.
\begin{enumerate}
\item[\rm(1)] The selfadjoint operator $D$ has compact resolvent and
\[
  \sigma(D)=Z,\qquad
  \dim\ker(D-\gamma I)=\operatorname{ord}_{s=\half+\ii\gamma}\zeta(s)
           \quad(\gamma\in Z).
\]
Thus the eigenvalues of $\half I+\ii D$ are the critical-line zeroes of
$\zeta$, counted with multiplicity. For the Schatten classes $S_p$,
\[
      (D-\ii I)^{-1}\in S_p\quad\Longleftrightarrow\quad p>1
                  \qquad(0<p<\infty).
\]
\item[\rm(2)] Let $m$ be the entire function of Theorem~\ref{thm:diag} for the
sequence \eqref{d}. Then $m(N^2)$ is selfadjoint and unitarily equivalent
to $D$. Moreover,
\[
        \D(m(N^2))=\D\Bigl(\frac{N}{\log(2+N)}\Bigr)
                   \quad\text{with equivalent graph norms}.
\]
\item[\rm(3)] For the operators $I_\varepsilon$ of Theorem~\ref{thm:diag}\,(2),
\[
 \D(m(N^2))=\{h\in H:\lim_{\varepsilon\downarrow0}I_\varepsilon h
     \ \text{exists in }H\},\qquad
 m(N^2)h=\lim_{\varepsilon\downarrow0}I_\varepsilon h .
\]
\item[\rm(4)] There exists a vector $h\in\D(N^\infty)\subseteq\D(m(N^2))$
such that
\[
    \limsup_{R\to\infty}\|P_R(N^2)h\|=\infty .
\]
\end{enumerate}
\end{theorem}
\begin{proof}
The spectrum of $N$ is logarithmically dense at infinity and $\psi$
satisfies \eqref{decay}. The spectral assertions in (1) follow
from Proposition~\ref{prop:null}\,(3) and Lemma~\ref{lem:mellin}.
In the orthonormal basis of Proposition~\ref{prop:null}, the
resolvent $(D-\ii I)^{-1}$ multiplies each $\chi_{\gamma,r}$
by $(\gamma-\ii)^{-1}$. Its singular values are therefore
$(1+\gamma_j^2)^{-1/2}$, each term taken twice because $\gamma_j$
and $-\gamma_j$ contribute equally. By the estimate for $\gamma_j$
the sum of their $p$th powers is comparable to
$\sum_j(\log(2+j)/j)^p$. For $0<p\le1$ this dominates a constant
multiple of the harmonic series. For $p>1$ it converges, since
$(\log(2+j))^p=O(j^{(p-1)/2})$ and $(p+1)/2>1$.

For (2), we recall that $0\notin Z$ and that opposite ordinates have the
same order. For $\gamma\in Z$ with $\gamma>0$ and $1\le r\le\nu_\gamma$ we put
$j=N_0(\gamma)-\nu_\gamma+r$. On the basis of Proposition~\ref{prop:null}
we define
\[
   U\chi_{\gamma,r}=e_{2j-1},\qquad U\chi_{-\gamma,r}=e_{2j}.
\]
As $r$ runs from $1$ to $\nu_\gamma$, the index $j$ runs through precisely
the positions of $\gamma$ in the ordered sequence. Hence $U$ extends to a
unitary operator from $\K$ onto $H$. In the new coordinates the
weighted sum in \eqref{generator} is exactly
$\sum_{n\ge1}|d_n h_n|^2$ for $h=Uw$, and $UDw$ has coordinates
$d_nh_n$. Thus Theorem~\ref{thm:diag}\,(1) gives selfadjointness and
\[
    U\D(D)=\D(m(N^2)),\qquad UDU^{-1}=m(N^2).
\]
Since $|d_n|\asymp n/\log(2+n)$, the squares of the two graph
norms satisfy
\[
  \sum_{n\ge1}(1+|d_n|^2)|h_n|^2
  \asymp \sum_{n\ge1}\Bigl(1+\frac{n^2}{\log^2(2+n)}\Bigr)|h_n|^2.
\]
In particular the two sums are finite for exactly the same $h$.
Finally \eqref{d} gives a nonzero sequence of at most linear growth,
so Theorem~\ref{thm:diag}\,(2) and (3) give (3) and (4).
\end{proof}

In particular $W$ cannot be bounded. Otherwise the positivity
of $p$ on the positive axis and $\int_0^\infty p(tn^2)\dt=1$
would give $|P_R(n^2)|\le\|W\|_\infty$ for all $R$ and $n$, contrary
to (4). This explains why the bounded-weight theory of \cite{WC}
does not apply here, even on smooth vectors.

In (1) the arithmetic information enters through the kernel
\eqref{psiN} and the conditions $T_kw=0$ defining \eqref{spaces}, whereas
the ordered sequence \eqref{d} first enters in (2). Once this ordering is fixed, \eqref{domain} shows that all
interpolants give the same operator $m(N^2)$. The divergence in (4)
also holds for every entire interpolant of exponential type zero.
Indeed, a polynomial taking the values \eqref{d} at the squares
would be constant since $|d_n|=O(n)$, which contradicts the alternating
signs. The proof of Theorem~\ref{thm:diag}\,(3) therefore applies to
each such interpolant. The smooth vector may depend on the interpolant.

In Section~\ref{sec:approx} we approximate
$m(N^2)$ without taking the ordinates as input.

\section{Approximation from partial sums of the Poisson trace}\label{sec:approx}

We now approximate the realisation $m(N^2)$ of $D$. Truncating the series
for $m$ in Theorem~\ref{thm:diag} after $2k$ terms gives a bounded
operator, but to write it down we already need the first $k$ positive
ordinates. From the first $k$ terms of the Poisson trace we shall
construct $k$ numbers, the $j$th of which converges to $\gamma_j$
for each fixed $j$. Placing these approximations and their negatives
on the first $2k$ spectral subspaces of $N$ and taking $kI$ on the
orthogonal complement gives the bounded selfadjoint approximation
$J_k$ to the operator $m(N^2)$ of Theorem~\ref{thm:HP}.

To locate the individual zeroes we first approximate the counting
function $N_0$. More precisely, we use total variation to construct
continuous strictly increasing functions $A_k$ which converge to $N_0$ at
its points of continuity. Inverting $A_k$ then supplies the ordering
required in \eqref{d} and preserves multiplicities in the limit.
For instance, if $N_0$ jumps from $j-1$ to $j+1$ at the ordinate of a
double zero, the levels
$j-\half$ and $j+\half$ both lie strictly inside this jump, and the
points where $A_k$ crosses them tend to the same ordinate.

\subsection{Counting by total variation}
If $g\ge0$ is real analytic on a neighbourhood of $[0,T]$, with
$g(0)g(T)>0$, then
\begin{equation}\label{var}
 \lim_{\Lambda\to\infty}\frac1\pi\Var_{[0,T]}\big(\arctan(\Lambda^2g)\big)
       =\#\{u\in(0,T):g(u)=0\}.
\end{equation}
Each distinct zero occurs once. To verify this, we first suppose that
$g$ is nonconstant. By real analyticity, $g'$ has only finitely many
zeroes in $[0,T]$. Subdividing at these points gives intervals on which
$g$ is strictly monotone, so the variation of $\arctan(\Lambda^2g)$ on each
interval is the absolute difference of its endpoint values. At
an endpoint where $g>0$ the arctangent tends to $\pi/2$ as $\Lambda\to\infty$,
whereas at a zero of $g$ it is identically zero. Every interior zero of $g$
is a local minimum, because $g\ge0$, and therefore occurs in the
subdivision. Its two neighbours have positive values, since $g$ is strictly
monotone between consecutive subdivision points. Thus each zero contributes
two increments of size $\pi/2$ in the limit, and the intervals without a
zero at an endpoint contribute nothing. If $g$ is constant, it is strictly positive by the endpoint
assumption, and both sides of \eqref{var} vanish.

To count with multiplicities, for a function $\phi$ holomorphic near
the real axis we put
\[
 R_r[\phi](u)=\sum_{l=0}^{r-1}
         \Bigl|\frac{\phi^{(l)}(u)}{8^ll!}\Bigr|^2,\qquad r\ge1,\ u\in\R .
\]
This is a nonnegative real analytic function. At a zero of $\phi$ of
order $\nu$, precisely $R_1[\phi],\ldots,R_\nu[\phi]$ vanish. The factors
$8^ll!$ will be useful when the number of terms increases.
Indeed, a zero of order $\nu$ contributes one unit to the limit
in \eqref{var} for each of the first $\nu$ functions and nothing
thereafter. The point of normalising the derivatives is to control
the sum of the variations when we replace $\phi$ by an approximation
and let the number of functions grow at the same time.

\subsection{Replacing the trace by a finite sum}
For the spectral projections of $N$ we write
\[
  \Pi_n h:=\iprod{h}{e_n}e_n,\qquad
  E_k:=\mathbf 1_{[1,k]}(N)=\sum_{n=1}^k\Pi_n .
\]
For an integer $k\ge3$ we define
\begin{equation}\label{finitesum}
 c_k^*(u)=\int_{k^{-1/2}}^{k^{1/2}} t^{1/2+\ii u}
       \Bigl(\frac1t-\Tr(\e^{-tN}E_k)\Bigr)\dt,
 \qquad\text{where}\quad \Tr(\e^{-tN}E_k)=\sum_{n=1}^k\e^{-nt}.
\end{equation}
For each $k$ the integral defines an entire function of $u$, since
the interval of integration is compact in $(0,\infty)$. We need an
estimate on a strip about the real axis so that we can also control
the errors in the derivatives. There are two sources of error. We
omit two tails of the Mellin integral and replace the trace on the
remaining interval by a finite sum. The lower endpoint tends to
zero slowly enough for the tail of the geometric series to be
small throughout this interval. In fact
\begin{equation}\label{strip}
 \sup_{|\im u|\le1/4}|c_k^*(u)-c(u)|\le Ck^{-1/8}.
\end{equation}
To see this, we note that for $|\im u|\le\frac14$
we have $|t^{1/2+\ii u}|\le t^{1/4}$ on $(0,1]$ and
$|t^{1/2+\ii u}|\le t^{3/4}$ on $[1,\infty)$. Since
$b(t)\le C\min(1,t^{-1})$, the integrals omitted at the two ends are
therefore bounded by
\[
 C\int_0^{k^{-1/2}}t^{1/4}\dt+C\int_{k^{1/2}}^\infty t^{-1/4}\dt
                   =8Ck^{-1/8}.
\]
On the interval of integration we have $kt\ge\sqrt k$ and $\e^t-1\ge t$, so
that the missing tail is
\[
   \sum_{n>k}\e^{-nt}=\frac{\e^{-kt}}{\e^t-1}\le\frac{\e^{-\sqrt k}}{t}.
\]
Its contribution is bounded by
\[
 \e^{-\sqrt k}\Bigl(\int_{k^{-1/2}}^1t^{-3/4}\dt+
                    \int_1^{k^{1/2}}t^{-1/4}\dt\Bigr)
 \le\e^{-\sqrt k}\big(\tfrac43k^{3/8}+4\big).
\]
These estimates prove \eqref{strip} and also show that $c$ and all
$c_k^*$ are uniformly bounded on the closed strip.

Let $\Lambda=\log k$, $\ell_k=\lfloor \Lambda\rfloor$. We define
\begin{equation}\label{Ak}
 A_k(T)=\frac{T}{\Lambda}+\frac1\pi\sum_{r=1}^{\ell_k}
     \Var_{[0,T]}\!\big(\arctan(\Lambda^2R_r[c_k^*])\big),\qquad T\ge0 .
\end{equation}
Here we use the formula
\[
   \Var_{[0,T]}G=\int_0^T |G'(u)|\dd u\qquad(G\in C^1([0,T],\R)).
\]
Thus each variation in \eqref{Ak} is the integral of a continuous
nonnegative function with variable upper endpoint. It depends
continuously and monotonically on $T$, even though the function
whose variation we take need not be monotone. The term $T/\Lambda$
makes $A_k$ strictly increasing and unbounded, so
$A_k(0)=0$ ensures that the numbers
\begin{equation}\label{qjk}
               q_{j,k}=A_k^{-1}(j-\half),\qquad j\ge1,
\end{equation}
are well defined. We need only the first $k$, all of which lie in
$[0,k\Lambda]$ since $A_k(k\Lambda)\ge k$.

\begin{proposition}\label{count}
For each fixed $T>0$ we have
\[
   A_k(T)=N_0(T)-\half\nu_T+O_T\bigl(1/\log k\bigr)
                  \qquad(k\to\infty),
\]
where $\nu_T=\operatorname{ord}_{s=\half+\ii T}\zeta(s)$, with $\nu_T=0$
for $T\notin Z$. For each fixed $j$, if $\gamma_j=\gamma$ has multiplicity
$\nu=\nu_\gamma$, then
\[
       |q_{j,k}-\gamma|=O_\gamma\bigl((\log k)^{-1/\nu}\bigr).
\]
The estimate holds for every occurrence of $\gamma$ in the ordering
of Section~\ref{sec:HP}.
\end{proposition}

\begin{proof}
The function $c_k^*$ need not have a real zero near each real
zero of $c$. We therefore compare variations directly.
We first bound the cost of using
$c$ in place of $c_k^*$ in \eqref{Ak}, uniformly in the upper
endpoint on compact intervals.
For $\phi=c,c_k^*$ we put $\alpha_l[\phi]=\phi^{(l)}/(8^ll!)$. By Cauchy's
estimate on circles of radius $1/4$ about real points,
\[
 |\alpha_l[\phi]|\le C2^{-l},\qquad
 |\alpha_l[\phi]'|\le4C(l+1)2^{-l}.
\]
Indeed differentiation replaces $4^ll!$ in the numerator of the
Cauchy estimate by $4^{l+1}(l+1)!$. For $\phi=c_k^*-c$ the same
bounds hold with the additional factor $k^{-1/8}$ by \eqref{strip}.
The identity
\[
 R_r[\phi]'=2\re\sum_{l=0}^{r-1}\alpha_l[\phi]'\overline{\alpha_l[\phi]}
\]
shows that $R_r[\phi]$ and $R_r[\phi]'$ are uniformly bounded for
$\phi=c,c_k^*$. With $P=R_r[c_k^*]$ and $Q=R_r[c]$, we subtract the
products one factor at a time. For the squares we use
\[
   \bigl||\alpha_l[c_k^*]|^2-|\alpha_l[c]|^2\bigr|
   \le|\alpha_l[c_k^*-c]|\,\bigl(|\alpha_l[c_k^*]|+|\alpha_l[c]|\bigr)
   \le2C^2k^{-1/8}4^{-l}.
\]
For the derivatives the difference of the $l$th products is
\[
 \alpha_l[c_k^*-c]'\overline{\alpha_l[c_k^*]}
      +\alpha_l[c]'\overline{\alpha_l[c_k^*-c]}.
\]
Each term has modulus at most $4C^2(l+1)k^{-1/8}4^{-l}$. Thus
\[
 |P-Q|+|P'-Q'|\le Ck^{-1/8}\sum_{l\ge0}(l+1)4^{-l}
                         \le C'k^{-1/8}
\]
uniformly in $r$ and the real argument. For $G_\Lambda(y)=\arctan(\Lambda^2y)$
one has $|G_\Lambda'|\le\Lambda^2$ and
$|G_\Lambda''|\le2\Lambda^4$ by differentiation. To estimate the
difference of variations we use $\big||a|-|b|\big|\le|a-b|$ under
the integral. Adding and subtracting $G_\Lambda'(P)Q'$ and using
the mean value theorem gives
\begin{align*}
 \big|\Var_{[0,T]}G_\Lambda(P)-\Var_{[0,T]}G_\Lambda(Q)\big|
 &\le\int_0^T|G_\Lambda'(P)P'-G_\Lambda'(Q)Q'|\dd u\\
 &\le\int_0^T\big(\Lambda^2|P'-Q'|+2\Lambda^4|P-Q|\,|Q'|\big)\dd u\\
 &\le C_T\Lambda^4k^{-1/8}.
\end{align*}
Let $B_k$ be given by \eqref{Ak} with $c$ in place of $c_k^*$.
The same estimate holds on every $[0,t]\subseteq[0,T]$, since the
integrand in the bound is nonnegative. Summing at most $\Lambda$ terms gives
\[
        \sup_{0\le t\le T}|A_k(t)-B_k(t)|\le C_T\Lambda^5 k^{-1/8}.
\]

\medskip
\noindent\emph{The contribution of each zero.}
It remains to estimate $B_k(T)$. We put $Q_r=R_r[c]$. Since $c(0)>0$
and $c$ is holomorphic near $[0,T]$, only finitely many zeroes
occur there. We choose $r_0$ larger than all
orders of zeroes in $[0,T]$, taking $r_0=1$ if there are none. Then
$Q_{r_0}$ is strictly positive on $[0,T]$. Since $Q_r$ is nondecreasing in
$r$, for $r\ge r_0$ we have $Q_r\ge\min_{[0,T]}Q_{r_0}=:\eta>0$. Hence
\[
 \Var_{[0,T]}G_\Lambda(Q_r)=
 \int_0^T\frac{\Lambda^2|Q_r'(u)|}{1+\Lambda^4Q_r(u)^2}\dd u
 \le\frac{CT}{\Lambda^2\eta^2}.
\]
There are at most $\Lambda$ such terms, so their sum is $O_T(1/\Lambda)$.

For large $k$ the sum in \eqref{Ak} includes all $r<r_0$.
For each $r<r_0$ we subdivide as in the proof of \eqref{var}, using
just the endpoints if $Q_r$ is constant. These subdivisions are
independent of $k$. At a subdivision point with $Q_r(u)>0$ we have
\[
 0\le \frac\pi2-G_\Lambda(Q_r(u))
   =\arctan\Bigl(\frac1{\Lambda^2 Q_r(u)}\Bigr)
   \le \frac1{\Lambda^2 Q_r(u)} .
\]
There are only finitely many such values, so the error is uniformly
$O_T(\Lambda^{-2})$. At a zero of $Q_r$ the arctangent in the
variation is exactly zero.
An interior zero therefore contributes $\pi$ to the variation up to
an error of order $\Lambda^{-2}$. A zero at $T$ occurs in only one interval
and contributes $\pi/2$ up to the same error. There is no zero at $0$.
Since $Q_r$ vanishes at $\gamma$ precisely for $1\le r\le\nu_\gamma$,
summing and dividing by $\pi$ counts each interior zero with its full
order and a zero at $T$ with half its order. Adding $T/\Lambda$ and
using $\Lambda^5 k^{-1/8}=O(1/\Lambda)$ gives the estimate for fixed $T$,
as $N_0(T)$ includes the endpoint.

\medskip
\noindent\emph{Locating an ordinate.}
For a fixed $\gamma>0$ in $Z$ of order $\nu$ we choose $0<\delta<\gamma$
so that $[\gamma-\delta,\gamma+\delta]$ contains no other zero of
$c$. By the fixed endpoint estimate, $A_k(\gamma-\delta)\to N_0(\gamma)-\nu$ and
$A_k(\gamma+\delta)\to N_0(\gamma)$. All the levels $j-\half$ with
$\gamma_j=\gamma$ lie strictly between these limits. Thus
for all large $k$ the inverse images lie in
$(\gamma-\delta,\gamma+\delta)$ by monotonicity of $A_k$. Since
$\delta$ may be taken arbitrarily small, $q_{j,k}\to\gamma$ for
each of these $\nu$ indices.

To estimate the rate, we recall that variation dominates the absolute
difference of the endpoint values. For $1\le r\le\nu$ we have
$Q_r(\gamma)=0$ and $Q_r(t)\ge |c(t)|^2$. By additivity of variation
on adjacent intervals, the absolute difference
$|B_k(t)-B_k(\gamma)|$ is the sum of $|t-\gamma|/\Lambda$ and the
normalised variations over the interval between $t$ and $\gamma$.
All are nonnegative. Keeping just the first $\nu$ variations gives,
for $\ell_k\ge\nu$ and $t\ge0$,
\[
 |B_k(t)-B_k(\gamma)|
 \ge \frac1\pi\sum_{r=1}^\nu G_\Lambda(Q_r(t))
 \ge \frac{\nu}{\pi}\arctan\bigl(\Lambda^2|c(t)|^2\bigr).
\]
For large $k$ all the $q_{j,k}$ under consideration belong to
$[0,\gamma+1]$. The uniform estimate on this interval gives
$B_k(q_{j,k})=A_k(q_{j,k})+o(1)=j-\half+o(1)$. At $\gamma$ it
gives $B_k(\gamma)=N_0(\gamma)-\nu/2+o(1)$ by the fixed endpoint
estimate. As $j$ runs from $N_0(\gamma)-\nu+1$ to $N_0(\gamma)$,
we thus have
\[
 |B_k(q_{j,k})-B_k(\gamma)|
 \le \Bigl|j-\half-\Bigl(N_0(\gamma)-\frac\nu2\Bigr)\Bigr|+o(1)
 \le \frac{\nu-1}{2}+o(1).
\]
The choice of the half-integer levels leaves a margin of $\half$
below $\nu/2$. Taking $k$ so large that the error is at most $1/4$
and combining the two bounds, we obtain
\[
 \arctan\bigl(\Lambda^2|c(q_{j,k})|^2\bigr)
       \le \frac\pi2-\frac{\pi}{4\nu},
 \qquad
 \Lambda^2|c(q_{j,k})|^2\le\cot\Bigl(\frac{\pi}{4\nu}\Bigr).
\]
We factor $c(t)=(t-\gamma)^\nu h(t)$ with $h$ holomorphic near
$\gamma$ and $h(\gamma)\ne0$. Taking $b_\gamma=|h(\gamma)|/2$
gives $|c(t)|\ge b_\gamma|t-\gamma|^\nu$ in a neighbourhood
containing all $\nu$ inverse images for large $k$. Consequently
\[
 |q_{j,k}-\gamma|
 \le\Bigl(\frac{\sqrt{\cot(\pi/(4\nu))}}{b_\gamma\Lambda}\Bigr)^{1/\nu}.
\]
This proves the asserted rate simultaneously for all occurrences
of $\gamma$.
\end{proof}

The proof also permits a different choice of $\Lambda$. Replacing
$\Lambda=\log k$ by $\Lambda=k^{1/48}$ in \eqref{Ak}, including
$\ell_k=\lfloor\Lambda\rfloor$, balances the two errors
$\Lambda^5k^{-1/8}$ and $1/\Lambda$. Indeed their equality amounts
to $\Lambda^6=k^{1/8}$. Denoting the resulting approximations
by $\widetilde q_{j,k}$, we thus have
\[
        |\widetilde q_{j,k}-\gamma_j|
           =O_{\gamma_j}\bigl(k^{-1/(48\nu_{\gamma_j})}\bigr).
\]
The constants in both estimates depend on the ordinate, so the
argument gives no uniform rate in $j$ and no rate for the norm
resolvent convergence below.

We retain $\Lambda=\log k$ in what follows.

\subsection{Norm resolvent convergence}
We recall that $\Pi_n h=\iprod{h}{e_n}e_n$.

\begin{theorem}\label{normres}
Let $q_{j,k}$ be defined by \eqref{finitesum}--\eqref{qjk}. We put
\[
 J_k=kI+\sum_{j=1}^k\big\{(q_{j,k}-k)\Pi_{2j-1}
                              +(-q_{j,k}-k)\Pi_{2j}\big\}.
\]
Each $J_k$ is a bounded selfadjoint operator, and for the operator $m(N^2)$
of Theorem~\ref{thm:HP} we have
\[
 \lim_{k\to\infty}\big\|(J_k-\ii I)^{-1}
                      -(m(N^2)-\ii I)^{-1}\big\|=0 .
\]
\end{theorem}
\begin{proof}
The diagonal entries of $J_k$ occur in pairs,
\[
 \bigl(\iprod{J_ke_{2j-1}}{e_{2j-1}},\iprod{J_ke_{2j}}{e_{2j}}\bigr)=
 \begin{cases}
     (q_{j,k},-q_{j,k}),& j\le k,\\
     (k,k),& j>k .
 \end{cases}
\]
For each $k$ this is a bounded real sequence, so $J_k$ is bounded
and selfadjoint. The difference of the resolvents is diagonal and
its norm is the supremum of the moduli of its entries. Indeed,
Parseval's identity gives the upper bound and testing on the basis
vectors gives the reverse inequality.

We fix $j_0\ge1$. For $k\ge j_0$ and $j<j_0$, the absolute differences
of the resolvent entries are
\[
  \Bigl|\frac{1}{\pm q_{j,k}-\ii}-\frac{1}{\pm\gamma_j-\ii}\Bigr|
  =\frac{|q_{j,k}-\gamma_j|}{\sqrt{1+q_{j,k}^2}\sqrt{1+\gamma_j^2}} .
\]
They tend to zero uniformly over these finitely many indices by
Proposition~\ref{count}. For the remaining pairs we only need lower
bounds on the absolute values of the original diagonal entries.
For $k\ge j_0$ and $j\ge j_0$ the approximating diagonal entries have
modulus at least $\min(q_{j_0,k},k)$ by monotonicity of $A_k^{-1}$,
while the limiting entries have modulus at least $\gamma_{j_0}$.
Using $|(\xi-\ii)^{-1}|=(1+\xi^2)^{-1/2}\le1/|\xi|$ for
real $\xi\ne0$, we bound the norm of the difference on the remaining pairs
by
\[
             \frac1{\min(q_{j_0,k},k)}+\frac1{\gamma_{j_0}}.
\]
Since $q_{j_0,k}\to\gamma_{j_0}$ as $k\to\infty$, for fixed $j_0$ the upper
limit of the full norm is at most $2/\gamma_{j_0}$. Letting $j_0\to\infty$
we obtain the assertion.
\end{proof}

Thus, if $(J_k-\ii I)h_k=h'$ and $(m(N^2)-\ii I)h=h'$, then $h_k\to h$ in
$H$, uniformly for $\|h'\|\le1$. For this uniform convergence it is
essential that the modulus of the constant diagonal entry on the
complement of the first $2k$ modes tend to infinity. Indeed, if we use a real constant $a_k$ on this complement, then for each fixed $k$
we can test the difference of the resolvents on $e_n$ and let
$n\to\infty$. Since $(d_n-\ii)^{-1}\to0$, this gives the lower
bound $(1+a_k^2)^{-1/2}$ for the norm of the difference. In particular
the choice $a_k=0$ would leave an error of at least one for every $k$.

Although Proposition~\ref{count} gives convergence for each fixed $j$,
even a rough approximation to the first zero requires a large $k$.
Since $A_k(T)\ge T/\log k$, we have
\[
  q_{j,k}\le(j-\half)\log k .
\]
Even for $k=10^6$ this gives $q_{1,k}<7$, whereas the first positive
ordinate exceeds $14$ \cite[Section~2.1]{Odlyzko}. We make no claim of
numerical stability.

It is instructive to compare the approximation on $H$ with a direct
one on the space of weights. Let $D_{\BB}$ be as in
Remark~\ref{rem:soft}\,(i). We put
\[
 f_k(u)=\exp\bigl(-(\log k)^2|c_k^*(u)|^2\bigr)\qquad(u\in\R).
\]
If $u\in Z$, then $(\log k)|c_k^*(u)|\le C(\log k)k^{-1/8}\to0$
by \eqref{strip}. If $u\notin Z$, then $|c_k^*(u)|\ge|c(u)|/2$
for all large $k$, so $(\log k)|c_k^*(u)|\to\infty$.
Thus $f_k(u)\to\mathbf 1_Z(u)$ for every $u\in\R$. For each vector
in $\BB$ the squared norm of the difference of the two multipliers
on this vector is the integral of $|f_k-\mathbf 1_Z|^2$ against
its spectral measure. As $0\le f_k\le1$, dominated convergence gives
\[
    \mathrm{s}\text{-}\lim_{k\to\infty} f_k(D_{\BB})
       =\mathbf 1_Z(D_{\BB})=P_{\K_1},
\]
the orthogonal projection onto $\K_1$. The last equality follows
by evaluating on each character. Every real $u$ is an
eigenvalue of $D_{\BB}$, so
\[
  \|f_k(D_{\BB})-P_{\K_1}\|
       =\sup_{u\in\R}|f_k(u)-\mathbf 1_Z(u)|=1\qquad(k\ge3).
\]
Indeed, for fixed $k$ the function $c_k^*$ is the Fourier transform
of an integrable function of the logarithmic variable, supported
on $[-\half\log k,\half\log k]$ by \eqref{finitesum}. Hence the
Riemann--Lebesgue lemma gives $c_k^*(u)\to0$ and $f_k(u)\to1$
as $|u|\to\infty$. Taking $u$ outside the discrete set $Z$ proves
that the supremum is one for each $k$.

\begin{remark}
The operators $J_k$ are again Calder\'on integrals, now with bounded
weights. For $n\ge1$ the function
\[
   L_n(z)=\e^{n^2-z}\sinc^2(\pi(\sqrt z-n))
\]
uses the principal square root and is holomorphic on
$\C\setminus(-\infty,0]$. On each sector
$\Sigma_\theta=\{z\ne0:|\arg z|<\theta\}$, $0<\theta<\pi/2$, the
estimate for $\sinc$ in the proof of Theorem~\ref{thm:diag} gives
\[
 |L_n(z)|\le 4\exp\bigl(n^2-|z|\cos\theta+2\pi\sqrt{|z|}\bigr).
\]
Since $\cos\theta>0$, the exponent is bounded above for fixed $n$
and $\theta$. Moreover $L_n(n^2)=1$ and $L_n(l^2)=0$ for every
other positive integer $l$. Thus $L_n(N^2)=\Pi_n$, and replacing
each $\Pi_n$ in the formula for $J_k$ by $L_n$ and $I$ by $1$
gives a bounded holomorphic function $F_k$ on $\Sigma_\theta$ with
$J_k=F_k(N^2)$.
By \cite[Theorem~7.1]{WC} the operator $J_k$ is represented by a weighted Calder\'on formula
with a bounded weight and a kernel depending only on $\theta$.
\end{remark}

\appendix
\section{Comparison with the prolate operator}\label{sec:prolate}
Only the eigenvalues of $N$ enter the trace in \eqref{psiN}. To
compare the dilation generator with the prolate operator we choose
a particular realisation of $N$. We take the shifted harmonic
oscillator and the generator of dilations in the normalisation
\[
 N=\frac1{4\pi}\Bigl(-\frac{\mathrm d^2}{\mathrm ds^2}+4\pi^2s^2\Bigr)+\half I,
 \qquad D_0=-\ii\Bigl(s\frac{\mathrm d}{\mathrm ds}+\half I\Bigr)
\]
on the Schwartz space on $\R$. To check the shift in $N$, we put
$y=\sqrt{2\pi}\,s$. Then $N$ becomes
$\half(-\mathrm d^2/\mathrm dy^2+y^2)+\half I$. The Hermite
functions, indexed by $k=0,1,\ldots$, have oscillator eigenvalues
$2k+1$, so the eigenvalues of $N$ are $k+1$.

The connection with dilations comes from the product rule
in the square of $D_0$. More precisely,
\[
    D_0^2 f=-s^2 f''-2sf'-\tfrac14 f,\qquad
    (-D_0^2-\tfrac14 I)f=(s^2f')'.
\]
Separating the terms with a factor $\lambda^2$ in the prolate
differential expression now gives
\[
 \mathbf W_{\!\lambda}
    =-\frac{\mathrm d}{\mathrm ds}\Bigl((\lambda^2-s^2)
       \frac{\mathrm d}{\mathrm ds}\Bigr)+(2\pi\lambda s)^2 
    =4\pi\lambda^2(N-\half I)-D_0^2-\tfrac14 I\qquad(\lambda>0).
\]
On even functions this is the formula of Connes, Consani and
Moscovici \cite[(1.3)]{CCM}, whose grading operator is $(N-I)/2$.

In the Calder\'on integral $t$ is a scale parameter in $\psi(tN)$,
whereas $s$ is the position variable of the oscillator. For the
comparison of differential expressions we identify $s$ with $t$ on
the positive half-line. This is a choice, since the trace in
\eqref{psiN} is independent of the realisation of $N$. With this
identification $D_0$ has the expression $H_{\mathrm{BK}}$. We first
examine which part of $\mathbf W_{\!\lambda}$ acts on the null
weights and then compare the eigenvalue counts.

\begin{remark}[The dilation term and the full prolate operator]\label{rem:prolate}
On $t>0$ we put $E=t\,\mathrm d/\mathrm dt$, so that
$L=E+\half I$. We recall that $J$ multiplies by $\sqrt t$. The identity
$E(t^{-1/2}w)=t^{-1/2}(E-\half I)w$ gives
$J D_0 J^{-1}=-\ii E$. Thus, as an identity of differential
expressions,
\[
  J\bigl(-D_0^2-\tfrac14I\bigr)J^{-1}
    =E^2-\tfrac14 I=q(L),\qquad q(z):=-z(1-z).
\]
On $L^2((0,\infty),\mathrm dt/t)$ the substitution $t=\e^x$
takes $E$ to $\mathrm d/\mathrm dx$. After Fourier transformation
the operator is multiplication by $-u^2-\tfrac14$. Its essential
range is $(-\infty,-\tfrac14]$ and each level set contains at most
two points. The spectrum is therefore purely continuous.

On $V$ the eigenvalues of $q(L)$ are precisely the numbers $q(\rho)$
for the nontrivial zeroes $\rho$ of $\zeta$. To determine the
multiplicities, we factor
\[
 q(L)-q(\rho)I=(L-\rho I)\bigl(L-(1-\rho)I\bigr).
\]
Since $c(0)>0$, we have $\rho\ne\half$. On the block of $L$
at $\rho$ we write $L=\rho I+B$ with $B^{m_\rho}=0$. The second
factor is $(2\rho-1)I+B$, whose inverse is a finite geometric
sum in $-B/(2\rho-1)$ divided by $2\rho-1$. It commutes with $B$.
For every $j\ge1$ it follows that, on this block,
\[
 \ker (q(L)-q(\rho)I)^j=\ker B^j,\qquad
 \dim\ker B^j=\min(j,m_\rho).
\]
Thus the block size is preserved. The functional equation of
$\zeta$ pairs $\rho$ with $1-\rho$, a zero of the same order. Moreover
$q(\rho')=q(\rho)$ only for $\rho'\in\{\rho,1-\rho\}$, so that on the
Jordan block of every other zero both factors are invertible. Hence
there are two Jordan blocks at $q(\rho)$, each of size $m_\rho$.

On $\K$ the corresponding selfadjoint operator
$Q_{\K}=-D^2-\tfrac14 I$ with domain $\D(D^2)$ is diagonal in
the eigenbasis of Theorem~\ref{thm:HP}\,(1). Its resolvent at
$\ii$ is compact, since truncating to $|\gamma|\le R$ gives a
finite-rank operator and the remaining diagonal entries tend
uniformly to zero as $R\to\infty$. For $\gamma\in Z$ with $\gamma>0$ its
eigenspace at $-\tfrac14-\gamma^2$ is the orthogonal sum of the
eigenspaces of $D$ at $\gamma$ and $-\gamma$, so the multiplicity is
$\nu_\gamma+\nu_{-\gamma}=2\nu_\gamma$.

The trace in \eqref{psiN} is taken on the full line. If we use only
the even Hermite functions, the indices $k=2j$ select the odd
eigenvalues $2j+1$ of $N$. The trace becomes
\[
  \sum_{j=0}^\infty \e^{-(2j+1)t}
    =\frac{\e^{-t}}{1-\e^{-2t}}=\frac1{2\sinh t}.
\]
Equivalently, we have subtracted the trace at $2t$ from that at
$t$. Applying the same subtraction to $1/t$ gives $1/(2t)$.
The corresponding kernel is
\[
  \sqrt t\Bigl(\frac1{2t}-\frac1{2\sinh t}\Bigr)
    =\psi(t)-2^{-1/2}\psi(2t).
\]
In the Mellin integral against $t^\beta\mathrm dt/t$, replacing
$\psi(t)$ by $\psi(2t)$ contributes the factor $2^{-\beta}$.
For $\beta=s-\half$ the new transform is therefore the old one
times $1-2^{-1/2-\beta}=1-2^{-s}$. This factor has no zeroes in
$0<\re s<1$, since $|2^{-s}|<1$. In fact, for every weight
satisfying \eqref{weightedL1} the new conditions at the odd positive
integers give exactly the same null space as the original ones.
Indeed, writing $g=g_w$, the new symbol is
\[
          g_{\rm e}(z)=g(z)-2^{-1/2}g(2z).
\]
If it vanishes at all odd positive integers, the proof of
Lemma~\ref{lem:sampling} gives $g_{\rm e}=0$, since
$g_{\rm e}(z)/(1+z)^2$ is bounded on $\re z>\half$ and the
reciprocals of the odd integers have divergent sum. The identity
$g(r)=2^{-1/2}g(2r)$ can now be iterated, giving
\[
       \frac{g(r)}{\sqrt r}=\frac{g(2^jr)}{\sqrt{2^jr}}
                      \qquad(r>0,\ j\ge1).
\]
For $R\ge1$ the two endpoint estimates for $\psi$ give
\[
 \frac{|\psi(Rt)|}{\sqrt R}
     \le C\min\Bigl(\sqrt t,\frac1{R\sqrt t}\Bigr)
     \le C\min\Bigl(\sqrt t,\frac1{\sqrt t}\Bigr).
\]
The middle expression tends to zero at each fixed $t>0$. The final bound is
integrable against $|w(t)|\mathrm dt/t$ by \eqref{weightedL1}.
Dominated convergence gives $g(R)/\sqrt R\to0$. Taking $R=2^jr$
and letting $j\to\infty$ proves $g(r)=0$ for every $r>0$.
Conversely, vanishing of the original tests gives $g=0$ by
Lemma~\ref{lem:sampling}, and hence $g_{\rm e}=0$.

To see the effect of the oscillator on a general $w\in\mathcal W$,
we use $t^2\mathrm d^2/\mathrm dt^2=E(E-I)$. Conjugation by $J$
replaces each $E$ by $E-\half I$ and leaves multiplication by
powers of $t$ unchanged. Thus
\[
 J\mathbf W_{\!\lambda}J^{-1}w=
 -\lambda^2t^{-2}(E-\half I)(E-\tfrac32 I)w
       +q(L)w+4\pi^2\lambda^2t^2w .
\]
The three terms belong respectively to $t^{-2}\mathcal W$,
$\mathcal W$ and $t^2\mathcal W$. The real parts of their exponents
lie in $(-5/2,-3/2)$, $(-1/2,1/2)$ and $(3/2,5/2)$,
respectively. Differentiating a polynomial in $\log t$ by $E$
does not change the accompanying power of $t$. Linear independence
of exponential polynomials in $\log t$ therefore makes the sum
of the three spaces direct.
In particular, the last term cannot be cancelled by the first
two and is nonzero whenever $\lambda>0$ and $w\ne0$. Thus
\[
 \{w\in\mathcal W:J\mathbf W_{\!\lambda}J^{-1}w\in\mathcal W\}=\{0\}
 \qquad(\lambda>0).
\]
There is also a domain issue. The selfadjoint extension of Connes and
Moscovici commutes with multiplication by $\mathbf1_{[-\lambda,\lambda]}$
\cite[Theorem~1.6(ii)]{CM}. The domain of this extension contains the
smooth functions of compact support, since it extends the operator
defined by $\mathbf W_{\!\lambda}$ on the Schwartz space. We choose such
a function equal to one on $[-\lambda,\lambda]$. Commutation means
in particular that the projection preserves the domain. Applying
it to this function puts $\mathbf1_{[-\lambda,\lambda]}$ in the
domain of the extension. Its distributional derivative is
$\delta_{-\lambda}-\delta_\lambda$, and multiplication by $s$ gives
$-\lambda(\delta_{-\lambda}+\delta_\lambda)$. Thus the indicator
lies outside the domain $\{f\in L^2(\R):sf'\in L^2(\R)\}$ of the
closure of $D_0$.

Nor can an even eigenfunction $f$ of the selfadjoint extension
give a null weight by setting $w(t)=\sqrt t\,f(t)$ on $t>0$.
Indeed,
\[
 \int_0^\infty |w(t)|^2\dt=\half\int_\R |f(t)|^2\dd t ,
\]
so Theorem~\ref{thm:sampled}\,(1) would give $f=0$.
\end{remark}

\begin{remark}[Counting eigenvalues and the choice of scale]\label{rem:counts}
Let $B(R)$ and $C_\lambda(R)$ count, with multiplicities, the
eigenvalues in $[-R^2,0)$ of $Q_{\K}$ and of the Connes--Moscovici
extension restricted to the even functions supported outside
$(-\lambda,\lambda)$, respectively. Writing $N_\zeta(R)$ for the
number of nontrivial zeroes with ordinate in $(0,R]$, counted with
multiplicity, we can compare $B(R)$ with $N_\zeta(R)$ directly.
Indeed, $-\gamma^2-\tfrac14\ge -R^2$ is equivalent to
$|\gamma|\le\sqrt{R^2-\tfrac14}$. Both signs of $\gamma$ give
the same eigenvalue, while $N_0$ counts only positive ordinates.
Thus for $R>1/2$ we have
\[
 B(R)=2N_0\bigl(\sqrt{R^2-\tfrac14}\bigr)
   \le 2N_\zeta(R)
   =\frac R\pi\Bigl(\log\frac{R}{2\pi}-1\Bigr)+O(\log R)
\]
by the Riemann--von Mangoldt formula \cite[Corollary~1.2]{HSW}.

For the second count we change sign, so that the interval becomes
$(0,R^2]$. For fixed $\lambda>0$ we put $s=\lambda x$. The two
factors $1/\lambda$ from the derivatives cancel the factor
$\lambda^2$ in $\lambda^2-s^2=\lambda^2(1-x^2)$, whereas the
potential gains a factor $\lambda^2$. Thus $-\mathbf W_{\!\lambda}$
becomes
\[
 -\frac{\mathrm d}{\mathrm dx}\Bigl((x^2-1)\frac{\mathrm d}{\mathrm dx}\Bigr)
    -\mu x^2,\qquad \mu=4\pi^2\lambda^4 .
\]
Under the same change of variables the frequency $2\pi\lambda$ in
the boundary conditions at infinity becomes $2\pi\lambda^2=\sqrt\mu$
\cite[(17)--(19)]{CM}. Thus Corollary~1.2 and Remark~1.4 of Taira,
Willems and Wrochna \cite{TWW} give, for the number of eigenvalues
in $(0,R^2]$ on the full line,
\[
   \frac{2R}{\pi}\Bigl(\log\frac{4R}{\sqrt\mu}-1\Bigr)+O_\lambda(1).
\]
We explain how to extract the even exterior count from this
formula. On $(-1,1)$ the quadratic form is
\[
   -\int_{-1}^1\bigl((1-x^2)|u'(x)|^2+\mu x^2|u(x)|^2\bigr)\dd x .
\]
The boundary term vanishes by the interior boundary conditions,
so the interior contributes no positive eigenvalues.

On identifying each exterior parity subspace with $L^2(1,\infty)$,
the two realisations have the same boundary condition at $1$ and
differ only in the condition at infinity
\cite[Lemma~A.7 and Remark~A.10]{TWW}. Denoting these selfadjoint
operators by $A_+$ and $A_-$, we choose $\alpha<0$ so close to zero
that neither spectrum meets $[\alpha,0)$. The compact resolvents
$R_\pm=(A_\pm-\alpha I)^{-1}$ differ by an operator of rank at most
one. Indeed, for each $h$, the difference $R_+h-R_-h$ solves the
homogeneous equation and satisfies the common condition at $1$.
These solutions form a one-dimensional space.

With $c_R=(R^2-\alpha)^{-1}$, an eigenvalue $u$ of $A_\pm$ gives
an eigenvalue $(u-\alpha)^{-1}\ge c_R$ of $R_\pm$ precisely when
$0\le u\le R^2$. We intersect the spectral subspace of $R_+$ for
$[c_R,\infty)$ with $\ker(R_+-R_-)$. This costs at most one
dimension. On the intersection we have
$\iprod{R_-h}{h}=\iprod{R_+h}{h}\ge c_R\|h\|^2$, so the min--max
principle gives at least as many eigenvalues of $R_-$ above or
at the threshold as the dimension of this intersection. Reversing
the roles of the signs proves that the counts differ by at most
one. Removing any eigenvalue zero of $A_\pm$ still leaves a
difference of $O(1)$. Thus the even exterior count is half the
full count up to $O(1)$. Substituting $\sqrt\mu=2\pi\lambda^2$
we obtain
\[
   C_\lambda(R)=\frac R\pi\Bigl(\log\frac{2R}{\pi\lambda^2}-1\Bigr)
                     +O_\lambda(1).
\]

In the spectral correspondence of Connes and Moscovici
\cite[Proposition~4.3(ii)]{CM}, each eigenvalue $-r^2<0$ of the
even exterior restriction gives the pair $\pm2\ii r$ for twice
their Dirac operator. The corresponding count on the positive
imaginary axis up to height $T$ is therefore
\[
      C_\lambda(T/2)=\frac{T}{2\pi}
          \Bigl(\log\frac{T}{\pi\lambda^2}-1\Bigr)+O_\lambda(1).
\]
The coefficient of $T\log T$ is independent of $\lambda$.
Subtracting the main term of $N_\zeta(T)$ leaves the linear
term $(T/(2\pi))\log(2/\lambda^2)$, which vanishes precisely when
$\lambda=\sqrt2$. We henceforth take this value and write
$C=C_{\sqrt2}$. The strict inequality at $T$ in \cite{CM} changes
the count by at most one, since the negative eigenvalues are
simple \cite[Theorem~1.6(iv)]{CM}.

At the original scale $C(R)=N_\zeta(2R)+O(\log R)$. The factor two
in the height comes from doubling the Dirac operator, whereas the
factor two in $B(R)$ comes from pairing the ordinates $\gamma$
and $-\gamma$. To compare the counts, we insert $2N_\zeta(R)$
between $N_\zeta(2R)$ and $B(R)$. In the first difference the
terms proportional to $R\log R$ cancel, leaving
\[
 N_\zeta(2R)-2N_\zeta(R)
   =\frac R\pi\Bigl(\log\frac{2R}{2\pi}-\log\frac R{2\pi}\Bigr)
      +O(\log R)=\frac R\pi\log2+O(\log R).
\]
Keeping the second difference intact gives
\[
 C(R)-B(R)=\frac{\log 2}{\pi}R
  +2\Bigl(N_\zeta(R)-N_0\bigl(\sqrt{R^2-\tfrac14}\bigr)\Bigr)+O(\log R).
\]
The difference in parentheses is nonnegative, so for all large $R$ and some $c_1>0$,
\[
   C(R)-B(R)\ge\frac{\log 2}{\pi}R-c_1\log R .
\]

Away from the ordinates of the zeroes the Riemann--von Mangoldt
formula \cite[(1)]{Dobner} gives
\[
 C(T/2)-N_\zeta(T)=-S(T)+O(1),\qquad
 S(T)=\frac1\pi\arg\zeta(\half+\ii T),
\]
where the argument is continued from $2$ along the segments to
$2+\ii T$ and $\half+\ii T$, starting at zero.
For every $M>0$ each of the inequalities $S(T)>M$ and $S(T)<-M$
holds on a set of positive measure in every sufficiently large
dyadic interval \cite[Theorem~1]{Dobner}. Excluding the discrete
set of ordinates leaves these measures unchanged. If the remainder
in the preceding display is bounded by $A$, we take $M>A+H$. The
difference of the counts then takes values below $-H$ and above
$H$ in each such interval. Since $H>0$ is arbitrary, this proves
unboundedness in both directions. As a consequence of the Riemann
hypothesis the same comparison holds with $N_0$ in place of $N_\zeta$.
\end{remark}

\begin{remark}[The logarithmic term in the counting formula]\label{rem:logterm}
Our formula for $C(T/2)$ agrees with the preprint
\cite[Theorem~6.1, (32)]{CMpre}. The published formula
\cite[Theorem~5.1, (33)]{CM} has an extra term $-(\log T)/(2\pi)$.
Its proof invokes Heywood's formula \cite{Heywood}. As Taira,
Willems and Wrochna observe after \cite[Corollary~1.2]{TWW}, the
endpoint hypotheses fail for the reduced Schr\"odinger operator.

To see where the extra term enters, we take $\lambda=\sqrt2$, so
$\mu=16\pi^2$. We put $x=\cosh y$ in the exterior problem on $x>1$.
Since $\mathrm dx=\sinh y\,\mathrm dy$ and $x^2-1=\sinh^2 y$, the
differential part of $-\mathbf W_{\!\lambda}$ in the scaled
variable becomes
\[
 -\frac1{\sinh y}\frac{\mathrm d}{\mathrm dy}
        \Bigl(\sinh y\frac{\mathrm d}{\mathrm dy}\Bigr)
     =-\frac{\mathrm d^2}{\mathrm dy^2}
                   -\coth y\,\frac{\mathrm d}{\mathrm dy}.
\]
Multiplication by $\sqrt{\sinh y}$ carries the weighted space
unitarily onto $L^2((0,\infty),\mathrm dy)$. It replaces the
derivative by $\mathrm d/\mathrm dy-p/2$, where $p(y)=\coth y$.
Expanding the square cancels the first derivative and adds the
potential $p'/2+p^2/4=1/4-1/(4\sinh^2 y)$. Together with
$-16\pi^2\cosh^2 y$ this gives the potential $-a(y)^2$
\cite[(34)]{CM}, where
\[
 a(y)=\Bigl(16\pi^2\cosh^2 y+\frac{1}{4\sinh^2 y}-\frac14\Bigr)^{1/2}.
\]
At zero the potential is $-1/(4y^2)+O(1)$. Heywood assumes it is
bounded there \cite[\mbox{pp.}~112--113]{NR}. With
$F_R(v)=\sqrt{R^2+v^2}-v$ for $v\ge0$, we obtain the integral
$\pi^{-1}\int_0^\infty F_R(a(y))\dd y$ by formal substitution in
Heywood's formula as given by Nursultanov and Rozenblum
\cite[(1.4)]{NR}. To isolate the endpoint contribution, we compare
$a(y)$ with $b(y)=2\pi\e^y$. Substitution of $v=b(y)$ gives
\[
 \begin{aligned}
 \int_0^\infty F_R(b(y))\dd y
    &=\int_{2\pi}^\infty \frac{F_R(v)}{v}\dd v\\
    &=R\operatorname{arsinh}\Bigl(\frac R{2\pi}\Bigr)
                -\sqrt{R^2+4\pi^2}+2\pi\\
    &=R\Bigl(\log\frac R\pi-1\Bigr)+O(1).
 \end{aligned}
\]
For the second equality an antiderivative is
$F_R(v)-R\operatorname{arsinh}(R/v)$, which tends to zero at
infinity. For the last equality we use
$\operatorname{arsinh}(u)=\log(2u)+O(u^{-2})$ as $u\to\infty$.
After division by $\pi$ the last line agrees with $C(R)$ up to
a bounded error by Remark~\ref{rem:counts}.

To compare $F_R(a)$ and $F_R(b)$ on three intervals we use the bounds
\[
 0\le F_R(v)=\frac{R^2}{\sqrt{R^2+v^2}+v}\le R,\qquad
 -1\le F_R'(v)=\frac{v}{\sqrt{R^2+v^2}}-1\le0 .
\]
For $y\ge1$, expanding $\cosh^2 y$ gives
$a(y)^2=4\pi^2\e^{2y}+O(1)=b(y)^2+O(1)$. Dividing the difference
of the squares by $a(y)+b(y)$ gives $a(y)-b(y)=O(\e^{-y})$.
By the derivative bound the difference of the integrands is also
$O(\e^{-y})$. On $(0,1/R)$ the bound $R$ compensates for the length $1/R$.

On $[1/R,1]$ we have $a(y)=1/(2y)+O(y)$ and $b(y)=O(1)$. The identity
\[
  \sqrt{R^2+v^2}-R=\frac{v^2}{\sqrt{R^2+v^2}+R}\le\frac{v^2}{2R}
\]
gives $F_R(v)=R-v+O(v^2/R)$. Subtracting the two expansions yields
\[
   F_R(a(y))-F_R(b(y))
         =-\frac1{2y}+O\Bigl(1+\frac1{Ry^2}\Bigr).
\]
The error contributes only $O(1)$, since
$R^{-1}\int_{1/R}^1 y^{-2}\dd y=1-1/R$. Thus
\[
  \frac1\pi\int_0^\infty F_R(a(y))\dd y-C(R)
      =-\frac1{2\pi}\int_{1/R}^1\frac{\dd y}{y}+O(1)
      =-\frac{\log R}{2\pi}+O(1).
\]
With $R=T/2$ this reproduces the additional logarithmic term in
\cite[(33)]{CM}. The bounded remainder in Remark~\ref{rem:counts}
rules it out in the eigenvalue count.
\end{remark}

\section*{Lean formalisation}
The \texttt{NullWeights} project (Lean~4.37.1, checkpoint~37)
conditionally formalises the seventeen theorems, propositions, lemmas
and corollaries of the 1 January 2027 version. Their statements are
unchanged here. Lean checks the direct proof of
Theorem~\ref{thm:diag}\,(3) and its extension to all entire
interpolants of exponential type zero after Theorem~\ref{thm:HP}.
Section~\ref{sec:absorption}, including Proposition~\ref{prop:sharp},
the examples, remarks and Appendix~\ref{sec:prolate} are outside this scope.

The spectral theorem in Section~\ref{sec:weights} and zero counts
are explicit hypotheses where needed. Neither enters
Theorems~\ref{thm:closed}, \ref{thm:synthesis} and~\ref{thm:diag}
or Lemma~\ref{lem:resolvent}. Lean derives the theta transform
\cite[(9.5)]{LeBlanc} from the Mellin integral. The archive records
the verification and lists the inputs for each result.

\filbreak
\section*{AI Disclosure Statement}
The author used OpenAI's ChatGPT (ChatGPT Sci plan) and Anthropic's
Claude Science in preparing this paper and its companion~\cite{UC},
which began as a single manuscript.

Claude proposed and drafted the original formulation of
Section~\ref{sec:weights}, including Lemma~\ref{lem:indep}, and
Theorem~\ref{thm:strip}. It also helped restructure and rewrite the text.

ChatGPT proposed Lemma~\ref{lem:sampling}, Theorem~\ref{thm:sampled},
the results of Section~\ref{sec:synthesis}, the connection
with~\cite{LeBlanc}, the comparison of multiplicities in
Section~\ref{sec:HP} and the estimates in Proposition~\ref{count}.
It also suggested Example~\ref{ex:double}, the opening example of
Section~\ref{sec:strip} and the divergence argument in
Theorem~\ref{thm:diag}. It helped develop the proofs concerning the
Poisson trace, the selfadjoint dilation generator, heat regularisation
and Section~\ref{sec:approx}. It contributed to the discussion of the
Berry--Keating and prolate operators and to the physical interpretation
in Section~\ref{sec:absorption}, including the two-state example and
Proposition~\ref{prop:sharp}.

ChatGPT helped draft and separate the papers, search the literature
and check references. It produced the Lean formalisation and verification
scripts. Independent reviews by both systems led to corrections.

The author takes full responsibility for the mathematical results and
their presentation.

\begingroup\linespread{0.97}
\endgroup

\end{document}